\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,mathrsfs}
\usepackage[a4paper,hmargin=29mm,top=28mm,bottom=27mm,headsep=12pt]{geometry}
\usepackage{microtype,booktabs,array,enumitem,needspace}
\DeclareMicrotypeSet[expansion]{bodytext}{encoding=T1,family={rm*,sf*}}
\UseMicrotypeSet[expansion]{bodytext}
\usepackage[unicode,hidelinks,breaklinks=true,pdfauthor={Shutao Bi},
 pdftitle={Reconstruction of hypersurface singularities from dg categories and contraction algebras}]{hyperref}
\usepackage{bookmark}
\bookmarksetup{depth=2,numbered}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.25em,itemsep=2pt,topsep=4pt}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Reconstruction of hypersurface singularities]{Reconstruction of hypersurface singularities\\ from dg categories and contraction algebras}
\author{Shutao Bi}
\thanks{Email \href{mailto:shutaobi@mail.sdu.edu.cn}{\texttt{shutaobi@mail.sdu.edu.cn}}.
Homepage \url{https://shutaobi.github.io/}.}
\begin{document}
\begin{abstract}
For a singular complete local hypersurface over an algebraically closed field $k$ of characteristic zero, the $k$-linear, $\mathbb Z$-graded dg Morita class of its singularity category determines the equation up to formal contact equivalence and Kn\"orrer stabilization. The subcategory generated by the residue field suffices, with no marked object or period.

Over $\mathbb C$ we recover a singular normal complete local threefold hypersurface admitting a noncommutative crepant resolution from its contraction algebra $A$ and the cyclic submodule of $HH^3(A,\omega_A)$ generated by the first Postnikov class. For a projective crepant birational contraction from a regular threefold to a complete local cDV singularity, with fibres of dimension at most one and reduced closed fibre $\mathbb P^1$, $A$ alone determines the base. The proof uses right equivalence of potentials with a common homogeneous Jacobian ideal. We construct a family with reduced closed fibre of type $D_5$ whose bases are pairwise nonisomorphic although the derived contraction algebras have isomorphic graded cohomology algebras.
\end{abstract}

\maketitle
\markboth{Shutao Bi}{Reconstruction of hypersurface singularities}

\section{Introduction}\label{sec:intro}

How much of a hypersurface equation does its dg singularity category determine? The category need not determine the dimension. Over an algebraically closed field $k$ of characteristic zero, Kn\"orrer periodicity gives a dg Morita equivalence between the singularity categories of
\[
 k[[s,w]]/(w^2)
 \qquad\text{and}\qquad
 k[[s,u,v,w]]/(uv-w^2).
\]
The second hypersurface is the product of a surface node and a line. Resolving the node along the line gives a family of rational curves with contraction algebra $k[[s]]$. Over $\mathbb C$ this algebra determines the threefold base (Example~\ref{ex:node}).

\subsection{The equation}
Consider
\[
 R=k[[z_1,\ldots,z_n]]/(F),\qquad 0\ne F\in (z_1,\ldots,z_n)^2 .
\]
Let $D_{\rm sg}^{\rm dg}(R)$ be the dg quotient of the bounded derived category of finitely generated $R$-modules by the perfect complexes. In its idempotent completion consider
\[
 \mathcal C_R=\operatorname{thick}(k).
\]
A maximal Cohen--Macaulay module lies in $\mathcal C_R$ precisely when it is locally free on the punctured spectrum. On the threefold above, $(u,w)$ lies outside $\mathcal C_R$ since it is nonfree at the generic point of the singular line.

\Needspace{5\baselineskip}
\begin{mainthm}[Theorem~\ref{cat:main}]\label{intro:cat}
Let $R$ and $S$ be singular complete local hypersurfaces over $k$ as above. The following are equivalent for $k$-linear, $\mathbb Z$-graded dg categories.
\begin{enumerate}
\item $\mathcal C_R$ and $\mathcal C_S$ are dg Morita equivalent.
\item $D_{\rm sg}^{\rm dg}(R)$ and $D_{\rm sg}^{\rm dg}(S)$ are dg Morita equivalent.
\item After adjoining hyperbolic pairs to the equation of smaller dimension, the two equations are formally contact equivalent.
\end{enumerate}
In particular, if $\dim R=\dim S$, either equivalence implies $R\cong S$.
\end{mainthm}

Adjoining a hyperbolic pair replaces $F$ by $F+yz$ in two new variables. Formal contact equivalence allows a change of formal coordinates and multiplication by a unit. The dg categories carry no marked object or periodicity class.

For isolated singularities Hua--Keller \cite[Theorem~5.9]{HKauthor} recover $R$ in fixed dimension by identifying $HH^0(D_{\rm sg}^{\rm dg}(R))$ with the Tjurina algebra. Over $\mathbb C$, Kalck \cite[Theorem~1.4]{Kalck} classifies these dg categories up to quasi-equivalence, allowing the dimension to vary. Theorem~\ref{intro:cat} applies even when the singular locus has positive dimension and only $\mathcal C_R$ is given.

Mather--Yau \cite{MY} use the Tjurina algebra for isolated hypersurface germs. For arbitrary analytic hypersurface germs Gaffney--Hauser \cite[Part~I, \S2, pp.~435--436]{GH} use $(F)+\mathfrak m J(F)$, where $\mathfrak m=(z_1,\ldots,z_n)$ and $J(F)$ is the gradient ideal. In $HH^0(\mathcal C_R)$ the Tjurina algebra occurs as the quotient by the ideal of positive Koszul degrees (Lemma~\ref{cat:HH}).

For nonzero polynomials of order at least three, Efimov \cite[Theorem~8.1]{Efi} proves formal right equivalence if a zigzag of quasi-isomorphisms of the $\mathbb Z/2$-graded point algebras induces the identity on exterior cohomology. The substitution is tangent to the identity. No isolatedness hypothesis is needed. Efimov suggests removing the marking over $\mathbb C$ \cite[Remark~8.3]{Efi}.

We first work over $\mathbb C$. A Morita equivalence need not send one stabilized residue field to the other. We use Hochschild cohomology to compare the dg endomorphism algebras of their primitive summands up to quasi-isomorphism (Proposition~\ref{cat:point}). We use Smith's classification \cite[Theorem~3]{Smith} to describe their minimal models. The period can vary under the comparison, giving the term $bH$ in the equation for a path of residual potentials
\[
 \dot H=\sum_i a_i\,\partial_iH+bH .
\]
Along the flow $\phi_\tau$ of $-\sum_i a_i\partial_i$, the series $H_\tau\circ\phi_\tau$ satisfies a linear equation with coefficient $b_\tau\circ\phi_\tau$. Its solution is a unit times $H_0$. We then descend the contact equivalence to $k$.

\subsection{Threefold contractions}
Take $k=\mathbb C$. Let $f:X\to\operatorname{Spec}R$ be a projective crepant birational morphism from a regular threefold to a complete local compound Du Val (cDV) singularity, with fibres of dimension at most one. A basic tilting generator containing $\mathcal O_X$ has pushforward $R\oplus M$ \cite{VdB}. Let $e$ be the idempotent corresponding to $R$ in $\Lambda=\operatorname{End}_R(R\oplus M)$. The derived and ordinary contraction algebras are, respectively,
\[
 Q=\Lambda/^{\mathbf L}\Lambda e\Lambda,\qquad
 A=H^0Q=\Lambda/\Lambda e\Lambda
     \cong\underline{\operatorname{End}}_R(M).
\]
The underline denotes endomorphisms modulo maps through free modules. Since the dimension is fixed, the dg Morita class of $Q$ determines $R$ by Proposition~\ref{cat:quotient}.

\smallskip
\noindent\emph{How much of $Q$ is needed to reconstruct $R$?} \smallskip

In the table we seek the complete local $\mathbb C$-algebra $R$ up to isomorphism and count components of the reduced closed fibre. The last row concerns noncommutative crepant resolutions (NCCRs). We define $\mathcal K(Q)$ in \S\ref{intro:postnikov}.

\begin{center}
\smallskip
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Geometric setting & Reconstruction of $R$ & Reference\\
\midrule
Curve-to-point & $A$ suffices & Corollary~\ref{geom:isolated}\\
Divisor-to-curve, one component & $A$ suffices & Corollary~\ref{geom:onecurve}\\
Divisor-to-curve, several components & Even $H^\bullet(Q)$ may not suffice & Theorem~\ref{d5:counterexample}\\
Threefold hypersurface with an NCCR & $(A,\mathcal K(Q))$ suffices & Theorem~\ref{geom:higher}\\
\bottomrule
\end{tabular*}\par\smallskip
\end{center}

For isolated cDV singularities admitting crepant resolutions the first row recovers the base-reconstruction assertion of the Donovan--Wemyss conjecture, proved by Jasso--Keller--Muro \cite[proof of Conjecture~A following Theorem~3.1.1]{JKM} and, by a different method, by Karmazyn--Lepri--Wemyss \cite[Corollary~7.2 and Theorem~8.13]{KLW}.

When a divisor contracts to a curve, $A$ still determines $R$ if the reduced closed fibre is a single $\mathbb P^1$. In the $D_5$ family of \S\ref{d5:section}, the graded algebras $H^\bullet(Q)$ are isomorphic, including the products of odd classes. The $\operatorname{Aut}(A)$-orbits of $\mathcal K(Q)$ distinguish the bases.

\Needspace{8\baselineskip}

\subsection{The first Postnikov class}\label{intro:postnikov}
Let $R$ be a singular normal three-dimensional complete local hypersurface over $\mathbb C$ with $\dim\operatorname{Sing}R\le1$. Suppose $\Lambda=\operatorname{End}_R(R\oplus M)$ is a basic NCCR as in \S\ref{sec:intrinsic-geometry}, and form $Q$ and $A$ as above. On the graded space $A\oplus(H^{-1}Q)[1]$ of a minimal model of $\tau_{\ge-1}Q$, degree considerations leave only one possible higher product, a Hochschild cocycle
\[
 m_3:A^{\otimes3}\longrightarrow H^{-1}Q .
\]

To compare these classes we need a common description of the coefficients. Let $\omega_A$ be the $k$-linear dual of the first local cohomology of $A$ at the Jacobson radical of its centre (\S\ref{geom:dual}). Put $\bar A=A/A_{\rm fl}$, where $A_{\rm fl}$ is the largest finite-dimensional ideal. By Proposition~\ref{geom:odd} there is a bimodule isomorphism $\iota:H^{-1}Q\to\omega_A$. Changing $\iota$ multiplies $\iota_*[m_3]$ by a unit of $Z(\bar A)$. Thus the cyclic submodule
\[
 \mathcal K(Q)=Z(\bar A)\,\iota_*[m_3]\subseteq HH^3(A,\omega_A)
\]
is independent of the choice. Conversely, for fixed $A$ this submodule determines the $Z(\bar A)^\times$-orbit of the class (Lemma~\ref{geom:cyclic-orbit}). An isomorphism $\phi:A_1\to A_2$ induces a map $\phi_*:HH^3(A_1,\omega_{A_1})\to HH^3(A_2,\omega_{A_2})$ by applying $\phi^{-1}$ to the inputs and the induced coefficient isomorphism of \S\ref{geom:dual} to the output.

\Needspace{5\baselineskip}
\begin{mainthm}[Theorem~\ref{geom:higher}]\label{intro:three}
For two such NCCRs, a specified isomorphism $\phi:A_1\to A_2$ lifts to a zigzag of quasi-isomorphisms of derived quotients inducing $\phi$ if and only if $\phi_*\mathcal K(Q_1)=\mathcal K(Q_2)$. In particular the pair $(A,\mathcal K(Q))$ determines the complete local ring $R$.
\end{mainthm}

Write $P_rQ=\tau_{\ge-r}Q$. The passage from $P_1Q$ to $Q$ is a special case of the following finite determination theorem.

\Needspace{5\baselineskip}
\begin{mainthm}[Theorem~\ref{thm:audited-postnikov}]\label{intro:finite}
Let $Q$ be a nonpositive dg algebra over an algebraically closed field $k$. Suppose $H^0Q$ is finite over a central complete noetherian local $k$-algebra with residue field $k$, and each $H^iQ$ is finite on the left over $H^0Q$. Fix an integer $d\ge2$. If $\operatorname{Ext}^p_Q(S,T)=0$ for every $p>d$ and all simple right $H^0Q$-modules $S,T$, then $Q$ is determined up to quasi-isomorphism by
\[
 P_{d-2}Q\quad\text{and}\quad
 \big(\dim_k\operatorname{Ext}^d_Q(S,T)\big)_{S,T}.
\]
\end{mainthm}

More precisely, a given isomorphism of the truncated minimal models extends exactly when the two matrices agree under the induced bijection of simples. For a threefold NCCR as in Theorem~\ref{intro:three}, the derived quotient satisfies
\[
 \operatorname{Ext}^p_Q(S,T)=0\quad(p>3),\qquad
 \dim_k\operatorname{Ext}^3_Q(S,T)=\delta_{S,T}.
\]
Thus for $d=3$ the matrix is the identity. By Theorem~\ref{intro:finite}, a lift of $\phi$ to the minimal first sections extends to the full minimal models.

Hochschild cohomology governs Postnikov extensions \cite{DS,Tab}. The bound in Theorem~\ref{intro:finite} concerns cohomological degrees. For smooth proper dg algebras To\"en \cite[Corollary~1.3]{ToenFin} gives a finite determination result in terms of the arities of the operations.

\subsection{When does the ordinary algebra suffice?}
If the singularity is isolated, $A$ is finite-dimensional. Then $H^{-1}Q\cong\omega_A=0$ and $P_1Q\to A$ is a quasi-isomorphism. For the product of a surface node with a line we have $\omega_A\cong k[[s]]$. Here the first class vanishes for a different reason, namely $HH^3(A,\omega_A)=0$ (Example~\ref{ex:node}).

\Needspace{10\baselineskip}
\begin{mainthm}[Corollary~\ref{geom:onecurve} and Theorem~\ref{d5:counterexample}]\label{intro:curves}
Let $f:X\to\operatorname{Spec}R$ be a projective crepant birational morphism from a regular threefold to a complete local complex cDV singularity, with fibres of dimension at most one.
\begin{enumerate}
\item If the reduced closed fibre is a single $\mathbb P^1$, the ordinary contraction algebra determines $R$ among such contractions.
\item There is a one-parameter family with reduced closed fibre of type $D_5$ for which all the graded algebras $H^*Q$ are isomorphic and the bases are pairwise nonisomorphic.
\end{enumerate}
\end{mainthm}

In the nonisolated case of (i), Brown--Wemyss \cite[Corollary~9.4(2)(b)]{BWclass} give a list of ordinary contraction algebras, each with a weighted homogeneous presentation. By \S\ref{sec:ordinary-completed-quotients}, $Q$ is quasi-isomorphic to a completed Ginzburg algebra. To determine its minimal potential up to right equivalence we prove that a common homogeneous Jacobian ideal suffices. We apply the orbit argument of Hua--Zhou \cite{HZ} at each order and choose compatible automorphisms. This also works for infinite-dimensional trace spaces, where finite determinacy fails \cite[Theorem~1.1]{HZtrace}.

For (ii) we vary an arc on a root hyperplane in the Cartan space of type $D_5$. Adding a central square-zero element to $t$ and changing the arrows gives isomorphisms of the ordinary algebras over $\mathbb C$. We extend them to the odd part and check the products of two odd elements. In the equations of the bases, a change of coordinates removes the variation of weight $21$, but a nonzero class remains in weight $22$ modulo the extended contact ideal. It distinguishes the bases. The assertion about $\operatorname{Aut}(A)$-orbits then follows from Theorem~\ref{intro:three} (Corollary~\ref{d5:first-postnikov}).

\subsection{Conventions}
All algebra maps and equivalences are linear over the indicated field, and gradings are cohomological. Two dg categories are dg Morita equivalent if their enhanced categories of perfect modules are equivalent. A thick subcategory carries the induced dg enhancement.

We call two dg algebras quasi-isomorphic if a zigzag of unital dg algebra quasi-isomorphisms connects them. Over a field this amounts to an isomorphism of their strictly unital minimal $A_\infty$ models. Indeed, if $H^*(D)\ne0$, choose cycle representatives sending the class of the unit to $1_D$. Transfer gives strictly unital quasi-isomorphisms in both directions between $D$ and its minimal model \cite[Proposition~3.2.4.1 and Remark~3.2.4.2]{LH}. Between minimal models, a quasi-isomorphism has invertible unary part and hence an inverse by recursion on arity. Conversely, the adjunction of \cite[Remark~3.3 and Proposition~3.5]{COS} realizes an isomorphism of minimal models by a dg zigzag, as in the proof of Theorem~\ref{geom:higher}. For acyclic $D$, use $D\to0$.

Unless otherwise stated, tensor products are ordinary and we use all algebraic Hochschild cochains over the ground field. We complete graded objects one cohomological degree at a time.

\section{The category supported at the closed point}

\label{cat:section}

Throughout this section a hypersurface means
\[
 R=k[[z_1,\ldots,z_n]]/(F),\qquad 0\ne F\in(z_1,\ldots,z_n)^2,
\]
where $k$ is algebraically closed of characteristic zero. We regard all dg categories as $\mathbb Z$-graded and $k$-linear. We impose no linearity over a periodicity ring on the equivalences. Write $\mathcal C_R$ for the idempotent-complete dg subcategory generated by the residue field in the dg singularity category. Choose formal coordinates in which
\begin{equation}\label{cat:splitting}
 F=\sum_{i=1}^a y_iw_i+\epsilon t^2+h(x_1,\ldots,x_l),
 \qquad \epsilon\in\{0,1\},\quad h\in(x)^3,
\end{equation}
where $h$ may vanish identically. We count all $l$ residual variables, including those absent from $h$.

\Needspace{12\baselineskip}
\begin{theorem}\label{cat:main}
For two such hypersurfaces the following conditions are equivalent.
\begin{enumerate}
\item Their dg categories supported at the closed point are dg Morita equivalent over $k$.
\item The residual series in \eqref{cat:splitting} are formally contact equivalent, and the quadratic ranks have the same parity.
\item After adjoining hyperbolic pairs to the lower-dimensional equation, the complete local hypersurface rings are isomorphic.
\item Their full dg singularity categories are dg Morita equivalent over $k$.
\end{enumerate}
Consequently, in fixed dimension the dg Morita class of $\mathcal C_R$ determines $R$ without a choice of object or periodicity class.
\end{theorem}

The difficulty in proving (i)$\Rightarrow$(ii) is that a Morita equivalence need not carry the stabilized residue field $K$ to its counterpart $K'$ on the target. We construct a twist $K_W\in\operatorname{thick}(K)$ such that every target coordinate acts null-homotopically on its image. This allows us to compare the dg endomorphism algebras of primitive summands of $K$ and $K'$ up to quasi-isomorphism (Proposition~\ref{cat:point}). From such an algebra we recover $l$, $\epsilon$ and the contact class of $h$ (Proposition~\ref{cat:pointed}). We take $k=\mathbb C$ until \S\ref{cat:descent}.

\subsection{The absolute diagonal and evaluation}\label{cat:diagonal}

Put $P=\mathbb C[[z_1,\ldots,z_n]]$ and $F_i=\partial F/\partial z_i$. We unfold two-periodic matrix factorizations into $\mathbb Z$-graded factorizations over $P[u^{\pm1}]$, with $|u|=2$ and differential squaring to $uF$. We may compute the dg singularity category in this model by the comparison of Blanc--Robalo--To\"en--Vezzosi \cite[Theorem~2.49(2),(3)]{BRTV} with $X=S=\operatorname{Spec}P$. Indeed, the identity morphism is flat, separated and of finite type, $X$ has the resolution property, and $F$ is a non-zero-divisor. Regularity of $P$ identifies the relative singularity category with the usual one.

Write $F=\sum_i z_i b_i$ with $b_i\in(z)$. For a basis of $V=\mathbb C^n$ let $\varepsilon_i$ denote exterior multiplication by the $i$th basis vector and $\iota_i$ contraction by the dual vector. The stabilization of $k$ is
\[
 K=\left(P[u^{\pm1}]\otimes\bigwedge V,\quad
        d_K=\sum_i(z_i\iota_i+u b_i\varepsilon_i)\right),
 \qquad |\varepsilon_i|=-1,\quad |\iota_i|=1.
\]
This is Eisenbud's Koszul stabilization \cite[\S7]{Eisenbud} in the form of \cite[Proposition~2.3.1]{PV}, applied to the regular sequence $z_1,\ldots,z_n$ and $F=\sum z_i b_i$. Since $K$ generates $\mathcal C_R$, the dg algebra $B=\operatorname{End}(K)$ is dg Morita equivalent to $\mathcal C_R$.

\Needspace{5\baselineskip}
\begin{lemma}\label{cat:HH}
For absolute Hochschild cohomology over $\mathbb C$, computed with algebraic cochains, there is an isomorphism of graded algebras
\[
 HH^*(B)\cong
 H^*\big(P[u^{\pm1}]\otimes\bigwedge(\xi_0,\ldots,\xi_n),d\big),
 \qquad d\xi_0=uF,\quad d\xi_i=uF_i,
 \qquad |\xi_i|=1.
\]
In particular $HH^0(B)$ is local and has a nilpotent ideal with quotient $P/(F,F_1,\ldots,F_n)$.
\end{lemma}

\begin{proof}
We adapt Dyckerhoff's calculation with the stabilized diagonal \cite[Proposition~6.3 and \S6.2]{Dyc} to $\mathcal C_R$. We first realize the diagonal bimodule by a factorization $\Delta$, then compute its derived endomorphisms and their product.

In $B\otimes_{\mathbb C}B^{\rm op}$ the two copies of the period are independent. Write them as $u$ and $su$, so that $s$ has degree zero, and denote the two sets of coordinates by $z$ and $y$. We complete in $(z,y)$, allowing a Laurent polynomial in $s$ as the coefficient of each monomial in $z,y$. Set
\[
 S_0=\mathbb C[s,s^{-1}][[z,y]],\quad S=S_0[u^{\pm1}],\quad
 Y=K(z,u)\otimes K(y,su)^*,\quad L=\operatorname{End}(Y).
\]
The actions on $K(z,u)$ and $K(y,su)^*$ give a map $B\otimes_{\mathbb C}B^{\rm op}\to L$. To check that it is a quasi-isomorphism, write $b_i=\sum_j b_{ij}z_j$. The corrected contractions $\iota_i-u\sum_j b_{ij}\varepsilon_j$ are cycles \cite[Proposition~4.3.1]{PV}. Their ordered products followed by ordered products of the $\varepsilon_j$ give a basis in which the remaining differential is $d\varepsilon_j=z_j$. Use the dual operators in the second factor with $y,su$ in place of $z,u$. The Koszul complexes on $z,y$ give the same cohomology basis over $\mathbb C[u^{\pm1},(su)^{\pm1}]$ before and after completion, and the map preserves the basis representatives.

On the diagonal the periods agree, so $s=1$, and the coordinates satisfy $z=y$. Set $a_0=1-s$ and $a_i=z_i-y_i$ for $i>0$. For the diagonal factorization take $b_0=F(y)$ and
\[
 b_i=\int_0^1F_i(y+v(z-y))\,dv\quad(i>0).
\]
Integrating coefficientwise gives $\sum a_ib_i=F(z)-sF(y)$. Let $\Delta$ be the Koszul factorization of $u(F(z)-sF(y))$ with differential $\sum(a_i\iota_i+u b_i\varepsilon_i)$. Put $\Phi=\operatorname{Hom}(Y,-)$, with values in right dg $L$-modules. Projecting $\Delta$ onto exterior degree zero and reducing modulo $(a)$ induces an augmentation $\Phi\Delta\to B$. Indeed, on the diagonal we identify $\operatorname{Hom}(K\otimes K^*,P[u^{\pm1}])$ with $B$ by evaluation. Restricting scalars along the map above makes the augmentation a map of bimodules.

To prove that the kernel is acyclic, first use only the Koszul differential on the regular sequence $a$. For this differential the kernel has a $\mathbb C$-linear contraction $h$ raising exterior degree in $\Delta$ by one. Every other term of the morphism differential $d$ preserves or raises this degree. Hence $dh+hd=1+N$, where $N$ is nilpotent because exterior degree is bounded. Since $1+N$ commutes with $d$, the operator $h(1+N)^{-1}$ contracts the kernel.

To compute derived endomorphisms by dg Yoneda we approximate $\Delta$ by objects of $\operatorname{thick}(Y)$. The shift in the first approximation comes from the dual factor of $Y$.

Set $I=(z,y)$ and let $K_y^-$ be obtained from $K(y,su)$ by changing the signs of the exterior multiplication terms. Thus $(d_y^-)^2=-suF(y)$. The coefficient of the top exterior monomial in $\alpha\wedge\beta$ defines a pairing $K_y^-\otimes K(y,su)\to S[n]$. Indeed
\[
 \langle d_y^-\alpha,\beta\rangle+
 (-1)^{|\alpha|}\langle\alpha,d_y\beta\rangle=0
\]
by the derivation rule for contractions and cancellation of the two exterior multiplication terms. Since the top monomial has degree $-n$, this perfect pairing identifies
\[
 K(y,su)^*\cong K_y^-[-n],\qquad
 Y[n]\cong K(z,u)\otimes K_y^- .
\]
Projecting the last tensor product onto exterior degree zero and reducing modulo $I$ augments $Y[n]$ to $S/I$. On $Y$ this selects exterior degree zero in the $z$ factor and the dual of the top exterior power in the $y$ factor. For every finite free factorization $U$ of $u(F(z)-sF(y))$, the resulting map
\[
 \operatorname{Hom}(U,Y[n])\longrightarrow\operatorname{Hom}(U,S/I)
\]
is a quasi-isomorphism by the same contraction argument as above. Thus $Y$ represents $\operatorname{Hom}(-,S/I)[-n]$ up to quasi-isomorphism, and $\operatorname{thick}(Y[n])=\operatorname{thick}(Y)$. The earlier map $\Phi\Delta\to B$ pairs $K$ with $K^*$ on the diagonal, so it has degree zero without this shift.

For $r\ge1$ let $T_r$ be the ordinary Koszul complex on $z_i^r,y_i^r$, ending in degree zero, and put $\Delta_r=\Delta\otimes T_r^*$. We claim that $\Delta_r\in\operatorname{thick}(Y)$. For $r=1$ the augmentation of $T_1$ induces a quasi-isomorphism natural in $U$
\[
 \operatorname{Hom}(U,\Delta\otimes T_1)
 \xrightarrow{\ \sim\ }\operatorname{Hom}(U,\Delta/I\Delta).
\]
Modulo $I$ the differential of $\Delta$ is $(1-s)\iota_0$. Thus the dg module on the right is a finite sum of shifts of the cone of multiplication by $1-s$ on $\operatorname{Hom}(-,S/I)$. Replacing the latter by $\operatorname{Hom}(-,Y[n])$ and applying dg Yoneda shows that $\Delta\otimes T_1$ lies in $\operatorname{thick}(Y)$. Since $T_1^*\cong T_1[-2n]$, so does $\Delta_1$. For each coordinate $x$, the triangle of cones for $x^{j+1}=x\circ x^j$ expresses the cone of $x^{j+1}$ as an extension of the cones of $x^j$ and $x$. Tensor this triangle with the remaining Koszul factors and increase the exponents one at a time. This proves the claim for every $r$.

Since $Y$ is finite free, $\Phi\Delta_r=\Phi\Delta\otimes T_r^*$. Send each generator of $T_{r+1}$ to the corresponding generator of $T_r$ times its coordinate. This makes the $T_r^*$ a direct system whose colimit is the stable \v{C}ech complex for $I$. Precomposing with the Koszul homotopies on $Y$ makes multiplication by each $z_i,y_i$ null-homotopic on $\Phi\Delta$. Hence all the terms involving localizations in the \v{C}ech complex become acyclic after tensoring with $\Phi\Delta$. The augmentation therefore induces a quasi-isomorphism $\operatorname{hocolim}_r\Phi\Delta_r\simeq\Phi\Delta$.

Applying $\operatorname{RHom}_L(-,\Phi\Delta)$ gives
\[
\begin{aligned}
 \operatorname{RHom}_L(\Phi\Delta,\Phi\Delta)
 &\simeq\operatorname{holim}_r
     \operatorname{RHom}_L(\Phi\Delta_r,\Phi\Delta)\\
 &\simeq\operatorname{holim}_r\operatorname{Hom}(\Delta_r,\Delta)\\
 &\cong\operatorname{holim}_r
       \bigl(\operatorname{End}(\Delta)\otimes T_r\bigr)
 \simeq\operatorname{End}(\Delta).
\end{aligned}
\]
The second line uses the dg Yoneda map $\operatorname{Hom}(\Delta_r,\Delta)\to \operatorname{RHom}_L(\Phi\Delta_r,\Phi\Delta)$, a quasi-isomorphism since $\Delta_r\in\operatorname{thick}(Y)$. The third uses finite free duality for $T_r$. Tensoring with the bounded Koszul resolution $T_r$ computes reduction modulo $(z_i^r,y_i^r)_i$. These quotients have surjective transition maps and $\operatorname{End}(\Delta)$ is degreewise finite free and complete over $S_0$, which gives the last comparison.

Under these identifications, applying $\Phi$ to an endomorphism of $\Delta$ and precomposing with $\Phi\Delta_r\to\Phi\Delta$ gives its reduction modulo $(z_i^r,y_i^r)_i$. Thus the map from $\operatorname{End}(\Delta)$ to the derived endomorphisms of $\Phi\Delta$ induced by $\Phi$ is itself a quasi-isomorphism. It preserves composition, so we can compute the Hochschild product by composing endomorphisms of $\Delta$.

Write $b_i=g_i(y)+\sum_jh_{ij}a_j$, where $g=(F,F_1,\ldots,F_n)$, $h_{0j}=h_{i0}=0$ and $h_{ij}|_{a=0}=F_{ij}/2$ for $i,j>0$. Here $F_{ij}$ denotes the second derivative of $F$ with respect to $y_i,y_j$. The corrected contractions $c_i=\iota_i-u\sum_jh_{ij}\varepsilon_j$ satisfy
\[
 dc_i=ug_i,\qquad d\varepsilon_i=a_i,\qquad
 c_ic_j+c_jc_i=-u(h_{ij}+h_{ji}).
\]
Use antisymmetrized products of the $c_i$ followed by ordered products of the $\varepsilon_i$ as a basis. The $\varepsilon_i$ form the Koszul resolution of $S/(a)$. Thus projection to $\varepsilon$-degree zero followed by reduction modulo $(a)$ is a quasi-isomorphism of complexes to the one in the statement, with $c_i$ corresponding to $\xi_i$.

To compute the product, lift cycles by antisymmetrization. Modulo $(a)$ the anticommutator formula above gives the exterior product plus terms involving contractions with the Hessian. For a Koszul cycle $v$ and $j>0$, differentiate $dv=0$ with respect to $y_j$. The derivative of $uF$ contributes $uF_j\iota_0v=d(\xi_j\iota_0v)$, so
\[
 u\sum_{i>0}F_{ij}\iota_i v
   =-d\big(\partial_{y_j}v+\xi_j\iota_0v\big).
\]
In each correction term, fix one Hessian contraction and sum over its first index. The displayed identity makes the resulting factor a boundary. All remaining contractions anticommute with $d$, so they carry boundaries to boundaries and cycles to cycles. Hence composition induces the exterior product on cohomology. In degree zero the classes of positive exterior degree form a nilpotent ideal, and the quotient is the local ring $P/(F,F_1,\ldots,F_n)$.
\end{proof}

To compute the action of $HH^*(B)$ on $K$, choose a representative of the contact class of $F$ of the form
\[
 F=f(x_1,\ldots,x_m)
       \quad\hbox{in }\mathbb C[[x_1,\ldots,x_m,s_1,\ldots,s_r]],
\]
with $r$ maximal. We call the $s_i$ the omitted variables. Choose the Koszul presentation $d_K=d_{K_f}+\sum s_i e_i$, where $e_i$ is contraction in the $s_i$ direction. The Koszul calculation for the $s_i$ gives a quasi-isomorphism of dg algebras
\[
 B_0=\operatorname{End}(K_f)\otimes\bigwedge(e_1,\ldots,e_r)
      \longrightarrow\operatorname{End}(K).
\]
The characteristic map evaluates a Hochschild class at an object by taking the zero-ary component of a representing cocycle \cite[Proposition~2.7 and \S4.3]{Lowen}. In $B_0$ the contractions $e_i$ and the elements $u^{\pm1}$ are strictly graded-central cycles. Viewed as zero-ary cochains, they exhibit $C=\mathbb C[u^{\pm1}]\otimes\bigwedge(e_1,\ldots,e_r)$ as a subalgebra of the image. For the reverse inclusion we use the Koszul cycles of Lemma~\ref{cat:HH}.

\Needspace{5\baselineskip}
\begin{lemma}\label{cat:evaluation}
The characteristic map $\chi_K:HH^*(B_0)\to H^*(B_0)$ has image $C$. Its kernel is closed under the Gerstenhaber bracket. The strict zero-ary cochains from $C$ have pairwise zero brackets.
\end{lemma}

\begin{proof}
Maximality of $r$ implies that every relation $af+\sum_{i=1}^m v_i\partial_{x_i}f=0$ in $\mathbb C[[x_1,\ldots,x_m]]$ has $v_i(0)=0$ for all $i$. Indeed, suppose $v_j(0)\ne0$ and set $V=\sum_i v_i\partial_{x_i}$. Flow formally along $V$ from the section $x_j=0$, using $y_1$ for the flow parameter and $y_2,\ldots,y_m$ for coordinates on the section. The Jacobian of the flow map at the origin is invertible since $v_j(0)\ne0$. In the new coordinates $V=\partial_{y_1}$, and the pullbacks of $f,a$ satisfy $\partial_{y_1}\widetilde f=-\widetilde a\,\widetilde f$. Solve
\[
 \partial_{y_1}b=\widetilde a b,\qquad b|_{y_1=0}=1.
\]
In characteristic zero we can solve for both the flow and $b$ recursively in $y_1$. Then $b$ is a unit and $\partial_{y_1}(b\widetilde f)=0$. Extending the coordinate change by the identity on the $s_i$ gives a contact-equivalent equation independent of $y_1,s_1,\ldots,s_r$, contradicting maximality of $r$.

Evaluation at $K$ depends only on the constant terms of the coefficients of a Koszul cycle. To see this, suppose all coefficients lie in the maximal ideal of $P$. Apply the antisymmetrized lift of the cycle to a cocycle in $\Phi\Delta$ lifting $1\in B$ and then augment to $B$. This computes the action on the unit of the diagonal bimodule. Every entry of the resulting endomorphism matrix lies in the maximal ideal. Reduction modulo that ideal is injective on $H^*(B)$, since the ordered products of corrected contractions have linearly independent pure contraction terms after reduction. Thus the evaluation vanishes.

Work coefficientwise in the Laurent powers of $u$. Write $\bar v$ for the constant part of a cycle $v$ and $V_0$ for the space of constant parts of one-cycles for $(F,\partial F)$. If $v$ has exterior degree $p\ge1$, contracting it by any $p-1$ constant covectors gives a one-cycle, since contractions anticommute with the Koszul differential. Each such contraction of $\bar v$ lies in $V_0$. In a basis adapted to $V_0$, a monomial involving a vector outside $V_0$ must have zero coefficient, as we see by contracting against the other $p-1$ indices. Hence $\bar v\in\bigwedge^p V_0$.

Choose one-cycles lifting a basis of $V_0$. A linear combination of their products has constant part $\bar v$ and therefore the same evaluation as $v$. Evaluation is multiplicative, and the strict zero-ary cocycle $u$ evaluates to $u$. It remains to evaluate a one-cycle $(a,v_1,\ldots,v_n)$.

Put $U=su$. To vary the first factor of $Y$ while fixing the second, differentiate in $a_0=1-s$, $a_i=z_i-y_i$ with $y,U$ fixed. The augmentation $\Phi\Delta\to B$ in Lemma~\ref{cat:HH} is surjective on cochains with acyclic kernel. Hence the identity of $K$ lifts to a closed degree-zero map $M:Y\to\Delta$. Its exterior degree-zero component $M_{\varnothing}$ restricts on the diagonal to the evaluation pairing of $K$ with its dual. Write $M_i$ for the coefficient of the $i$th exterior generator. In exterior degree zero the identity $d_\Delta M=M d_Y$ reads
\[
 \sum_{i=0}^n a_i M_i=M_{\varnothing}d_Y .
\]
Differentiate with respect to $a_i$ and set all $a_j=0$. On the diagonal $M_i$ is the sum of $(\partial_{a_i}M_{\varnothing})d_Y$, which is a boundary, and $M_{\varnothing}\partial_{a_i}d_Y$. Under the evaluation pairing the latter corresponds, up to the sign convention for duals, to the derivative of the differential on the first factor. Only the contraction term of $c_i$ survives augmentation, so it selects $M_i$. Since $u=U/(1-a_0)$, our one-cycle acts, up to this common sign, by
\[
 D(d_K),\qquad D=\sum v_i\partial_{z_i}+a u\partial_u.
\]
The term $au\partial_ud_K$ vanishes modulo the maximal ideal. Setting $s_1=\cdots=s_r=0$ in the syzygy gives a relation on $f$, so the first paragraph gives $v_{x_i}(0)=0$ for every $i$. Thus $D(d_K)$ reduces to $\sum_j v_{s_j}(0)e_j$. Injectivity of reduction on $H^*(B)$ puts the evaluation in $C$. Together with multiplicativity and the strict zero-ary representatives this proves $\operatorname{im}\chi_K=C$.

For any cocycle representing a class in the kernel, the zero-ary component is exact. Subtracting the differential of a zero-ary cochain gives a representative with only positive arities. The bracket of two cochains of positive arity still has positive arity. Hence the kernel is closed under brackets. Two zero-ary cochains admit no insertions into one another, so the strict representatives from $C$ have pairwise zero brackets.
\end{proof}

\subsection{Changing the representative of the point}
Even a Morita autoequivalence can change the action of an omitted coordinate on $K$. For example, take $F=x^2$ in $\mathbb C[[x,s_1,s_2,s_3]]$. The cycle $W=u^{-1}e_1e_2e_3$ has degree one and $W^2=0$, so $d_K+W$ has the same square as $d_K$. With differential $d_K$, exterior multiplication in the first omitted direction is a null-homotopy for $s_1$. With differential $d_K+W$ its boundary is $s_1+u^{-1}e_2e_3$. Thus on the twisted object multiplication by $s_1$ represents $-u^{-1}e_2e_3$. The following lemma shows that this class is nonzero and computes the effect of such a twist on evaluation.

\Needspace{5\baselineskip}
\begin{lemma}\label{cat:twist}
Let $(e)=(e_1,\ldots,e_r)$ in $C$. For $W\in(e)^3\cap C^1$ and $t\in\mathbb C$, the object $K_t=(K,d_K+tW)$ belongs to $\operatorname{thick}(K)$ and the inclusion $B_0\to\operatorname{End}(K_t)$ is a quasi-isomorphism. Under this comparison, for every $\beta\in HH^*(B_0)$ we have
\[
 \chi_{K_t}(\beta)=
 \chi_K\big(\exp(\epsilon_{\rm bar}t\operatorname{ad}_W)\beta\big),
 \qquad \epsilon_{\rm bar}\in\{1,-1\}.
\]
The suspension convention for zero-ary cochains fixes a single sign for all $W$.
\end{lemma}

\begin{proof}
First work over $\mathbb C[t]$. The element $W$ is a closed odd element of the graded centre of $B_0$, so $d_K+tW$ has the same square as $d_K$. Exterior multiplication still gives null-homotopies for the $x_i$. In an omitted direction its boundary is $s_i+t\partial_{e_i}W$. Since $\partial_{e_i}W$ lies in the nilpotent ideal $(e)^2$, some power of $s_i$ acts null-homotopically. Choose such a power for each coordinate. Tensoring $K_t$ with the Koszul complex on these powers gives a direct sum of shifts of $K_t$ containing $K_t$ itself, since each successive cone splits. By the cone triangles of Lemma~\ref{cat:HH}, it suffices to show that tensoring $K_t$ with the Koszul complex on the coordinates themselves gives an object of $\operatorname{thick}(K[t])$.

Koszul augmentation identifies this tensor product with the stabilization of the reduction of $K_t$ at the coordinate origin. The reduced differential is $tW$. Each monomial of $W$ lowers exterior degree by at least three, so the submodules of exterior degree at most $p$ form a finite filtration with zero differential on the successive quotients. These quotients are sums of shifts of the residue module over $\mathbb C[t]$. Their stabilizations are sums of shifts of $K[t]$, proving the assertion.

To evaluate the same Hochschild class at $K[t]$ and $K_t$, label these objects $0$ and $1$, respectively. Set $W_0=0$ and $W_1=W$. In our dg model the morphism complex from $i$ to $j$ has underlying graded module $B_0[t]$ and differential
\[
 d_{ij}(b)=d_{B_0}(b)+t(W_jb-(-1)^{|b|}bW_i).
\]
The inclusions into the four morphism complexes of the factorizations are quasi-isomorphisms. To see this, write the matrix entries in the ordered basis of contractions and exterior multiplications in the omitted directions. Give a monomial weight equal to the number of these contractions minus the number of these exterior multiplications. Filter both sides by weight at least $p$. The differential from $K_f$ preserves weight, the Koszul differential on the $s_i$ raises it by one, and the terms in $W_i,W_j$ raise it by at least three. Taking cohomology first for the differential from $K_f$ and then for the Koszul differential gives $H^*\operatorname{End}(K_f)\otimes\bigwedge(e_i)[t]$ on both sides. Each inclusion induces the identity at this stage, and the filtration is finite. For $i=j$ graded centrality makes the perturbation vanish on $B_0[t]$.

Since $K_t\in\operatorname{thick}(K[t])$, restriction to object zero induces an isomorphism on Hochschild cohomology relative to $\mathbb C[t]$. Thus $\beta\otimes1$ extends uniquely as a class to the two-object category. Evaluating this extension at object one gives an element of $H^*(B_0)[t]$.

To compute this element modulo $t^N$, apply Lowen's brace formula \cite[Propositions~3.11 and~3.13, Remark~3.12]{Lowen} to two copies of $K$ with twists $tW_i$. It inserts the suspended twists in all gaps of a cochain. Each insertion contributes a factor of $t$, so only finitely many insertions survive. The formula gives the differential $d_{ij}$ above and restricts to the identity at object zero. Hence it represents the extension of $\beta$ modulo $t^N$. At object one, iterating the bracket with the zero-ary cochain $W$ counts each set of $j$ insertions $j!$ times. Thus the formula acts by $\exp(\epsilon_{\rm bar}t\operatorname{ad}_W)$, with the sign fixed by the suspension convention. Taking the zero-ary component gives the asserted equality modulo $t^N$.

The evaluation on the left is polynomial in $t$ by the relative comparison. On the right the derivation rule for the bracket gives $\operatorname{ad}_W(HH^*(B_0))\subseteq(e)^2 HH^*(B_0)$ and $\operatorname{ad}_W(C)=0$. Each iteration adds at least two factors from $(e)$, so the exponential is polynomial as well. Equality modulo every $t^N$ gives equality over $\mathbb C[t]$. Specialize $t$ to any scalar. Replacing $W$ by $-W$ reverses the sign in the exponential.
\end{proof}

In the example above the quasi-isomorphism at $t=1$ shows that $-u^{-1}e_2e_3$ survives in $H^0\operatorname{End}(K_1)$. Thus $K_1$ is nonzero and supported at the closed point, so it generates $\mathcal C_R$ by \cite[Theorem~6.6]{Tak}. The two quasi-isomorphisms from $B_0$ in Lemma~\ref{cat:twist} at $t=0,1$ now give a Morita autoequivalence taking $K$ to $K_1$.

A \emph{primitive summand} of $K$ is the image of a primitive idempotent of $H^0\operatorname{End}(K)$.

\Needspace{5\baselineskip}
\begin{proposition}\label{cat:point}
The dg Morita class of $\mathcal C_R$ determines, up to quasi-isomorphism, the dg endomorphism algebra of a primitive summand of the stabilized residue field.
\end{proposition}

\begin{proof}
Fix a dg Morita equivalence $\mathcal F$ from $\mathcal C_R$ to $\mathcal C_{R'}$ and write $K,K'$ for the stabilized residue fields. Choose coordinates with $r,r'$ omitted variables as in Lemma~\ref{cat:evaluation}. We seek a twist $K_W$ on whose image $\mathcal F(K_W)$ every target coordinate acts null-homotopically.

Pull the target coordinates back to $z_i\in HH^0(B_0)$, listing the omitted ones first. The derivatives in those directions pull back to $v_j\in HH^1(B_0)$ satisfying
\[
 [z_i,z_j]=0,\qquad [v_j,z_i]=\delta_{ji}
                   \quad(1\le j\le r').
\]
Indeed, on the target take entrywise differentiation with respect to $s'_j$ as the unary part of the cocycle that pulls back to $v_j$. Its commutator with the differential on $\operatorname{End}(K')$ is the inner derivation by $\partial_{s'_j}d_{K'}$. Differentiating $d_{K'}^2=uF'$ shows that this endomorphism is closed since $\partial_{s'_j}F'=0$. Use it as the zero-ary term with the sign that cancels the inner derivation. This gives a Hochschild cocycle whose bracket with a scalar coordinate comes entirely from the unary term.

View $\mathcal F(K)$ and $K'$ in the target perfect category. By Keller's theorem \cite[\S4.6(b),(c)]{KellerDI}, restriction to either generator is invertible in the homotopy category of $B_\infty$-algebras and thus preserves brackets. The action of a target class on $\mathcal F(X)$ corresponds to that of its pullback on $X$, since both are obtained by tensoring with the endomorphism of the diagonal.

The target coordinates have zero residue in the Tjurina algebra. By Lemma~\ref{cat:HH} their pullbacks $z_i$ belong to the unique maximal ideal of $HH^0(B_0)$, the kernel of $HH^0(B_0)\xrightarrow{\chi_K}C^0\to\mathbb C$. Thus $c_i=\chi_K(z_i)$ has zero constant term. Since $C^0$ has only even exterior degrees, $c_i\in(e)^2$.

To compare $r$ and $r'$, define matrices $J$ of size $r\times r'$ and $V$ of size $r'\times r$ by
\[
 J_{pi}=\operatorname{const}\chi_K([e_p,z_i]),\qquad
 \chi_K(v_j)\equiv\sum_p V_{jp}e_p\pmod{(e)^2}.
\]
Here $\operatorname{const}$ takes exterior degree zero, and $J$ uses only the first $r'$ coordinates. Via the strict zero-ary representatives of Lemma~\ref{cat:evaluation}, regard $\chi_K(v_j)$ and $c_i$ as Hochschild classes. Both $v_j-\chi_K(v_j)$ and $z_i-c_i$ lie in $\ker\chi_K$, so their bracket evaluates to zero. The bracket of the two strict classes also vanishes. Expanding gives
\[
 \chi_K([v_j,z_i])=
 \chi_K([\chi_K(v_j),z_i])+\chi_K([v_j,c_i]).
\]
For $i\le r'$ the degrees of $e_p$ and $u$ give
\[
 \chi_K([e_p,z_i])=J_{pi}+O((e)^2),\qquad
 \chi_K([u,z_i])\in(e).
\]
Apply the derivation rule to each monomial of $\chi_K(v_j)$. Bracketing a Laurent factor $u^m$ with $z_i$ contributes $m u^{m-1}\chi_K([u,z_i])$, raising exterior degree by at least one. Replacing $e_p$ by $\chi_K([e_p,z_i])$ lowers it by at most one. Thus only the linear terms of $\chi_K(v_j)$ contribute to the constant term. The same rule shows that $\chi_K([v_j,c_i])$ has zero constant term since $c_i\in(e)^2$. We obtain $\delta_{ji}=\operatorname{const}\chi_K([v_j,z_i])=\sum_p V_{jp}J_{pi}$. Hence $VJ=I_{r'}$ and $r'\le r$. Applying the argument to $\mathcal F^{-1}$ gives $r=r'$. Since $J$ is now invertible, we may change the omitted target coordinates linearly to make $J=I_r$. We change the derivatives by the dual matrix to preserve $[v_j,z_i]=\delta_{ji}$.

We first make $c_1,\ldots,c_r$ vanish. If any is nonzero, let $d\ge2$ be the least exterior degree occurring among them and $Q_i$ the degree-$d$ part of $c_i$. With $J=I_r$, one twist will cancel all these terms if we can solve $Q_i=\partial_{e_i}W_{d+1}$ simultaneously. As above, expand the bracket after subtracting the strict classes $c_i,c_j$ from $z_i,z_j$ and evaluate. Since $[z_i,z_j]=0$, we obtain $\chi_K([c_i,z_j]+[z_i,c_j])=0$. In exterior degree $d-1$ only brackets with a single $e_p$ contribute, and $J=I_r$ gives $\partial_{e_j}Q_i+\partial_{e_i}Q_j=0$. Thus
\[
 W_{d+1}=\frac1{d+1}\sum_{i=1}^r e_iQ_i,\qquad
 \partial_{e_j}W_{d+1}
 =\frac{Q_j+\sum_i e_i\partial_{e_i}Q_j}{d+1}=Q_j .
\]
The last equality uses the exterior Euler identity in degree $d$. By the same degree count the degree-$d$ part of $\chi_K([W_{d+1},z_j])$ is $Q_j$. Higher commutators have larger exterior degree since $\operatorname{ad}_{W_{d+1}}$ maps into $(e)^d HH^*(B_0)$ and vanishes on $C$. Apply $\exp(-\operatorname{ad}_{W_{d+1}})$ to the coordinate and derivative classes. This cancels the $Q_j$ on evaluation and preserves the bracket identities. It fixes $C$ pointwise and leaves $J$ unchanged, since the corrections to $[e_p,z_i]$ lie in $(e)^d HH^*(B_0)$. Lemma~\ref{cat:twist} realizes this change of evaluation by twisting $K$ with the appropriate sign.

The least remaining exterior degree increases at each step and $(e)^{r+1}=0$, so the procedure terminates. The twists combine into one since their zero-ary classes have pairwise zero brackets. Denote the transformed classes by $\widetilde z_i$ and put $\widetilde c_i=\chi_K(\widetilde z_i)$. We now have $\widetilde c_i=0$ for $i\le r$.

Suppose $\widetilde c_j\ne0$ for some $j>r$, and let $Q_j$ be its lowest nonzero component, of exterior degree $d>0$. For $i\le r$ both $\widetilde z_i$ and $\widetilde z_j-\widetilde c_j$ lie in $\ker\chi_K$. Thus $\chi_K([\widetilde z_i,\widetilde z_j])=0$ gives $\chi_K([\widetilde z_i,\widetilde c_j])=0$. Taking degree $d-1$ and using $J=I_r$ gives $\partial_{e_i}Q_j=0$ for every $i\le r$. The exterior Euler identity then gives $d\,Q_j=\sum_i e_i\partial_{e_i}Q_j=0$, a contradiction. When $r=0$ we already have $c_j=0$ since $C^0=\mathbb C$.

Let $K_W$ be the resulting twist and $L=\mathcal F(K_W)$. For the coordinate classes before applying the exponentials, Lemma~\ref{cat:twist} gives $\chi_{K_W}(z_i)=\widetilde c_i=0$. By naturality of evaluation every target coordinate acts by zero on $L$ in the homotopy category. We may represent $L$ by a minimal matrix factorization, since over a complete local ring the stable category is idempotent complete \cite[Proposition~4.3.8]{Booth} and unit entries split off contractible summands.

Tensor $L$ with the ordinary Koszul complex on the target coordinates. The null-homotopies are linear over the target power-series ring, so the successive cones split. We obtain a direct sum of shifts of $L$ containing $L$ itself.

Koszul augmentation identifies this same tensor product with the stabilization of the reduction of $L$ at the closed point. Minimality makes the reduced differential zero. The reduction is finite-dimensional in each parity, or equivalently of finite rank over $k[u^{\pm1}]$ after unfolding. Hence its stabilization is a finite direct sum of shifts of $K'$. Comparing the two decompositions gives $L\in\operatorname{add}\{K'[j]:j\in\mathbb Z\}$.

To identify the indecomposable summands, split off the hyperbolic pairs among the variables of $f$ on each side. For a pair $yw$ take $b_y=w$, $b_w=0$ in $K$. The closed maps $p=\iota_y-u\varepsilon_w$ and $q=-\iota_w$ satisfy $p^2=q^2=0$ and $pq+qp=u$. Hence the homogeneous matrix units are
\[
 E_{12}=p,\qquad E_{21}=u^{-1}q,\qquad
 E_{11}=u^{-1}pq,\qquad E_{22}=u^{-1}qp .
\]
The off-diagonal units have degrees $1,-1$ and identify the two summands cut out by $E_{11},E_{22}$ up to shift. The basis of corrected contractions shows that each pair contributes a graded matrix factor over $\mathbb C[u^{\pm1}]$. Both idempotents commute with twists in the omitted directions.

Let $p_0$ be the product of the $E_{11}$ for these pairs. In $H^0(p_0\operatorname{End}(K)p_0)$ the elements of positive exterior degree in the residual generators form a nilpotent ideal. The quotient is $\mathbb C$. Indeed, even when a single square remains, the odd Clifford generator squares to a nonzero scalar multiple of the period, so the degree-zero part of the Laurent Clifford factor consists of scalars. Thus this ring is local. The matrix units and Krull--Schmidt now show that all primitive summands of $K$ are shifts of $p_0K$.

The idempotent $p_0$ lies in $B_0$. Taking the $p_0$-corner in
\[
 \operatorname{End}(K)\longleftarrow B_0\longrightarrow
 \operatorname{End}(K_W)
\]
preserves both quasi-isomorphisms, since the corners are direct summands of the complexes and the inclusions respect the projections. Thus $p_0K_W$ and $p_0K$ have quasi-isomorphic dg endomorphism algebras. In particular $H^0\operatorname{End}(p_0K_W)$ is local, so $\mathcal F(p_0K_W)$ is an indecomposable summand of $L$. By Krull--Schmidt it is isomorphic to a shift of a primitive summand of $K'$.

Represent this last isomorphism by a homotopy equivalence. The dg algebra of upper triangular endomorphisms of its cone projects to each diagonal endomorphism algebra. The kernels are acyclic, since they are cones of composition with the equivalence. These projections give quasi-isomorphisms. Shifting preserves the dg endomorphism algebra up to isomorphism, so the two primitive summands have quasi-isomorphic dg endomorphism algebras.
\end{proof}

\section{Recovering the equation}\label{sec:equation}

Proposition~\ref{cat:point} reduces the problem to the corner $p_0Bp_0$ of $B=\operatorname{End}(K)$. We recover the residual series from its higher products.

\subsection{The potential of a primitive summand}

\Needspace{5\baselineskip}
\begin{proposition}\label{cat:pointed}
The dg endomorphism algebra of a primitive summand of the stabilized residue field determines $l$, $\epsilon$ and the contact class of $h$ in \eqref{cat:splitting}.
\end{proposition}

\begin{proof}
Choose the Koszul factorization $K$ as a tensor product for the summands of \eqref{cat:splitting}. Write $K_h$ for the factor of $h$, including the variables absent from $h$, and put $U=\mathbb C[u^{\pm1}]$. Let $C_0=U$ and $C_1=U\langle q\rangle/(q^2-u)$, where $|q|=1$ and $dq=0$. For $t^2$ take $b_t=t$, so $q=\sqrt{-1}(\iota_t-u\varepsilon_t)$ acts on that factor. The actions of $\operatorname{End}(K_h)$ and $C_\epsilon$ commute in the graded sense. Both commute with $p_0$, which acts on the hyperbolic factors. Hence we have a dg algebra map
\[
 \operatorname{End}(K_h)\otimes_U C_\epsilon
       \longrightarrow p_0Bp_0,\qquad a\otimes c\longmapsto p_0acp_0 .
\]
This is a quasi-isomorphism. In the cohomology basis of Lemma~\ref{cat:HH} each hyperbolic pair contributes a graded matrix algebra, and $p_0$ selects its scalar corner. The remaining basis consists of the products of the corrected contractions for $h$ and, if $\epsilon=1$, their multiples by $q$. Thus $H^*(p_0Bp_0)\cong E_\epsilon$, where
\[
 E_0=\bigwedge(\theta_1,\ldots,\theta_l)\otimes\mathbb C[u^{\pm1}],
 \qquad
 E_1=\bigwedge(\theta_1,\ldots,\theta_l)\otimes\mathbb C[q^{\pm1}].
\]
Here $|\theta_i|=|q|=1$, $q\theta_i=-\theta_iq$, and $q^2=u$. In both algebras the ideal $N$ of positive exterior degree is nilpotent, and the Laurent quotient has no nonzero nilpotents. Thus $N$ is precisely the set of nilpotent elements. We read off $l=\dim_{\mathbb C}(N/N^2)^1$, and an invertible odd element exists exactly when $\epsilon=1$.

To recover $h$ we adapt Efimov's formality argument \cite[\S8]{Efi}. We shall construct a minimal model of $p_0Bp_0$ by quantizing the Maurer--Cartan element $-uh$. A $\mathbb C$-linear quasi-isomorphism need not preserve the period $u$, so we use absolute Hochschild cochains and include the derivation $u\partial_u$ among the polyvectors. Before the Lie algebra shift the polyvectors for $E_0$ form
\[
 \mathbb C[[x_1,\ldots,x_l]][u^{\pm1}]
       \otimes\bigwedge(\theta_1,\ldots,\theta_l,\eta),
 \qquad [x_i,\theta_j]=\delta_{ij},\quad [\eta,u]=u.
\]
Here $x_i=\partial_{\theta_i}[-1]$ and $\eta=u\partial_u[-1]$. The Taylor maps in Cattaneo--Felder's graded affine formality theorem \cite[Theorem~A.4 and Proposition~A.5]{CF} are finite-order differential operators on polynomial inputs. Hence their formulas extend to Laurent powers of $u$. The $L_\infty$ identities still hold, since at each $u_0\ne0$ we may replace each Laurent input by a polynomial with the same sufficiently high jet. For $b$ input polyvectors of arities $d_1,\ldots,d_b$, the output has arity $\sum d_i-2b+2$. The Taylor maps add the internal degrees of their inputs and likewise add the changes in exterior degree.

For $E_1$ the second factor in the graded tensor product is the associative Laurent algebra on the odd generator $q$. Identifying $u=q^2$ realizes $E_0$ as the subalgebra with even powers of $q$. We keep the same polyvector complex and extend each polydifferential term
\[
 (a_ju^{m_j})_{j=1}^k\longmapsto
 P(m_1,\ldots,m_k)\phi(a_1,\ldots,a_k)u^{\sum m_j+c}
\]
to all integral powers of $q$ by
\[
 (a_jq^{b_j})_{j=1}^k\longmapsto
 (-1)^{\sum_{i<j}b_i|a_j|}
 P(b_1/2,\ldots,b_k/2)\phi(a_1,\ldots,a_k)q^{\sum b_j+2c}.
\]
The sign comes from moving each $q^{b_i}$ past the later exterior factors. We check that extension commutes with insertion. Insert a cochain $g$ in slot $i$ and write $B_{<i}=\sum_{j<i}b_j$. If $g$ changes exterior degree by $a_g$ and shifts the exponent of $q$ by $2c_g$, its internal degree $\delta_g$ has parity $a_g$. The crossing signs for the inner and outer cochains together differ from the crossing sign for the full input by the exponent $a_g B_{<i}$ modulo two. Indeed the change in exterior degree affects the crossings with earlier powers of $q$, and $2c_g$ contributes an even exponent to the later crossings. The insertion sign has exponent $\delta_g\sum_{j<i}(|a_j|+b_j)$, whose $b_j$ terms cancel the difference. This leaves the original insertion sign. The polynomial arguments agree because $(\sum_{\mathrm{block}}b_j+2c_g)/2=\sum_{\mathrm{block}}b_j/2+c_g$. After suspension the same calculation replaces $|a_j|$ by $|a_j|-1$ and $a_g$ by $a_g+\operatorname{arity}(g)-1$. Once the common crossing sign is removed, equality for all even exponents is a polynomial identity in the $b_j/2$. It therefore holds for all integral exponents. This proves the formality identities for the extended maps.

The formulas give polydifferential cochains. For the filtration below we must prove that the first Taylor maps are quasi-isomorphisms into the full algebraic Hochschild complexes in each internal degree and exterior-degree change, with arity as cohomological degree.

For $E_0$ tensor the odd Koszul resolutions of the diagonal with the length-one resolution for the Laurent factor. The resulting semifree bimodule resolution has polynomial generators $t_i$ of degree zero and an exterior generator $t_u$ of degree one, with
\[
 d t_i=\theta_{i,L}-\theta_{i,R},\qquad d t_u=u_L-u_R.
\]
For $\lambda_i=\theta_{i,L}-\theta_{i,R}$ the homotopy sending $\lambda_i t_i^j$ to $t_i^{j+1}/(j+1)$ and $t_i^j$ to zero contracts the $i$th factor onto its diagonal. The Laurent factor resolves the quotient by the regular element $u_L-u_R$. Applying unrestricted bimodule Hom into $E_0$ gives zero differential and allows arbitrary formal series in the $x_i$. Under the shuffle comparison with the bar resolution, the first Taylor map, namely the Hochschild--Kostant--Rosenberg map, identifies the coordinate derivations with the dual resolution generators. This comparison preserves both gradings and computes cohomology with all algebraic cochains on Laurent powers.

For $E_1$ the Laurent diagonal again has a length-one resolution. Moving one power of $q$ at a time across the tensor sign shows that $q_L-q_R$ generates the kernel of multiplication as a left module over the graded enveloping algebra. Right multiplication by $q_L-q_R$ is injective, as is seen from the largest left exponent. The graded centre of the Laurent factor is $\mathbb C[u^{\pm1}]$. An odd derivation sending $q$ to $f(u)$ is the graded commutator with $f(u)q^{-1}/2$, and the even derivations are multiples of $q\partial_q$ over the centre. After tensoring with the exterior resolution we therefore obtain the same cohomology dimensions as for $E_0$ in each bidegree and arity.

To identify the induced map, let $\pi:E_1\to E_0$ discard the odd powers of $q$. This is an $E_0$-bimodule map, so $f\mapsto\pi f|_{E_0^{\otimes k}}$ is a Hochschild cochain map from the complex for $E_1$ to that for $E_0$. Composing the extended first Taylor map with this cochain map gives the first Taylor map for $E_0$. Hence the extended map is injective on cohomology. Equality of the finite dimensions in each bidegree and arity gives surjectivity.

For $E_0$ one can also see injectivity by successively bracketing with the $\theta_i$ and, for a term containing $\eta$, with $u$. These brackets extract a nonzero polyvector coefficient as an arity-zero class, where there are no Hochschild boundaries.

A unary correction to the identity can raise exterior degree without changing arity. To apply the filtered Goldman--Millson theorem we give such corrections positive weight. For an arity-$k$ cochain of shifted Lie degree $p$ and exterior-degree change $a$, set
\[
 w=M(k-1-p)+a,\qquad M>3(l+1).
\]
Writing $\delta=p+1-k$ for the internal degree gives $w=-M\delta+a$. The Hochschild differential preserves $(\delta,a)$, and both the bracket and the formality Taylor maps add the input weights.

For fixed $p,w$, the bound $a\ge-lk$ gives $k\le(w+M(1+p))/(M-l)$. Thus regrouping the bidegrees by weight involves only finitely many arities in each Lie degree. The first Taylor map is consequently a quasi-isomorphism in each weight. Since products of vector spaces are exact, it is also a quasi-isomorphism on the product of the pieces of weight $w\ge s$ for every $s$. The positive-weight parts are complete filtered dg Lie algebras, so the filtered Goldman--Millson theorem \cite[Theorem~2.2]{DR} gives a bijection on connected components of the Maurer--Cartan spaces.

Since $h\in(x)^3$, the Maurer--Cartan element $-uh(x)$ has positive weight. To identify its quantization with a minimal model of $p_0Bp_0$, first consider the exterior factor. Following Tu's graph calculation \cite[\S\S3.4--3.5, Corollary~3.7]{Tu}, we check the superfiltration and compute the disc potential in Smith's conventions.

At each internal vertex the input $-uh$ differentiates only in the $\theta$ directions, and its coefficients are independent of $\theta$. Hence a graph with an edge between internal vertices contributes zero. If an external vertex receives no edge, the integrand is pulled back from the lower-dimensional configuration space obtained by forgetting that vertex and vanishes. For $b$ internal vertices of arities $d_i\ge3$ the output has arity $k=\sum d_i-2b+2\ge b+2$ and exterior-degree change $-\sum d_i=2-k-2b$. Thus the corrections have arity at least three and lower exterior degree by at least $k$. Setting $u=1$ gives a superfiltered deformation of the exterior algebra.

On $k$ repeated degree-one inputs the output has exterior degree $2-2b$. Thus only $b=1$ contributes to the disc potential. In this case the first Taylor map evaluates the symmetric derivatives on $\sum_i t_i\theta_i$. Summing over arities and setting $u=1$ gives $-h(t)$ in the left insertion convention. To compare signs, write $b_n(sa_1,\ldots,sa_n)=sB_n(a_1,\ldots,a_n)$, where $|sa|=|a|-1$, $b_1(sa)=s(da)$ and $b_2(sa,sb)=(-1)^{|a|-1}s(ab)$. Counting the insertion sign from the right as in \cite[(2)--(3)]{Smith} replaces $B_n$ by $(-1)^{1+\sum_i(|a_i|-1)}B_n$ in the same tensor order. Indeed an inner operation raises suspended degree by one, so the two insertion rules differ by this change of signs. On odd inputs the factor is $-1$, giving disc potential $h(t)$. By Smith's classification \cite[Theorem~3, Remark~1.26 and Corollary~3.10]{Smith}, there is an $A_\infty$-isomorphism from this superfiltered deformation to a minimal model of the Koszul endomorphism algebra for $h$. This applies also to formal potentials with nonisolated critical locus.

We unfold this parity-graded isomorphism using homogeneous exterior monomials as representatives. In its $k$th Taylor coefficient, multiply the component from $a_1,\ldots,a_k$ to $b$ by
\[
 u^{(|a_1|+\cdots+|a_k|+1-k-|b|)/2}.
\]
Parity makes the exponent integral, and this is the unique power giving degree $1-k$. Extend each coefficient $\mathbb C[u^{\pm1}]$-multilinearly. For fixed inputs and output the intermediate degrees cancel in each composite, so every term in a morphism identity acquires the same power of $u$. For $E_1$ tensor this comparison over the period ring with the Clifford factor of $t^2$. The extension formula above agrees with this tensor product on the quantization of $-uh$, since the graphs differentiate only in the $\theta$ directions.

Each construction so far uses the period of its own point algebra. Suppose the two dg endomorphism algebras are quasi-isomorphic over $\mathbb C$, with no compatibility between periods assumed. By uniqueness of minimal models \cite[\S3.3]{KellerA}, there is an $A_\infty$-isomorphism $f$ from the first quantized model to the second. Its unary part $f_1$ is a graded algebra isomorphism. It acts by an invertible linear map on $(N/N^2)^1$ and sends $u$ modulo $N$ to a nonzero scalar multiple of the target period $u$. In $E_1$ write $f_1(q)\equiv\lambda q\bmod N$. Since $q^2=u$, the scalar is then $\lambda^2$, with $\lambda$ determined by $f_1(q)$.

The graph formulas commute with linear changes of the $\theta_i$ and the dual changes of the $x_i$, since the edges pair these coordinates with their derivatives. Rescaling $u$ multiplies the potential by a constant. Apply the inverse of the indicated linear change and rescaling to the target model and its polyvectors, using $\lambda^{-1}$ on $q$ in $E_1$. The resulting unary map induces the identity on the Laurent quotient and on $(N/N^2)^1$. These generate the associated graded algebra for the $N$-adic filtration, so the unary map minus the identity raises exterior degree. Each homogeneous component of arity $k\ge2$ has weight $M(k-1)+a>0$ by $a\ge-lk$ and $M>3(l+1)$.

Let $G$ be the bar map of this normalized isomorphism. On tensors of bounded length $G-1$ is nilpotent. Indeed, the higher components decrease length and the unary correction increases total exterior degree, which is bounded at each length. Thus $\log G$ is a finite sum on each tensor. The binomial powers $G^s$ preserve the coproduct for nonnegative integers $s$ and hence for all $s$ by polynomiality. Differentiating at $s=0$ shows that $\log G$ is a coderivation. It has positive weight by the preceding bounds. Since its exponential $G$ conjugates the two bar differentials, the quantizations are gauge equivalent. By the filtered comparison, the two polyvector elements after the linear and scalar changes lie in the same Maurer--Cartan component.

Choose a path between them with the convention $\dot\gamma=[\gamma,\xi]$. Grade the terms by the number of factors $\theta_i,\eta$. This number is even in $\gamma$ and odd in $\xi$, and each bracket removes one factor. Hence only $\gamma_0=uH$ and $\xi_1=\sum_i a_i(x)\theta_i-b(x)\eta$ contribute to $\dot\gamma_0$. Using $[x_i,\theta_j]=\delta_{ij}$ and $[u,\eta]=-u$ gives
\[
 u\dot H=[uH,\xi_1]=u\left(\sum_i a_i\partial_i H+bH\right).
\]
The weights are $w(x^\alpha\theta_i)=(M-1)(|\alpha|-1)$ and $w(x^\alpha\eta)=(M-1)|\alpha|$. Positivity thus forces $a_i\in(x)^2$ and $b\in(x)$. Write $\tau$ for the path parameter and $a_\tau=(a_1(\tau),\ldots,a_l(\tau))$. To cancel the derivative terms, solve the following equations on each finite jet.
\[
 \dot\phi_\tau=-a_\tau\circ\phi_\tau,\quad \phi_0=\mathrm{id},
 \qquad
 \dot c_\tau=(b_\tau\circ\phi_\tau)c_\tau,\quad c_0=1.
\]
The vector field and multiplication by $b_\tau$ raise $(x)$-adic order, so each jet requires only finitely many iterated integrals. Uniqueness makes the solutions compatible under truncation. By the chain rule, $\frac{d}{d\tau}(H_\tau\circ\phi_\tau) =(b_\tau\circ\phi_\tau)(H_\tau\circ\phi_\tau)$. Thus $H_\tau\circ\phi_\tau=c_\tau H_0$. Passing to the limit at $\tau=1$ gives a formal automorphism $\phi_1$ tangent to the identity and a unit $c_1$ with constant term one. Restoring the initial linear substitution and scalar gives contact equivalence of the two residual series.
\end{proof}

\subsection{Kn\"orrer periodicity and support}

\begin{proof}[Proof of Theorem~\ref{cat:main} over $\mathbb C$]
Propositions~\ref{cat:point} and \ref{cat:pointed} prove (i)$\Rightarrow$(ii). For (ii)$\Rightarrow$(iii), contact equivalence gives the same number of residual variables. The quadratic ranks have the same parity, so we can adjoin hyperbolic pairs to the lower-dimensional equation until the ranks agree. In suitable coordinates we have $F_1=Q(y)+h(x)$ and $F_2=Q(y)+h'(x)$ with the same nondegenerate quadratic form. Write $h'=v(h\circ\varphi)$ for a unit $v$ and a formal coordinate change $\varphi$. Choose a formal square root of $v$ and put $\Psi(x,y)=(\varphi(x),v(x)^{-1/2}y)$. Then $F_2=v(F_1\circ\Psi)$, so substitution by $\Psi$ takes $(F_1)$ onto $(F_2)$ and induces the desired ring isomorphism.

For (iii)$\Rightarrow$(i), adjoining a hyperbolic pair preserves the quasi-isomorphism class of the primitive corner just computed, hence the dg Morita class of $\operatorname{End}(K)$. For (iii)$\Rightarrow$(iv) we use Kn\"orrer's Theorem~3.1 \cite{Kno}. Over an algebraically closed field of characteristic different from two, the functor adjoining the hyperbolic factorization induces an equivalence of stable MCM categories for every nonzero formal hypersurface equation, including those with nonisolated singularities. The functor is dg, and full faithfulness in all shifts gives quasi-isomorphisms on morphism complexes. Its tensor formula also preserves closed-point support. Ring isomorphisms preserve both categories and the support condition.

For (iv)$\Rightarrow$(i), we characterize support at the closed point by finite-dimensionality of the degree-zero endomorphism space. Indeed, the stable endomorphism module of a maximal Cohen--Macaulay representative is finite over the local ring. Its support is the nonfree locus, since the identity vanishes stably at a prime exactly when the localized module is free. Thus this endomorphism space is finite-dimensional precisely when the module is free on the punctured spectrum. By the support classification for hypersurfaces \cite[Theorem~6.6]{Tak}, these objects form $\operatorname{thick}(k)$. The $\mathbb C$-linear dg equivalence on idempotent completions preserves the dimension of each endomorphism space, so it restricts to the required equivalence.
\end{proof}

\subsection{Change of algebraically closed ground field}\label{cat:descent}

\Needspace{5\baselineskip}
\begin{lemma}[Compatible choices in cosets]\label{cat:contactdescent}
Let $(G_N)_{N\ge1}$ be an inverse system of algebraic groups over an algebraically closed field $k$. Let $T_N\subset G_N(k)$ be a coset of $H_N(k)$ for a closed subgroup $H_N\subset G_N$. If the transition maps send $T_M$ into $T_N$ for $M\ge N$, then $\varprojlim T_N\ne\varnothing$.

In particular, if $F,G\in k[[x_1,\ldots,x_n]]$ are contact equivalent over an algebraically closed extension $K$ of $k$, they are contact equivalent over $k$.
\end{lemma}

\begin{proof}
For fixed $N$ the images of $T_M$ in $T_N$ are closed. Indeed each is a translate of the image of $H_M(k)$ in $G_N(k)$. Chevalley's theorem makes the latter image constructible, so it contains a nonempty open subset of its closure. By translation it is open and closed in its closure. The images thus stabilize by noetherianity. Write $S_N$ for their eventual value. To lift a point of $S_N$, lift it to $T_M$ beyond the stabilization indices for both $N$ and $N+1$, then project to $T_{N+1}$. This gives a point of $S_{N+1}$ above it. Recursion gives the required compatible family.

For the application take the contact group of $k[x]/(x)^{N+1}$, acting by a substitution fixing the origin followed by multiplication by a unit. The transporter from the jet of $F$ to that of $G$ is of finite type over $k$ and has a $K$-point, hence a $k$-point. Its $k$-points form a coset of the stabilizer of the jet of $F$. Truncation respects the actions, so we can choose the substitutions and units compatibly. Their limits give the desired contact equivalence.
\end{proof}

\begin{proof}[Completion of the proof over an arbitrary $k$]
Only (i)$\Rightarrow$(ii) requires descent. To apply the complex case we need to define the two dg endomorphism algebras and a Morita equivalence over a subfield of $k$ that embeds in $\mathbb C$. Choose a countably generated extension of $\mathbb Q$ inside $k$ containing the coefficients of both equations, their chosen splittings and the Koszul data. Construct minimal models of the endomorphism algebras of the two stabilized residue fields over this subfield. They remain models after any field extension. Indeed, ordinary scalar extension of a Koszul endomorphism algebra maps to the endomorphism algebra constructed over the extended power-series ring. The basis of corrected contractions shows that this map is a quasi-isomorphism.

Write $E,E'$ for the minimal models after extension to $k$. Under the given equivalence of perfect categories, let $T$ be the image of the regular $E'$-module in $\operatorname{per}(E)$. We must descend $T$, the $A_\infty$ quasi-isomorphism between $E'$ and $\operatorname{End}(T)$, and the construction of $E$ in $\operatorname{thick}(T)$. These data exhibit $T$ as a generator with the required endomorphism algebra.

Constructing $T$ from $E$ and $E$ from $T$ involves only finite sums, shifts, cones and retracts. The two minimal models have countable homogeneous bases, finite in each degree. Thus the structure maps, Taylor coefficients, retract homotopies and the homotopy equivalence of the underlying complexes use only countably many scalars. Adjoin them to obtain a countably generated subfield $k_0\subset k$.

Choose an embedding $\iota:k_0\hookrightarrow\mathbb C$. Extending the descended data along $\iota$ gives a Morita equivalence over $\mathbb C$. The complex case gives equality of the quadratic rank parities and the residual variable counts, and contact equivalence of the residual series. By Lemma~\ref{cat:contactdescent} we may choose the substitution and unit over the algebraic closure of $\iota(k_0)$ in $\mathbb C$. Transport their coefficients along an isomorphism from this closure to the algebraic closure of $k_0$ in $k$ extending $\iota^{-1}$. The resulting substitution and unit give contact equivalence over $k$.
\end{proof}

\begin{remark}\label{cat:limitations}
If the comparison of the primitive dg endomorphism algebras is linear over a fixed period ring, we may use relative Hochschild cochains throughout the formality argument. The Laurent factor then needs no resolution, so $\eta$ is absent and the term $bH$ vanishes. With compatible choices of period the residual series are therefore right equivalent. Compare the marked case in \cite[Theorem~8.1]{Efi}.
\end{remark}

\section{Derived quotients and finite Postnikov sections}
\label{sec:audited-postnikov}

Let $R$ be as in Theorem~\ref{cat:main} and $M$ a nonfree maximal Cohen--Macaulay $R$-module. Forming the derived quotient of $\operatorname{End}_R(R\oplus M)$ makes the idempotent of $R$ a boundary. In the singularity category $R$ already vanishes, and the derived endomorphism algebra of $M$ is periodic. Following \cite{BCL,Booth}, we recover the latter up to dg Morita equivalence from the former. The key is to describe the kernel of extension of scalars without choosing a periodicity class.

\subsection{Recovering the periodic category}

\Needspace{5\baselineskip}
\begin{lemma}\label{cat:periodiclocalization}
Let $Q\to L$ be a map of dg algebras inducing isomorphisms on cohomology in all sufficiently negative degrees. Suppose $H^*(L)$ contains a homogeneous unit of negative degree. Then the dg Morita class of $Q$ determines that of $L$.  More precisely,
\[
 \operatorname{per}(L)\simeq
 \left(\operatorname{per}(Q)/\mathcal B_Q\right)^\natural,
 \qquad
 \mathcal B_Q=\{X\in\operatorname{per}(Q):H^*(X)\text{ is bounded below}\}.
\]
Here $(-)^\natural$ denotes idempotent completion. An object $X$ belongs to $\mathcal B_Q$ if and only if, for every perfect $Y$, $\operatorname{Hom}(Y,X[i])=0$ for all sufficiently negative $i$ depending on $Y$.
\end{lemma}

\begin{proof}
Let $F=-\otimes_Q^{\mathbf L}L$. For perfect $X,Y$ the map $\operatorname{Hom}(X,Y[i])\to\operatorname{Hom}(FX,FY[i])$ is an isomorphism for $i\ll0$. This holds for $(Q,Q)$ by hypothesis and extends to all perfect pairs by thick closure in each variable. For $X=Q$ this says that $H^i(Y)\to H^i(FY)$ is an isomorphism for $i\ll0$. Multiplication by the homogeneous unit makes $H^*(FY)$ periodic, so it vanishes if and only if it is bounded below. Thus $FY=0$ precisely when $Y\in\mathcal B_Q$.

To compute morphisms out of $Q$ in the quotient, choose a unit $u\in H^{-r}(L)$, $r>0$, and put $d=mr$ with $m>0$ large enough that $H^{-d}(Q)\to H^{-d}(L)$ is an isomorphism. Let $\eta:Q[d]\to Q$ represent the preimage of $u^m$. Since $F(\eta)$ is invertible, $\operatorname{Cone}(\eta)\in\mathcal B_Q$. Consider a roof $Q\leftarrow Z\to Y[i]$ and write $C$ for the cone of its left arrow. Then $C\in\mathcal B_Q$, so $\operatorname{Hom}(Q[ad],C)=0$ for $a\gg0$. The composite $\eta^a:Q[ad]\to Q$ of the successive shifts of $\eta$ therefore factors through $Z$. This gives a refinement with left arrow $\eta^a$.

For fixed $i$ and $a$ sufficiently large, $i-ad\ll0$, so $F$ induces an isomorphism on maps $Q[ad]\to Y[i]$. Given $g:FQ\to FY[i]$, take the preimage of $gF(\eta^a)$ as the right arrow of a roof with left arrow $\eta^a$. Its image under $F$ is $g$. Conversely, if $F$ sends a roof to zero, refine it as above. The new right arrow maps to zero and hence is zero by injectivity.

This proves full faithfulness on maps out of $Q$ and hence, by thick closure, out of every perfect object. In each shift these maps compute the cohomology of the morphism complexes, so the quasi-functor induced by $F$ on the dg quotient is quasi-fully faithful. After idempotent completion its image is thick and contains $FQ=L$, hence is all of $\operatorname{per}(L)$.

Finally, taking $Y=Q$ in the vanishing criterion for $\mathcal B_Q$ gives boundedness below of $H^*(X)$. Conversely, vanishing for $Y=Q$ extends to every perfect $Y$ by shifts, cones and summands. Thus the enhanced perfect category alone determines the kernel and the quotient.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{cat:quotient}
For a nonfree maximal Cohen--Macaulay module $M$ over $R$, put
\[
 \Lambda=\operatorname{End}_R(R\oplus M),\qquad e=\operatorname{id}_R,
 \qquad Q=\Lambda/^{\mathbf L}\Lambda e\Lambda.
\]
The dg Morita class of $Q$ determines that of $\mathcal C_R$ and hence determines $R$ up to hyperbolic stabilization.  In fixed dimension it determines $R$.
\end{proposition}

\begin{proof}
Apply Booth's comparison theorem to the complete local Gorenstein ring $R$ and the maximal Cohen--Macaulay module $M$. The map
\begin{equation}\label{eq:booth}
 \Xi_M\colon Q\longrightarrow
 L_M:=\operatorname{REnd}_{D_{\rm sg}^{\rm dg}(R)}(M)
\end{equation}
induces an isomorphism on cohomology in every nonpositive degree \cite[Setup~6.1.5, Definition~6.4.1 and Theorem~6.4.6]{Booth}. In this comparison the object $\Lambda e\cong R\oplus M$ is isomorphic to $M$ in the singularity category since $R$ is perfect. As $Q$ is nonpositive, $\Xi_M$ factors through the nonpositive truncation, giving a quasi-isomorphism $Q\to\tau_{\leq0}L_M$. Hypersurface periodicity \cite[Theorem~7.1.1]{Booth} supplies a unit of degree $-2$ in $H^\bullet(L_M)$. Hence Lemma~\ref{cat:periodiclocalization} recovers $\operatorname{per}(L_M)\simeq\operatorname{thick}(M)$ from the dg Morita class of $Q$.

It remains to locate $\mathcal C_R$ inside $\operatorname{thick}(M)$. The nonfree locus of $M$ contains the closed point, so Takahashi's classification \cite[Theorem~6.6]{Tak} gives $\operatorname{thick}(k)\subseteq\operatorname{thick}(M)$. As in the proof of Theorem~\ref{cat:main}, the objects with finite-dimensional endomorphism space in degree zero form precisely $\operatorname{thick}(k)$. Taking this full dg subcategory recovers $\mathcal C_R$. The assertion about $R$ follows from Theorem~\ref{cat:main}.
\end{proof}

\subsection{How many cohomological degrees are needed?}
In view of Proposition~\ref{cat:quotient} we ask how much of a nonpositive dg algebra determines its quasi-isomorphism class.

Let $k$ be any algebraically closed field. We use uncurved, strictly unital $A_\infty$ algebras. For a nonpositive dg $k$-algebra $Q$ write $A=H^0(Q)$ and $P_rQ=\tau_{\geq-r}Q$. To form $P_rQ$ we discard degrees below $-r$ and divide $Q^{-r}$ by the boundaries. We impose two finiteness conditions.
\begin{enumerate}
\item $A$ is module-finite over a central complete noetherian local $k$-algebra $(C,\mathfrak m,k)$.
\item Every $H^i(Q)$ is finitely generated as a left $A$-module.
\end{enumerate}
When comparing two such algebras we allow different rings $C$. In each case $A$ is left and right noetherian and semiperfect, with $A/\operatorname{rad}A$ finite-dimensional and split semisimple. Every finite left $A$-module is complete for the $\mathfrak m$-adic filtration induced by the left action of $C$.

For an $A$-bimodule $M$ put
\[
 \operatorname{top}_{A^e}M
  =M/\big((\operatorname{rad}A)M+M(\operatorname{rad}A)\big).
\]
This quotient is finite-dimensional if $M$ is finite on the left. The two actions of $C$ on $M$ need not agree.

\Needspace{5\baselineskip}
\begin{theorem}[Finite Postnikov determination]
\label{thm:audited-postnikov}
Let $Q_1,Q_2$ satisfy these hypotheses. Suppose $d\geq2$ is an integer and
\[
 \operatorname{Ext}_{Q_i}^p(S,T)=0\qquad(p>d)
\]
for all simple right $H^0(Q_i)$-modules $S,T$ and both $i$. Choose minimal models $E_i=H^*(Q_i)$ and fix an $A_\infty$ isomorphism
\[
 f:P_{d-2}E_1\longrightarrow P_{d-2}E_2
\]
of their truncations. Since $E_i$ is minimal, $P_rE_i$ is simply the quotient by degrees below $-r$. Put $A_i=H^0(Q_i)$, $A=A_1$ and $\varphi=H^0(f)$. Pull both actions on any $A_2$-bimodule back to $A$ by $a\cdot m\cdot b=\varphi(a)m\varphi(b)$. The following conditions are equivalent.
\begin{enumerate}
\item $f$ extends to an $A_\infty$ isomorphism of the full minimal models.
\item The matrices $\big(\dim_k\operatorname{Ext}_{Q_i}^d(S,T)\big)_{S,T}$ agree under the correspondence of simples induced by $H^0(f)$.
\item With these actions, $\operatorname{top}_{A^e}H^{1-d}(Q_1)$ and $\operatorname{top}_{A^e}H^{1-d}(Q_2)$ are isomorphic bimodules.
\end{enumerate}
Consequently $P_{d-2}Q$ and the matrix in (ii) determine $Q$ up to quasi-isomorphism. The full $H^{1-d}$-bimodule also suffices in place of the matrix.
\end{theorem}

In the Hochschild obstruction theory for Postnikov extensions \cite{DS,Tab}, the first question is whether $f$ lifts to a map $P_{d-1}E_1\to P_{d-1}E_2$. Lemmas~\ref{lem:audited-coefficient-vanishing} and~\ref{lem:audited-stage} give such a lift. How can we make it invertible in the new degree $1-d$? Lemma~\ref{lem:audited-critical-sequence} determines how the unary component can vary in this degree. When the matrices in (ii) agree, we can adjust this component to induce an isomorphism on bimodule tops. In lower degrees we lift an isomorphism and its inverse separately and compare their composites with the identity.

\subsection{Hochschild cochains with complete coefficients}

If $A=0$, the unit of $Q$ is a boundary, so $Q\to0$ is a quasi-isomorphism. In Theorem~\ref{thm:audited-postnikov} the isomorphism $H^0(f)$ then forces both minimal models to be zero. We may therefore suppose $A\ne0$.

Choose a minimal model $E=H^*(Q)$ with operations $m_l$ of degree $2-l$. The projection $E\to A$ is a strict $A_\infty$ morphism, so every $A$-bimodule $V$ becomes a strict $E$-bimodule by restriction. We use the normalized Hochschild complex $C^*(E,V)$ of algebraic $k$-multilinear cochains. In total degree $p$ the component of arity $l$ has internal degree $p-l$. Since $V$ is in degree zero, the input degrees must sum to $l-p$ for the value to be nonzero. As $E$ is nonpositive, $l\leq p$. Hence the arity filtration is finite in each total degree. Normalization leaves Hochschild cohomology unchanged and ensures that the corrections we make to $A_\infty$ maps preserve strict units.

For simple right $A$-modules $S,T$ let
\[
 V_{S,T}=\operatorname{Hom}_k(S,T),\qquad
 (a\cdot h\cdot b)(s)=h(sa)b.
\]
Evaluating a cochain with values in $V_{S,T}$ at $s\in S$ identifies it with a bar cochain from $S$ to $T$ over $E$. The two bimodule actions give the two end terms of the bar differential. Comparing with the bar resolution over $Q$ gives
\begin{equation}\label{eq:audited-HH-Ext}
 HH^p(E,V_{S,T})\cong\operatorname{Ext}_Q^p(S,T).
\end{equation}
Indeed, choose a strictly unital quasi-isomorphism $g:E\to Q$ inducing the identity on cohomology. The composite $E\xrightarrow{g}Q\to A$ is the strict projection, since for $l>1$ the component $g_l$ has degree $1-l<0$. Thus pullback along $g$ takes bar cochains over $Q$ to bar cochains over $E$ with the specified actions on $S$ and $T$. On the associated graded for arity, it acts by precomposition with tensor powers of $g_1$. These are quasi-isomorphisms over $k$, and both filtrations are finite in each total degree. This proves \eqref{eq:audited-HH-Ext}.

\Needspace{5\baselineskip}
\begin{lemma}[Coefficient vanishing]
\label{lem:audited-coefficient-vanishing}
Under the bound on extensions in Theorem~\ref{thm:audited-postnikov},
\[
 HH^p(E,V)=0\qquad(p>d)
\]
for every $A$-bimodule $V$ that is finite as a left $A$-module.
\end{lemma}
\begin{proof}
First suppose $V$ is finite-dimensional. On each simple bimodule factor of $V$ the radical of $A$ acts trivially on either side by Nakayama's lemma. Thus each factor is simple over $(A/\operatorname{rad}A)^e$. Since $A/\operatorname{rad}A$ is split semisimple, these simples are precisely the $V_{S,T}$. Apply \eqref{eq:audited-HH-Ext} to the factors and use the long exact sequences in Hochschild cohomology along a composition series.

Now suppose $V$ is finite on the left. Put $V_j=V/\mathfrak m^jV$ using the left action of $C$. This action commutes with the right $A$-action, so the $V_j$ and the kernels of $V_{j+1}\to V_j$ are finite-dimensional bimodules. Since $V\cong\varprojlim_jV_j$, we can solve $\delta h=z$ for a cocycle $z\in C^p(E,V)$, $p>d$, by choosing compatible solutions modulo $\mathfrak m^jV$.

Write $z_j$ for the image of $z$ in $C^p(E,V_j)$ and choose $h_1$ with $\delta h_1=z_1$. Given $h_j$, lift it to a normalized cochain $\widetilde h$ using a $k$-linear section of $V_{j+1}\to V_j$. The cocycle $\delta\widetilde h-z_{j+1}$ takes values in the kernel of this map. By the finite-dimensional case it equals $\delta b$ for a cochain $b$ with values in the same kernel. Then $h_{j+1}=\widetilde h-b$ lifts $h_j$ and has coboundary $z_{j+1}$. For every vector space $W$ one has
\[
 \operatorname{Hom}_k(W,\varprojlim_jV_j)
  \cong\varprojlim_j\operatorname{Hom}_k(W,V_j).
\]
Applying this in each arity gives $h\in C^{p-1}(E,V)$ with components reducing to those of $h_j$ for every $j$. Hence $\delta h=z$.
\end{proof}

We shall also need the groups in \eqref{eq:audited-HH-Ext} to be finite-dimensional in each degree. The finiteness hypothesis on $H^i(Q)$ concerns left modules, so we first work with a simple left $A$-module $S'$. For $p\ge0$ we construct a triangle $P\to S'\to C\to P[1]$ in $D(Q^{\rm op})$ with $P$ finite semi-free and $H^j(C)=0$ for $j\ge-p$.

Start with $P=0$ and $C=S'$. If the highest degree $j$ with $H^j(C)\ne0$ satisfies $j\ge-p$, choose finitely many generators of $H^j(C)$ over $A$. They give a map $Q[-j]^{\oplus r}\to C$ surjecting on $H^j$. Its cone $C'$ has no cohomology in degrees $\ge j$, and each $H^i(C')$ is finite on the left by noetherianity. Let $P'$ be the fibre of $S'\to C\to C'$. The octahedral axiom gives a triangle $P\to P'\to Q[-j]^{\oplus r}\to P[1]$, so we can take $P'$ finite semi-free. Replacing $P,C$ by $P',C'$ and repeating through degree $-p$ gives the required triangle.

For any simple left $A$-module $T'$, the vanishing $\operatorname{Hom}(C,T'[p])=0$ now gives an injection
\[
 \operatorname{Ext}^p_{Q^{\rm op}}(S',T')\hookrightarrow
 \operatorname{Hom}_{D(Q^{\rm op})}(P,T'[p]).
\]
The target is finite-dimensional by the finite semi-free filtration of $P$. For simple right modules $S,T$, transposition $h\mapsto h^\vee$ identifies $\operatorname{Hom}_k(S,T)$ with $\operatorname{Hom}_k(T^\vee,S^\vee)$ and interchanges the two coefficient actions. Reversing the bar inputs with the graded signs and applying \eqref{eq:audited-HH-Ext} on both sides gives $\operatorname{Ext}^p_Q(S,T)\cong \operatorname{Ext}^p_{Q^{\rm op}}(T^\vee,S^\vee)$. The left-module calculation therefore proves finiteness for right simples as well.

\subsection{The extension calculation}

The composite $E\xrightarrow{g}Q\to P_rQ$ factors through $P_rE$. Indeed, if an input has degree below $-r$, every Taylor component of $g$ takes that tuple to a degree below $-r$. The induced unary map is the identity on cohomology in the remaining degrees, so $P_rE$ is a minimal model of $P_rQ$. To pass from one such model to the next, put
\[
 P=P_{n-1}E,\qquad M=E^{-n},\qquad n\geq1,
\]
and regard $M$ as a coefficient bimodule in degree zero. In $P_nE$ the kernel of projection to $P$ is $M[n]$. By degree, the only nonzero operations with an input in $M[n]$ are the binary left and right actions of $A$.

\Needspace{11\baselineskip}
\begin{lemma}[Lifting one Postnikov stage]
\label{lem:audited-stage}
Let $E,E'$ be minimal nonpositive $A_\infty$ algebras and let $f:P_{n-1}E\to P_{n-1}E'$ be an $A_\infty$ map inducing an isomorphism in degree zero. Give $M'=(E')^{-n}$ the $A$-bimodule structure pulled back along $H^0(f)$. If $HH^{n+2}(E,M')=0$, there is an $A_\infty$ map $F:P_nE\to P_nE'$ with $P_{n-1}F=f$. The set of lifts is a torsor under $Z^{n+1}C^*(E,M')$, acting by addition to the $M'[n]$-components of the Taylor coefficients. For two lifts the unary part of their difference cocycle is the difference of their unary maps on $E^{-n}$.
\end{lemma}
\begin{proof}
Write $\pi:E\to P_{n-1}E$ and $\pi':P_nE'\to P_{n-1}E'$ for the projections. Lift the Taylor coefficients of $f\pi$ to $P_nE'$ by setting their $M'[n]$-components equal to zero. These coefficients define a coalgebra map $F_0:T^c(sE)\to T^c(sP_nE')$, where $s$ denotes suspension and $T^c$ the conilpotent tensor coalgebra. Let $b,b'$ be the bar codifferentials of $E,P_nE'$, respectively.

We must modify $F_0$ so that $b'F_0=F_0b$. Since $\pi'F_0$ represents $f\pi$, the projection of $b'F_0-F_0b$ to the cogenerators takes values in $s(M'[n])$. After removing the shifts, its component of arity $l$ has degree $n+2-l$ as a map to $M'$. Together these components form a normalized Hochschild cochain of total degree $n+2$. The identity
\[
 b'(b'F_0-F_0b)+(b'F_0-F_0b)b=0
\]
implies that this cochain is a cocycle. Indeed, after projection to cogenerators the first term applies a target operation to one input in $M'[n]$ and the remaining inputs from $F_0$. Only the binary actions on $M'$ survive, with the other input coming from $H^0(f)$. The second term inserts source operations. These are exactly the terms of the Hochschild differential.

Adding a normalized cochain of degree $n+1$ with values in $M'$ to the Taylor coefficients in degree $-n$ changes the projected difference by the Hochschild differential of that cochain. The change is linear because any target operation with two inputs in $M'[n]$ has output below degree $-n$. Since $HH^{n+2}(E,M')=0$, we can choose the cochain to cancel the projected difference. The resulting coalgebra map commutes with the codifferentials, as this equality can be checked on cogenerators. Normalization preserves strict units. By degree the map factors through $P_nE$. Composing with $\pi'$ still gives $f$ after projection of the source to $P_{n-1}E$. All other lifts arise by adding a cocycle to the chosen cochain.
\end{proof}

Which bimodule maps $M\to M'$ can we add to the unary component of a lift? By Lemma~\ref{lem:audited-stage} we need the image of evaluation on $M$ for degree-$(n+1)$ cocycles. We compute this image by comparing cochains on $E$ and $P$.

\Needspace{5\baselineskip}
\begin{lemma}[The critical-layer exact sequence]
\label{lem:audited-critical-sequence}
For every coefficient bimodule $V$ there is an exact sequence
\begin{equation}\label{eq:audited-critical-sequence}
\begin{aligned}
0\longrightarrow HH^{n+1}(P,V)&\longrightarrow HH^{n+1}(E,V)
 \xrightarrow{\mathrm{ev}_1}\operatorname{Hom}_{A^e}(M,V)\\
&\longrightarrow HH^{n+2}(P,V)
 \longrightarrow HH^{n+2}(E,V).
\end{aligned}
\end{equation}
The map $\mathrm{ev}_1$ restricts the unary component of a representative cocycle to $E^{-n}$. Suppose $F:P_nE\to P_nE'$ lifts $f:P\to P'=P_{n-1}E'$ as in Lemma~\ref{lem:audited-stage}. Then the connecting maps for $E$ and $E'$ satisfy
\[
 \partial(h\circ F_1|_M)=f^*(\partial' h),
 \qquad h\in\operatorname{Hom}_{A^e}(M',V),
\]
where $V$ has the $H^0(E')$-actions induced by $H^0(f)^{-1}$.
\end{lemma}
\begin{proof}
Pullback along $E\to P$ embeds $C^*(P,V)$ in $C^*(E,V)$. The quotient consists of cochain components on tuples with at least one input of degree $\leq-n$. Since the input degrees in arity $l$ sum to $l-p$ in total degree $p$, the quotient vanishes through degree $n$. In degree $n+1$ only the unary maps $M\to V$ remain. Their differential in the quotient tests compatibility with the left and right $A$-actions on the pairs $A\otimes M$ and $M\otimes A$. Its unary term on $E^{-n-1}$ is zero by minimality. Thus the quotient has cohomology $\operatorname{Hom}_{A^e}(M,V)$ in degree $n+1$, and the long exact sequence gives \eqref{eq:audited-critical-sequence}.

To compute $\partial'h$, extend $h$ by zero to a unary cochain on $P_nE'$ and take its coboundary. This coboundary comes from $P'$ because $h$ is a bimodule map. Pulling the extended cochain back along $F$ gives a cochain on $P_nE$ whose unary restriction to $M$ is $h\circ F_1|_M$. Its coboundary is the pullback along $f$ of the cochain on $P'$ just obtained. Since all these cochains pull back along the projections from $E$ and $E'$, this computes both sides of the asserted identity.
\end{proof}

\subsection{The critical correction and the full tower}

\begin{proof}[Proof of Theorem~\ref{thm:audited-postnikov}]
Put $A=A_1$, $P=P_{d-2}E_1$, $n=d-1$, $M=H^{1-d}(Q_1)$ and $M'=H^{1-d}(Q_2)$. Pull the actions on $M'$ back along $\varphi=H^0(f)$. Conversely, give each $A$-bimodule $V$ its $A_2$-actions via $\varphi^{-1}$. We compare the two sequences \eqref{eq:audited-critical-sequence} using the isomorphism
\[
 f^*:HH^j(P_{d-2}E_2,V)\xrightarrow{\sim}HH^j(P,V).
\]
Since $n+2=d+1$, Lemmas~\ref{lem:audited-coefficient-vanishing} and~\ref{lem:audited-stage} give a lift $P_{d-1}E_1\to P_{d-1}E_2$ of $f$ and a lift in the opposite direction of $f^{-1}$. The unary component of the first lift need not be invertible on $M$.

We first prove (ii)$\Leftrightarrow$(iii). For either model $E=H^*(Q)$ write $M_E$ for its component in degree $1-d$. For a simple bimodule $V=V_{S,T}$ over $(A/\operatorname{rad}A)^e$, put
\[
 b_V=\dim_k\operatorname{Hom}_{A^e}(M_E,V).
\]
Using $HH^{d+1}(E,V)=0$ in \eqref{eq:audited-critical-sequence} and substituting \eqref{eq:audited-HH-Ext}, we obtain
\begin{equation}\label{eq:audited-multiplicity}
 b_V=\dim_k\operatorname{Ext}^d_Q(S,T)
      -\dim_k HH^d(P,V)+\dim_k HH^{d+1}(P,V),
 \quad V=V_{S,T}.
\end{equation}
All terms are finite. Indeed, we proved finiteness of the Ext group above, and every map $M_E\to V$ of bimodules factors through the finite-dimensional top of $M_E$. The exact sequence embeds $HH^d(P,V)$ in the Ext group and exhibits $HH^{d+1}(P,V)$ as a quotient of the Hom space. Since $k$ is algebraically closed, $b_V$ is the multiplicity of $V$ in $\operatorname{top}_{A^e}M_E$. The two Hochschild terms in \eqref{eq:audited-multiplicity} agree for the two models by $f^*$. Thus equality of the Ext matrices is equivalent to equality of all the multiplicities $b_V$.

Assume (iii) and fix a lift $F:P_{d-1}E_1\to P_{d-1}E_2$ of $f$. We shall correct $F_1|_M$ on bimodule tops. For each simple $V$ as above put
\[
 U_V=\operatorname{Hom}_{A^e}(M',V),\qquad
 W_V=\operatorname{Hom}_{A^e}(M,V).
\]
Precomposition with $F_1|_M$ gives $t_V:U_V\to W_V$. Let $I'_V\subseteq U_V$ and $I_V\subseteq W_V$ be the images of $\mathrm{ev}_1$ for $E_2$ and $E_1$, respectively. Since $HH^{d+1}(E_i,V)=0$, the connecting maps identify the quotients by these images with $HH^{d+1}(P_{d-2}E_2,V)$ and $HH^{d+1}(P,V)$, respectively. By Lemma~\ref{lem:audited-critical-sequence}, $t_V$ sends $I'_V$ into $I_V$ and induces the map
\[
 U_V/I'_V\longrightarrow W_V/I_V
\]
corresponding to $f^*$. This map is an isomorphism. By (iii), $\dim U_V=\dim W_V$, so also $\dim I'_V=\dim I_V$. Keep $t_V$ on a complement of $I'_V$ and replace its restriction to $I'_V$ by any isomorphism onto $I_V$. The resulting map is invertible and differs from $t_V$ by a map $U_V\to I_V$.

We must realize all these changes by a single cocycle on $E_1$ with values in $M'$. Write $\operatorname{top}_{A^e}M'=\bigoplus_V V^{m_V}$. For each $V$ the projections $\pi_{V,j}:M'\to V$, $1\le j\le m_V$, form a basis of $U_V$. The prescribed change at $\pi_{V,j}$ lies in $I_V$, so it is the unary term of a degree-$d$ cocycle with values in $V$. Take the direct sum of these cocycles to obtain $c_{\rm top}$ with values in $\operatorname{top}_{A^e}M'$.

Lift $c_{\rm top}$ to a cochain $\widetilde c$ with values in $M'$. Then $\delta\widetilde c$ is a degree-$(d+1)$ cocycle with values in $K=\ker(M'\to\operatorname{top}_{A^e}M')$. Since $A$ is left noetherian, $K$ is finite on the left. By Lemma~\ref{lem:audited-coefficient-vanishing} there is $h\in C^d(E_1,K)$ with $\delta h=\delta\widetilde c$. Add the cocycle $\widetilde c-h$ to the Taylor coefficients of $F$ in degree $1-d$ as in Lemma~\ref{lem:audited-stage}. We still have $P_{d-2}F=f$, and precomposition with the new $F_1|_M$ now gives the prescribed isomorphisms $U_V\to W_V$ on every basis vector. Thus $M\to M'$ induces an isomorphism on tops.

Let $U$ be the cokernel of the corrected map $M\to M'$ and put $J=\operatorname{rad}A$. Surjectivity on tops gives $U=JU+UJ$. The right module $U/JU$ is finite-dimensional and satisfies $U/JU=(U/JU)J$, so Nakayama's lemma gives $U/JU=0$. Applying the lemma to the finite left module $U$ gives $U=0$.

Repeat the correction for a lift of $f^{-1}$ to obtain a surjection $M'\to M$. The two composites are surjective endomorphisms of noetherian left modules, hence injective. Both maps are therefore isomorphisms. Since $F_1$ is now invertible in every degree, recursion on tensor length gives an $A_\infty$ inverse of $F$. This extends $f$ to an isomorphism on $P_{d-1}$.

For $n\geq d$ the vanishing in Lemma~\ref{lem:audited-coefficient-vanishing} holds in degrees $n+1$ and $n+2$. Use Lemma~\ref{lem:audited-stage} to lift the isomorphism on $P_{n-1}$ and its inverse to maps $F_n:P_nE_1\to P_nE_2$ and $G_n:P_nE_2\to P_nE_1$. The composite $G_nF_n$ truncates to the identity. Subtracting the Taylor coefficients of the identity from those of $G_nF_n$ gives a normalized Hochschild cocycle of degree $n+1$ on $E_1$ with values in $E_1^{-n}$ by Lemma~\ref{lem:audited-stage}. The same calculation for $F_nG_n$ gives a cocycle on $E_2$ with values in $E_2^{-n}$.

Both cocycles are coboundaries since $n+1>d$. Their unary components vanish. Indeed, the source has $m_1=0$, the coefficient differential is zero, and a primitive of degree $n$ has no arity-zero part. Thus the unary maps of $F_n$ and $G_n$ on the new layer are inverse. It follows that $F_n$ is an $A_\infty$ isomorphism with the prescribed truncation.

The successive isomorphisms define a map $E_1\to E_2$ one Taylor coefficient at a time. On $l$ homogeneous inputs of degree sum $s$ the output has degree $s+1-l$. Once $-n\le s+1-l$, all subsequent lifts agree on these inputs. Each bar identity has finitely many terms in fixed arity, so it holds in the full model by taking $n$ sufficiently large. The unary map is an isomorphism in every degree, proving (iii)$\Rightarrow$(i). Finally, restriction along an isomorphism of minimal models takes simple modules to the corresponding simples under $H^0(f)$ and preserves their Ext groups. This proves (i)$\Rightarrow$(ii).
\end{proof}

\subsection{Consequences and necessary information}

\Needspace{5\baselineskip}
\begin{corollary}[Three-dimensional extension pattern]
\label{cor:audited-three}
Suppose $Q_1,Q_2$ satisfy the hypotheses of Theorem~\ref{thm:audited-postnikov} with $d=3$ and
\[
 \dim_k\operatorname{Ext}^3_{Q_i}(S,T)=\delta_{S,T}.
\]
Then every isomorphism between their minimal first Postnikov sections extends to an isomorphism of their full minimal models. In particular $P_1Q$ determines the quasi-isomorphism class of $Q$.
\end{corollary}

In \S\ref{sec:intrinsic-geometry} we prove that the degree-three matrix is the identity for the derived quotient of an NCCR. The following examples explain why the general theorem specifies the matrix, the truncation degree and finiteness in each degree.

\Needspace{5\baselineskip}
\begin{example}[The matrix and the depth]
Let $T_k(k[\ell])$ denote the free associative graded algebra on one letter of degree $-\ell$, with $\ell\ge1$ and zero differential. More generally, let $T=T_k(V)$ be free on letters of negative degree. Splitting each nonempty word at its first letter identifies the augmentation ideal with $V\otimes_k T$ as a right module and gives a triangle $V\otimes_k T\to T\to k\to(V\otimes_k T)[1]$. Applying $\operatorname{RHom}_T(-,k)$ gives one degree-zero class and one class in degree $\ell+1$ for each letter of degree $-\ell$.

For $k$ and $T_k(k[d-1])$ the sections $P_{d-2}$ both equal $k$. The degree-$d$ Ext group of the simple module is zero for the first algebra and one-dimensional for the second. Thus $P_{d-2}$ alone does not determine $Q$.

For $d\geq3$, compare the free algebra on a letter of degree $1-d$ with the free algebra on two letters of degrees $1-d$ and $2-d$. Both satisfy the Ext vanishing above $d$, have $P_{d-3}=k$ and give the same degree-$d$ matrix. Only the second has nonzero cohomology in degree $2-d$. Thus even with the matrix we cannot in general replace $P_{d-2}$ by $P_{d-3}$.
\end{example}

\Needspace{5\baselineskip}
\begin{example}[Degreewise finiteness is necessary]
Let $O=k[[t]]$, $K=k((t))$, and $d\geq2$. Compare $O$ with $T_O(K[d-1])$, where $K$ is placed in degree $1-d$ and the differential is zero. Both sections $P_{d-2}$ equal $O$. Multiplication by $t$ is bijective on every positive tensor power of $K$ over $O$. Thus over either algebra the cone of multiplication by $t$ on the regular module resolves the simple module $k$. The self-Ext groups of $k$ are one-dimensional in degrees $0,1$ and vanish elsewhere. Yet the cohomology modules in degree $1-d$ are $0$ and $K$, respectively. Since $K$ is not finite over $O$, the example shows that even all the simple Ext groups cannot replace degreewise finiteness.
\end{example}

\section{The first Postnikov class of a threefold contraction}

\label{sec:intrinsic-geometry}

Take $k=\mathbb C$ and let $R$ be a singular complete local normal three-dimensional hypersurface with $\dim\operatorname{Sing}R\leq1$. Fix a basic modifying generator $T=R\oplus M$, where $M$ has no free summand. Thus $M$ and $\Lambda=\operatorname{End}_R(T)$ are maximal Cohen--Macaulay $R$-modules. Put
\[
 e=\operatorname{id}_R,\quad
 Q=\Lambda/^{\mathbf L}\Lambda e\Lambda,\quad A=H^0Q,
 \quad B=H^{-1}Q.
\]
We use ordinary dg algebras for the derived quotients. Section~\ref{sec:ordinary-completed-quotients} compares them with their completed models.

If $A=0$, the identity of $M$ factors through a free module, so $M$ is free and hence zero. Then $Q$ is acyclic, both $B$ and the first Postnikov class vanish, and $\Lambda=R$ cannot be an NCCR since $R$ is singular.

For NCCRs the Ext calculation in Theorem~\ref{geom:higher} will allow us to apply Corollary~\ref{cor:audited-three}. We need only lift a specified isomorphism $A_1\to A_2$ to the first Postnikov sections. We begin by determining $B$ and its bimodule automorphisms from $A$ for any modifying generator as above.

\subsection{Duality without a chosen parameter}\label{geom:dual}

Let $\mathfrak m$ be the maximal ideal of $R$. The largest finite-dimensional ideal of $A$ is $A_{\rm fl}=H^0_{\mathfrak m}(A)$. Put $\bar A=A/A_{\rm fl}$ and $J=\operatorname{rad}Z(A)$. As in \S\ref{intro:postnikov}, we use the full algebraic dual
\[
 \omega_A=\operatorname{Hom}_k(H^1_J(A),k),
 \qquad (a f b)(v)=f(bva).
\]
Since $Z(A)$ is finite over $R$, $J=\sqrt{\mathfrak m Z(A)}$. For any $g\in Z(A)\cap\operatorname{rad} A$ with $\dim_k A/gA<\infty$ we also have $J=\sqrt{gZ(A)}$. Indeed $g\in J$ and $V(g)=\operatorname{Supp}_{Z(A)}(A/gA)$ consists of maximal ideals since $A$ is finite and faithful over its centre. Thus
\[
 H^1_{\mathfrak m}(\bar A)\cong H^1_{\mathfrak m}(A)
 \cong H^1_J(A)\cong A[g^{-1}]/\operatorname{im}A .
\]
Here the first isomorphism uses the finite length of $A_{\rm fl}$ and the last is the \v{C}ech description. We may take $g$ to be the image of a general linear form $t\in\mathfrak m$, since $M$ is locally free on the regular locus and $\dim\operatorname{Supp}_R A\le1$.

\Needspace{5\baselineskip}
\begin{proposition}\label{geom:odd}
The bimodule $\omega_A$ is intrinsic to the ordinary algebra $A$. There are isomorphisms of $A$-bimodules and of $k$-algebras, respectively,
\[
 B\cong\omega_A,\qquad
 \operatorname{End}_{A^e}(\omega_A)\cong Z(\bar A).
\]
The isomorphism $B\cong\omega_A$ depends on the normalization. If $\omega_A\ne0$, any two such bimodule isomorphisms differ by multiplication by a unit of $Z(\bar A)$.
\end{proposition}
\begin{proof}
An algebra isomorphism $\phi:A_1\to A_2$ carries the radical of one centre to that of the other. If $\phi_{\rm loc}$ denotes the induced isomorphism on first local cohomology, then $\phi_\omega(\lambda)=\lambda\circ\phi_{\rm loc}^{-1}$ satisfies $\phi_\omega(a\lambda b)=\phi(a)\phi_\omega(\lambda)\phi(b)$.

For $M=0$ both bimodules vanish. Otherwise \eqref{eq:booth} and periodicity \cite[Corollary~7.1.8]{Booth} give
\[
 B\cong H^1(L_M)\cong\operatorname{Ext}^1_R(M,M)
   \cong\underline{\operatorname{Hom}}_R(M,M[1]).
\]
The ring $R$ is $3$-sCY \cite[Proposition~2.20]{IW} and $\operatorname{End}_R(M)$ is MCM as a summand of $\Lambda$. Hence $B$ has no nonzero finite-length submodule \cite[Theorem~4.3]{IW}. For the pair $(M,M[1])$ the second Auslander--Reiten isomorphism of \cite[Corollary~3.7(1)]{IW} therefore gives, after choosing $\omega_R\cong R$,
\[
 B\cong D_1(\bar A)=\operatorname{Ext}^2_R(\bar A,R).
\]
Indeed the stable Hom space on the dual side is $\underline{\operatorname{End}}_R(M[1])\cong A$, with finite-length part $A_{\rm fl}$. Functoriality pairs $v\mapsto a[1]\,v\,b$ with $x\mapsto bxa$.

Let $E$ be the injective hull of $k$ over $R$. Since $R$ is complete with normalized dualizing complex $R[3]$, local duality \cite[Tag~0AAK]{Stacks} identifies this Ext group with $\operatorname{Hom}_R(H^1_{\mathfrak m}(\bar A),E)$. Choose a $k$-linear functional $E\to k$ nonzero on the socle. For every $\mathfrak m$-torsion module $N$, composition induces
\[
 \operatorname{Hom}_R(N,E)\xrightarrow{\sim}\operatorname{Hom}_k(N,k).
\]
For $N=k$ this follows from $\operatorname{soc} E\cong k$. Both functors are exact and take directed unions to inverse limits, so the assertion follows first for finite-length modules and then for all $\mathfrak m$-torsion modules. Taking $N=H^1_{\mathfrak m}(\bar A)$ gives $B\cong\omega_A$. Naturality for $x\mapsto bxa$ gives precisely the stated actions.

To compute endomorphisms put $O=k[[t]]$ for the chosen parameter. Completeness and $\dim_k A/tA<\infty$ make $A$ finite over $O$. Its $O$-torsion is $A_{\rm fl}$, so $\bar A$ is finite free over $O$. The residue pairing gives a bimodule isomorphism
\[
 \operatorname{Hom}_O(\bar A,O)\xrightarrow{\sim}\omega_A,\qquad
 \lambda\longmapsto \bigl([x]\mapsto [t^{-1}]\lambda(x)\bigr),
\]
where $[x]\in\bar A[t^{-1}]/\bar A$ and we extend $\lambda$ by $k((t))$-linearity before taking the coefficient of $t^{-1}$. In each free coordinate this identifies $O$ with the full $k$-dual of $k((t))/O$. Since bimodule maps are $O$-linear, finite free biduality gives $\operatorname{End}_{A^e}(\omega_A)\cong \operatorname{End}_{A^e}(\bar A)^{\rm op}=Z(\bar A)$. For $\omega_A\ne0$ its automorphisms are thus the central units of $\bar A$. If $A$ has finite length, then $\bar A=B=\omega_A=0$.
\end{proof}

\subsection{A cyclic submodule and specified algebra maps}

A minimal model of $P_1Q$ has underlying graded space $A\oplus B[1]$. The binary product comprises the product on $A$ and its two actions on $B$. By degree the only possible higher operation is $m_3:A^{\otimes3}\to B$, and the arity-four identity says that $m_3$ is a Hochschild cocycle.

To compare two such models, fix an algebra isomorphism in degree zero and a bimodule isomorphism over it in degree $-1$. Use these maps to write the two ternary products on the same graded space. The only possible higher component of an $A_\infty$ isomorphism with this unary part is $f_2:A^{\otimes2}\to B$. The arity-three identity equates the Hochschild coboundary of $f_2$ with the difference of the two ternary products. Conversely, any normalized $f_2$ satisfying this equation gives an isomorphism, since all higher identities vanish by degree.

Write $\kappa(Q)=[m_3]\in HH^3(A,B)$. Up to the suspension sign, this is the restriction to degree-zero inputs of the Hochschild class of Benson--Krause--Schwede \cite[\S5]{BKS} for $P_1Q$. To allow the degree-$-1$ isomorphism to vary, choose $\iota:B\to\omega_A$ as in Proposition~\ref{geom:odd} and set
\[
 \mathcal K(Q)=Z(\bar A)\cdot\iota_*\kappa(Q)
       \subseteq HH^3(A,\omega_A).
\]
Changing $\iota$ multiplies the generator by a unit of $Z(\bar A)$ and leaves $\mathcal K(Q)$ unchanged. For an algebra isomorphism $\phi:A_1\to A_2$, let $\phi_*$ denote the map from $HH^r(A_1,\omega_{A_1})$ to $HH^r(A_2,\omega_{A_2})$ induced by
\[
 (\phi_\# c)(a_1,\ldots,a_r)
  =\phi_\omega\bigl(c(\phi^{-1}(a_1),\ldots,\phi^{-1}(a_r))\bigr).
\]
The bimodule identity for $\phi_\omega$ ensures that $\phi_\#$ commutes with the Hochschild differential. Since $\phi$ carries the largest finite-dimensional ideal onto its counterpart, it also identifies the centres of $\bar A_1$ and $\bar A_2$ and transports their actions on cohomology.

\Needspace{5\baselineskip}
\begin{lemma}\label{geom:cyclic-orbit}
For a specified isomorphism $\phi:A_1\to A_2$, the first Postnikov sections are isomorphic over $\phi$ if and only if $\phi_*\mathcal K(Q_1)=\mathcal K(Q_2)$ in $HH^3(A_2,\omega_{A_2})$. All Hochschild groups here use ordinary algebraic cochains.
\end{lemma}
\begin{proof}
If $\omega_{A_2}=0$, then $\omega_{A_1}=0$ by $\phi_\omega$. Both minimal first sections are concentrated in degree zero, so $\phi$ itself gives the required isomorphism. Otherwise choose $\iota_i:B_i\to\omega_{A_i}$. By Proposition~\ref{geom:odd}, the bimodule isomorphisms $B_1\to B_2$ over $\phi$ are precisely
\[
 \iota_2^{-1}\circ(u\cdot-)\circ\phi_\omega\circ\iota_1,
 \qquad u\in Z(\bar A_2)^\times.
\]
The arity-three equation has a solution $f_2$ for some $u$ if and only if $\phi_*((\iota_1)_*\kappa(Q_1))$ and $(\iota_2)_*\kappa(Q_2)$ lie in the same $Z(\bar A_2)^\times$-orbit in $HH^3(A_2,\omega_{A_2})$. The ring $Z(\bar A_2)$ is semilocal, being finite over $k[[t]]$ for a parameter as in the proof of Proposition~\ref{geom:odd}. Over such a ring two elements lie in the same unit orbit precisely when they generate the same cyclic submodule.

Indeed, suppose $x,y$ generate the same cyclic submodule over a commutative semilocal ring $C$. Write $y=ax$ and $x=by$, so $(1-ba)x=0$. By the Chinese remainder theorem choose $c$ with residue one at each maximal ideal containing $a$ and zero at the others. Then $a+c(1-ba)$ has nonzero residue at every maximal ideal. This unit carries $x$ to $y$. The converse is immediate, so the orbit condition is equivalent to $\phi_*\mathcal K(Q_1)=\mathcal K(Q_2)$.
\end{proof}

\Needspace{10\baselineskip}

\subsection{Lifting an algebra isomorphism}\label{geom:lift}

\Needspace{5\baselineskip}
\begin{theorem}[Intrinsic higher reconstruction for NCCRs]\label{geom:higher}
Assume that each $\Lambda_i$ is an NCCR. A specified algebra isomorphism $\phi:A_1\to A_2$ lifts to a zigzag of quasi-isomorphisms $Q_1\simeq Q_2$ inducing $\phi$ if and only if $\phi_*\mathcal K(Q_1)=\mathcal K(Q_2)$ in $HH^3(A_2,\omega_{A_2})$. Consequently $(A,\mathcal K(Q))$ determines the full dg singularity category and the complete local ring $R$.
\end{theorem}
\begin{proof}
Lemma~\ref{geom:cyclic-orbit} gives the criterion for lifting $\phi$ to the first Postnikov sections. To extend such a lift, we verify the hypotheses of Corollary~\ref{cor:audited-three} for each derived quotient. The map $\Lambda\to Q$ is a homological epimorphism \cite[Proposition~9.2, Theorem~4.26 and Corollary~4.29]{BCL}. Thus for simple right $A$-modules $S,T$, restriction of scalars gives
\[
 \operatorname{Ext}^p_Q(S,T)=\operatorname{Ext}^p_\Lambda(S,T).
\]
Since an NCCR has global dimension three, these groups vanish for $p>3$. By \eqref{eq:booth} and periodicity, $H^p(Q)$ is isomorphic to $A$ for nonpositive even $p$ and to $B$ for negative odd $p$. Both are finite over the complete noetherian local ring $C=\operatorname{im}(R\to Z(A))$.

To compute the degree-three groups, recall that $R$ is a normal $3$-sCY domain. The generator $R\oplus M$ is reflexive and its endomorphism algebra is Cohen--Macaulay of finite global dimension. Hence $\Lambda$ is $3$-Calabi--Yau by \cite[Lemma~2.22(2) and Proposition~2.19(1)]{IW}. By reflexivity the same argument applies to $\Lambda^{\rm op}\cong\operatorname{End}_R(\operatorname{Hom}_R(R\oplus M,R))$. We may therefore apply the duality of \cite[Definition~2.18]{IW} to the finite-length right modules $S,T$. It identifies $\operatorname{Ext}^3_\Lambda(S,T)$ with the dual of $\operatorname{Hom}_\Lambda(T,S)$. As the simples are split, the dimension is $\delta_{S,T}$.

Suppose $\phi_*\mathcal K(Q_1)=\mathcal K(Q_2)$. Lemma~\ref{geom:cyclic-orbit} gives an isomorphism of the minimal first sections inducing $\phi$. By Corollary~\ref{cor:audited-three} it extends to an isomorphism $F:E_1\to E_2$ of the full minimal models.

To realize $F$ by dg algebra maps, choose strictly unital quasi-isomorphisms $p_i:E_i\to Q_i$ inducing the identity on cohomology. By \cite[Remark~3.3 and Proposition~3.5]{COS}, the maps $p_1$ and $p_2F$ with common source $E_1$ correspond by adjunction to unital dg algebra maps $q_i:U(E_1)\to Q_i$. For the adjunction unit $\eta:E_1\to U(E_1)$ we have $q_1\eta=p_1$ and $q_2\eta=p_2F$. Since $\eta$ is a quasi-isomorphism, so are the $q_i$. The resulting zigzag $Q_1\leftarrow U(E_1)\to Q_2$ induces $H^0(q_2)H^0(q_1)^{-1}=\phi$.

Conversely, given a zigzag of dg quasi-isomorphisms inducing $\phi$, first apply $\tau_{\leq0}$ to every term. All terms have vanishing positive cohomology, so this preserves the quasi-isomorphisms and their maps on $H^0$. Applying $P_1$ now gives a zigzag between the first sections inducing $\phi$. Lemma~\ref{geom:cyclic-orbit} yields the required equality.

Proposition~\ref{cat:quotient} recovers $R$ in dimension three. To recover the full dg singularity category we show that $M$ generates it. For any maximal Cohen--Macaulay module $N$, choose a finite resolution of the right $\Lambda$-module $\operatorname{Hom}_R(T,N)$ by finitely generated projectives. The exact functor $(-)e$ takes this module to $N$ and the regular module to $T$. It therefore gives a finite resolution of $N$ by objects of $\operatorname{add}T$. Since the free summand vanishes in the singularity category, $N\in\operatorname{thick}(M)$. Every object has a maximal Cohen--Macaulay representative, so the dg quotient in Lemma~\ref{cat:periodiclocalization} recovers the full enhanced singularity category after idempotent completion.
\end{proof}

\Needspace{5\baselineskip}
\begin{corollary}[The isolated reconstruction implication]\label{geom:isolated}
For isolated three-dimensional hypersurfaces with NCCRs as above, an isomorphism of the ordinary contraction algebras determines an isomorphism of the bases. Every such algebra isomorphism lifts to the derived quotients.
\end{corollary}
\begin{proof}
Since $A$ is finite-dimensional, $H^{-1}Q\cong\omega_A=0$ by Proposition~\ref{geom:odd}. Hence $P_1Q\to A$ is a quasi-isomorphism and $\mathcal K(Q)=0$. Apply Theorem~\ref{geom:higher}.
\end{proof}

For isolated cDV singularities admitting crepant resolutions we recover the result of Jasso--Keller--Muro on reconstruction of the base \cite[proof of Conjecture~A]{JKM}. Their proof also allows one to track a prescribed isomorphism. Use it to identify the degree-zero algebras in \cite[proof of Theorem~3.1.1]{JKM}. For a central unit $u$ the adjustment $x\mapsto xu^i$, $|x|=2i$, in the proof of \cite[Corollary~3.4.6]{JKM} fixes degree zero, and \cite[Theorem~3.4.1]{JKM} gives a comparison inducing the identity on cohomology. Realize it by a dg zigzag as in the proof of Theorem~\ref{geom:higher}. Applying $\tau_{\le0}$ and adjoining the maps $Q_i\to\tau_{\le0}L_{M_i}$ of \eqref{eq:booth} gives a zigzag inducing the prescribed map on $H^0$.

\subsection{A representative of the class}\label{geom:representative}
We compute $\kappa(Q)$ from the multiplication in $\Lambda$ and the distinguished idempotent $e$. Use the model of $Q$ obtained by adjoining $h$ with $|h|=-1$, $dh=e$ and $eh=he=h$. In degree $-1$ the word $xhy$ corresponds to $x\otimes y\in\Lambda e\otimes_k e\Lambda$. The words $xhahy$ with $a\in e\Lambda e$ span degree $-2$, and $d(xhahy)=xahy-xhay$. Thus dividing by boundaries in degree $-1$ imposes exactly the relations $xa\otimes y=x\otimes ay$. We obtain the two-term model of $P_1Q$
\[
 D=\Lambda e\otimes_{e\Lambda e}e\Lambda
   \xrightarrow{\ \partial\ }\Lambda,\qquad
 \partial(x\otimes y)=xy .
\]
Here $B=\ker\partial$ and $A=\operatorname{coker}\partial$. Balancing over $e\Lambda e$ gives the Peiffer identity $(\partial u)v=u(\partial v)$ for $u,v\in D$. In the two-term dg algebra, products of degree-$-1$ elements vanish. For the associative crossed extension $0\to B\to D\to\Lambda\to A\to0$ we give $D$ the product $uv=(\partial u)v$. Over a field its class lies in $HH^3(A,B)$ by Gerstenhaber's description \cite[\S1, Theorem~6(3)]{Ger}.

For $A\ne0$ choose a unital $k$-linear section $\sigma:A\to\Lambda$. Apply a linear section of $D\to\operatorname{im}\partial$ to $\sigma(a)\sigma(b)-\sigma(ab)$ to obtain a bilinear map $v:A^{\otimes2}\to D$ vanishing on unit inputs, with
\[
 \partial v(a,b)=\sigma(a)\sigma(b)-\sigma(ab).
\]
Expand $\sigma(a)\sigma(b)\sigma(c)-\sigma(abc)$ using the two parenthesizations of the triple product. Use $v$ to lift both expansions to $D$. The lift for $a(bc)$ minus that for $(ab)c$ lies in $B=\ker\partial$ and equals
\[
 \gamma(a,b,c)=\sigma(a)v(b,c)-v(ab,c)+v(a,bc)-v(a,b)\sigma(c).
\]
To compare $\gamma$ with the ternary product, choose cycle representatives $f_1$ in the two-term model using $\sigma$ on $A$ and the inclusion on $B$. Take $f_2$ to be $v$ on $A^{\otimes2}$ and zero otherwise. These maps satisfy \cite[(5.2)]{BKS} since $\Lambda$ acts on $B$ through $A$. On three degree-zero inputs \cite[(5.3)]{BKS} gives $-\gamma$. Thus $\gamma$ is a cocycle whose class is independent of both linear sections \cite[Proposition~5.4 and Corollary~5.7]{BKS}. The arity-three identity gives $[\gamma]=\pm[m_3]$ according to the suspension convention \cite[Remark~5.8]{BKS}. Either sign gives the same cyclic submodule $\mathcal K(Q)$.

\Needspace{5\baselineskip}
\begin{example}[The product of a surface node with a line]\label{ex:node}
In the opening example the odd bimodule is nonzero, yet the first Postnikov class vanishes. Let $\sigma$ act on $S=k[[s,a,b]]$ by $(s,a,b)\mapsto(s,-a,-b)$. Then
\[
 R=S^\sigma=k[[s,u,v,w]]/(uv-w^2),\qquad (u,v,w)=(a^2,b^2,ab).
\]
Write $S=R\oplus M$, where $M=Ra+Rb$ is the anti-invariant part. Multiplication by $a$ identifies $M$ with $I=(u,w)$.

Before completion the minimal resolution of the node times the line is $Y_0=\mathbb A^1_s\times\operatorname{Tot}(\mathcal O_{\mathbb P^1}(-2))$, the blow-up of $(u,w)$. Its projection $p$ to $\mathbb P^1$ extends the rational map $[u:w]$, which pulls back to $[a:b]$. Since $p$ is affine and
\[
 p_*p^*\mathcal O(j)=\bigoplus_{m\ge0}\mathcal O(2m+j)\otimes_k k[s],
\]
we have $H^1(Y_0,p^*\mathcal O(j))=0$ for $j=0,\pm1$. For $j=0,1$ the sections are the even and odd parts of $k[s,a,b]$ in $a,b$, respectively. After flat base change to $\operatorname{Spec}R$, the pullback $\mathcal L$ of $\mathcal O(1)$ is relatively ample and generated by its sections. Thus $\mathcal O\oplus\mathcal L$ is a tilting generator \cite[Theorem~B and Proposition~3.2.7]{VdB} with pushforward $R\oplus M$.

Since the fixed locus has codimension two, Auslander's theorem \cite[Proposition~5.6(2)]{IW} gives $\Lambda=\operatorname{End}_R(S)\cong S\rtimes\langle\sigma\rangle$. This is an NCCR \cite[proof of Theorem~5.7]{IW}. In the quotient by $\Lambda e\Lambda$ the relation $e=(1+\sigma)/2=0$ gives $\sigma=-1$, so the skew relations force $a=b=0$ and leave $s$ unrestricted. By Proposition~\ref{geom:odd} with parameter $s$,
\[
 A\cong k[[s]],\qquad B\cong\omega_A\cong A.
\]
Since $\operatorname{pd}_A k=1$, Lemma~\ref{lem:audited-coefficient-vanishing} with $d=2$ gives $HH^3(A,A)=0$ for ordinary algebraic cochains. Thus $\mathcal K(Q)=0$. For any other NCCR in Theorem~\ref{geom:higher} with ordinary contraction algebra $k[[s]]$, the same vanishing forces its cyclic submodule to be zero. The theorem therefore recovers $R$ from $A$ alone.
\end{example}

For a single curve we can recover $Q$ up to quasi-isomorphism from $A$ even without a vanishing theorem for $HH^3(A,\omega_A)$. We first show how to present the ordinary derived quotient by a completed dg algebra.

\section{Ordinary and completed derived idempotent quotients}
\label{sec:ordinary-completed-quotients}

The derived quotient in \S\ref{sec:audited-postnikov} is formed with ordinary tensor products. A quiver model for an NCCR, on the other hand, involves a completed path algebra. To compute the ordinary derived quotient by deleting the free vertex, we compare the ordinary and completed bar complexes and then contract the kernel of the projection onto paths avoiding that vertex. All completions are taken degree by degree. We test quasi-isomorphisms on the underlying complexes of $k$-vector spaces. For the derived quotient and the uncompleted quiver calculation see \cite[\S9]{BCL} and \cite[Theorem~7.1 and \S7.2]{KYII}.

\subsection{The two bar complexes}

Let $k$ be a field. Recall that a pseudocompact $k$-vector space is an inverse limit of finite-dimensional discrete vector spaces. Continuous duality gives an anti-equivalence with the category of vector spaces and takes $\widehat\otimes_k$ to $\otimes_k$. In particular, completed tensor products over $k$ are exact. A choice of basis in the continuous dual expresses the original space as a product of copies of $k$.

For a nonpositive dg algebra $D$ with a closed degree-zero idempotent $e$, put
\[
 B(D,e)=D\langle h\rangle/(eh=he=h),
 \qquad |h|=-1,\qquad dh=e.
\]
This models the ordinary derived quotient. In a word with $q\ge1$ occurrences of $h$, the first and last coefficients belong to $De$ and $eD$, respectively, and the intervening ones belong to $eDe$. If $D$ is pseudocompact with continuous differential, complete these tensor products over $k$. The resulting dg algebra $\widehat B(D,e)$ has underlying graded vector space
\[
 D\oplus\bigoplus_{q\geq1}
 \left(De\widehat\otimes_k(eDe)^{\widehat\otimes_k(q-1)}
                 \widehat\otimes_k eD\right)[q].
\]
Only $q\le n$ can occur in degree $-n$. To multiply two words, concatenate them and multiply the adjacent coefficients. The differential acts on the coefficients and replaces each $h$ in turn by $e$, with the Koszul signs. These replacements give the bar differential, including the augmentation for $q=1$.

\Needspace{5\baselineskip}
\begin{lemma}[Comparison for finite modules over a complete base]
\label{lem:ordinary-completed-bar}
Let $(R,\mathfrak m,k)$ be a complete noetherian local commutative $k$-algebra, and let $\Lambda$ be an $R$-algebra finite as an $R$-module. Suppose $e\in\Lambda$ is an idempotent with $e\Lambda e=R$. Give all finite $R$-modules their $\mathfrak m$-adic topology. Then the natural dg algebra map
\[
 B(\Lambda,e)\longrightarrow\widehat B(\Lambda,e)
\]
is a quasi-isomorphism of ordinary dg algebras.
\end{lemma}
\begin{proof}
Put $N=\Lambda e$ and $M=e\Lambda$. The two quotients are cones of the multiplication maps in the following diagram of $\Lambda$-bimodule complexes.
\[
 \begin{array}{ccccc}
 \operatorname{Bar}(N,R,M)&\longrightarrow&\Lambda&\longrightarrow&B(\Lambda,e),\\
 \downarrow&&\Vert&&\downarrow\\
 \widehat{\operatorname{Bar}}(N,R,M)&\longrightarrow&\Lambda&\longrightarrow&
       \widehat B(\Lambda,e).
 \end{array}
\]
The left vertical arrow completes the tensor products in each bar degree. It induces the map in the statement on the cones, so it suffices to prove that it is a quasi-isomorphism.

We will compute both bar complexes using flat resolutions of the ordinary right $R$-module $N$. Let $P$ be its completed bar resolution, with terms
\[
 P^{-q}=N\widehat\otimes_k R^{\widehat\otimes_k q}
                   \widehat\otimes_k R\qquad(q\geq0).
\]
Inserting the unit of $R$ contracts the augmented complex continuously over $k$. Writing $N\widehat\otimes_k R^{\widehat\otimes_k q}$ as $\prod_I k$ identifies $P^{-q}$ with $\prod_I R$ as a right $R$-module. Since $R$ is noetherian, every finitely generated ideal $I_0$ is finitely presented. Hence
\[
 I_0\otimes_R\prod_I R\cong\prod_I I_0,
\]
and the map to $\prod_I R$ is the product of the inclusions $I_0\hookrightarrow R$. The ideal criterion for flatness shows that each $P^{-q}$ is flat over $R$.

To obtain the completed two-sided bar complex from $P$, it suffices to tensor over $R$ with $M$ in the ordinary sense. Indeed $M$ is finitely presented, so in each degree we have
\[
 (\prod_I R)\otimes_R M\cong\prod_I M
       \cong(\prod_I R)\widehat\otimes_R M.
\]
The map from the ordinary bar resolution of $N$ to $P$ induces the identity on $N$. Its cone is thus a bounded-above acyclic complex of flat modules. The cycles are flat by descending induction, using the short exact sequences from one cycle module to the next. These sequences stay exact upon tensoring with $M$. Hence the map on two-sided bar complexes is a quasi-isomorphism.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}[Invariance of the completed $h$-word construction]
\label{lem:completed-h-invariance}
Let $D\to D'$ be a continuous quasi-isomorphism of nonpositive pseudocompact dg algebras carrying $e$ to $e'$. Then
\[
 \widehat B(D,e)\longrightarrow\widehat B(D',e')
\]
is a quasi-isomorphism of underlying ordinary dg algebras.
\end{lemma}
\begin{proof}
Filter both complexes by words containing at most $q$ copies of $h$. Replacing $h$ by $e$ lowers $q$, so only the internal differential acts on the associated graded. In filtration degree zero the induced map is $D\to D'$. In positive filtration degrees it is a completed tensor product of the maps on $De$, $eDe$ and $eD$. Each of these is a quasi-isomorphism, since $D\to D'$ commutes with the idempotent projections. Continuous duality and the K\"unneth theorem for bounded-below complexes over $k$ give the same conclusion for their completed tensor products. The comparison on the associated graded suffices since the filtration in degree $-n$ stops at $q=n$.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Deleting the free vertex}

\Needspace{5\baselineskip}
\begin{lemma}[Deleting vertices in a minimal complete tensor model]
\label{lem:completed-deletion}
Let $l=k^r$, let $V$ be a finite-dimensional graded $l$-bimodule concentrated in nonpositive degrees, and let
\[
 T=(\widehat T_lV,d),\qquad d(V)\subseteq(V)^2.
\]
Delete the vertex $e$ and project the differentials onto paths avoiding $e$ to obtain $T'$. The projection $\widehat B(T,e)\to T'$ sending $h$ and $e$ to zero is a quasi-isomorphism of ordinary dg algebras.
\end{lemma}
\begin{proof}
The projection is surjective. Its kernel consists of formal sums of paths visiting $e$. Let $F^p$ consist of sums in which each path contains at least $p$ letters from $V$, giving $h$ weight zero. This is the completed tensor-product topology in each degree. Indeed the number of $h$'s is bounded there, so bounds on the lengths of the intervening paths and bounds on their total length are cofinal.

First use the differential $d_0$ with $d_0(V)=0$ and $d_0(h)=e$. Write a path in the kernel as $P h^m S$, ending $P$ at the first visit to $e$ and taking $m\ge0$ maximal there. Thus $S$ is empty or starts with an arrow from $V$. Define
\[
 H_0(P h^m S)=
 \begin{cases}
  (-1)^{|P|}P h^{m+1}S,&m\text{ even},\\
  0,&m\text{ odd}.
 \end{cases}
\]
The operator $H_0$ squares to zero and preserves the filtration. The differential of $h^m$ is zero for $m$ even and $h^{m-1}$ for $m$ odd. Thus in $(d_0H_0+H_0d_0)(P h^m S)$ the first block of $h$'s contributes $P h^m S$, while the two terms from differentiating $S$ cancel. By continuity $d_0H_0+H_0d_0=1$ on the whole kernel.

It remains to restore the differential on the original arrows. The operator $\delta=d-d_0$ preserves the kernel, since each path in the differential of an arrow has the same endpoints as the arrow. Minimality implies that $\delta$ increases the number of letters from $V$ by at least one. This makes $\delta H_0$ topologically nilpotent, as required in the perturbation lemma \cite[\S2.4]{Crainic}. The series
\[
 H=H_0(1+\delta H_0)^{-1}
   =\sum_{j\geq0}(-1)^jH_0(\delta H_0)^j
\]
converges on the kernel. To check the contraction identity, put $U=1+\delta H_0$. Since $d\delta=-\delta d_0$ and $d_0H_0+H_0d_0=1$, we have $dU=Ud_0$. Consequently $(dH+Hd)U=dH_0+H_0d_0=U$. Invertibility of $U$ gives $dH+Hd=1$.
\end{proof}

\Needspace{5\baselineskip}
\begin{theorem}[Ordinary quotient from a complete quiver model]
\label{thm:ordinary-completed-bridge}
Let $R,\Lambda,e$ satisfy Lemma~\ref{lem:ordinary-completed-bar}. Suppose $\Lambda$, with its complete topology and chosen idempotents, admits a minimal complete tensor model $T$ as in Lemma~\ref{lem:completed-deletion}, connected to $\Lambda$ by a zigzag of continuous quasi-isomorphisms of pseudocompact dg algebras preserving the idempotents. Then
\[
 \Lambda/^{\mathbf L}\Lambda e\Lambda\simeq T'
\]
as ordinary dg algebras. No finite-dimensionality of $\Lambda/\Lambda e\Lambda$ is required.
\end{theorem}
\begin{proof}
We use the zigzag
\[
 B(\Lambda,e)\longrightarrow\widehat B(\Lambda,e)
 \simeq\widehat B(T,e)\longrightarrow T'.
\]
Lemmas~\ref{lem:ordinary-completed-bar} and~\ref{lem:completed-deletion} give the outer arrows. For the middle zigzag, each intermediate dg algebra $D$ between $\Lambda$ and $T$ has vanishing positive cohomology. Replace $D$ by $\tau_{\le0}D$. Its degree-zero term $Z^0(D)$ is closed and contains the chosen idempotents, and $\tau_{\le0}D\hookrightarrow D$ is a continuous quasi-isomorphism. Lemma~\ref{lem:completed-h-invariance} now applies to every arrow of the truncated zigzag.
\end{proof}

\subsection{The Ginzburg model}
Return to the threefold setting of \S\ref{sec:intrinsic-geometry}. For a finite quiver $\Delta$ with potential $V$, the completed Ginzburg algebra $\Gamma(\Delta,V)$ has an arrow $a^*$ of degree $-1$ opposite each original arrow $a$ of degree zero, and a loop $t_i$ of degree $-2$ at each vertex $i$. Its differential is
\[
 da=0,\qquad d a^*=\partial_a V,\qquad
 dt_i=e_i\Bigl(\sum_a [a,a^*]\Bigr)e_i .
\]
We call this model minimal when the potential has order at least three.

\Needspace{5\baselineskip}
\begin{proposition}[The potential model of the ordinary quotient]
\label{geom:ginzburg}
A basic NCCR $\Lambda$ in the preceding setting has a minimal complete Ginzburg model on its primitive vertices. If $e$ is its free vertex, then its ordinary derived quotient is quasi-isomorphic to the completed Ginzburg algebra obtained by deleting that vertex and the cycles through it.
\end{proposition}
\begin{proof}
Since $R$ is a complete local Gorenstein normal domain of dimension three, the Iyama--Reiten theorem in \cite[Theorem~3.12]{HKauthor} makes $\Lambda$ bimodule $3$-Calabi--Yau in the pseudocompact setting. This structure is exact by \cite[Corollary~9.3]{VdBCY} since $\Lambda$ is concentrated in degree zero. As $\Lambda$ is basic, its semisimple quotient is a product of copies of $k$. Over this vertex algebra Van den Bergh's construction \cite[Theorem~10.2.2 and \S10.3]{VdBCY} gives a minimal Ginzburg model of $\Lambda$ including the free vertex. Its weak equivalences induce quasi-isomorphisms on underlying complexes \cite[\S6 and Appendix~A]{VdBCY}.

The modules $\Lambda e,e\Lambda$ are finite over $R=e\Lambda e$. By Theorem~\ref{thm:ordinary-completed-bridge} we can therefore compute $Q$ by deleting $e$ from this model. To see which potential remains, write $\pi$ for projection onto paths avoiding $e$. For each surviving arrow $a$ we have $\pi(\partial_a V)=\partial_a\pi(V)$, since cutting a cycle at $a$ leaves every visit to $e$ intact. Likewise the projection of $dt_i$ at a remaining vertex is the sum of the commutators for the surviving arrows, taken at $i$. These are the Ginzburg differentials for $\pi(V)$.
\end{proof}

\section{Potentials and contractions with one curve}

\label{sec:moser-rigidity}

When the reduced closed fibre is a single $\mathbb P^1$, the Ginzburg model of Proposition~\ref{geom:ginzburg} has one vertex. Can we recover this model from its Jacobi algebra? We give a criterion for right equivalence of potentials at all orders (Theorem~\ref{moser:equalideal}). Homogeneity of the Jacobian ideal then lets us recover the model up to quasi-isomorphism (Theorem~\ref{geom:recognition}). This proves the nonisolated case of Theorem~\ref{intro:curves}(i).

\subsection{Right equivalence at every order}

Let $k$ be an algebraically closed field of characteristic zero. Put
\[
 T=k\langle\!\langle x_1,\ldots,x_s\rangle\!\rangle,
 \qquad \mathfrak n=(x_1,\ldots,x_s),
 \qquad T_{\mathrm{cyc}}=T/\overline{[T,T]},
\]
and write $\pi:T\to T_{\mathrm{cyc}}$ for the quotient map. We consider potentials $W\in\pi(\mathfrak n^2)$. The Jacobian ideal $J(W)$ is the closure of the two-sided ideal generated by the cyclic derivatives of $W$ in the arrow-adic topology. The Jacobi algebra is $\operatorname{Jac}(W)=T/J(W)$. A right equivalence from $W$ to $V$ is a continuous augmented automorphism of $T$ carrying $W$ to $V$ in $T_{\mathrm{cyc}}$.

Over $\mathbb C$, for potentials of order at least three with finite-dimensional Jacobi algebras, Hua--Zhou \cite[Theorem~3.5]{HZ} characterize right equivalence by an isomorphism of Jacobi algebras preserving the cyclic classes of the potentials. We follow their argument along the pencil joining $W$ and $V$ \cite[Lemmas~3.17--3.18 and proof of Theorem~3.5]{HZ}, imposing a condition on its tangent vector directly. For the commutative case of strongly Euler homogeneous germs see \cite[Theorem~3.4]{ES}. In the absence of finite determinacy we need a single formal substitution realizing the equivalences at all orders.

\Needspace{5\baselineskip}
\begin{corollary}[Right equivalence from jets]\label{moser:transporters}
Let $W,V\in T_{\mathrm{cyc}}$. If their $N$-jets are right equivalent for every $N$, then $W$ and $V$ are right equivalent.
\end{corollary}
\begin{proof}
Put $T_N=T/\mathfrak n^{N+1}$ and $G_N=\operatorname{Aut}_{\rm aug}(T_N)$ for $N\ge1$. Write $W_N,V_N$ for the images of $W,V$ in $(T_N)_{\rm cyc}$. The images of the generators have an invertible linear part and arbitrary higher terms. Thus $G_N$ is an algebraic group acting on $(T_N)_{\rm cyc}$ compatibly with truncation. The elements carrying $W_N$ to $V_N$ form a nonempty coset of the stabilizer of $W_N$. Lemma~\ref{cat:contactdescent} gives elements $g_N$ in these cosets with $g_{N+1}$ reducing to $g_N$. The limits of $g_N$ and $g_N^{-1}$ are inverse continuous substitutions. The first carries $W$ to $V$ since $\bigcap_N([T,T]+\mathfrak n^{N+1})=\overline{[T,T]}$.
\end{proof}

\Needspace{5\baselineskip}
\begin{theorem}[An equal-ideal criterion]
\label{moser:equalideal}
Let $W,V\in\pi(\mathfrak n^2)$.  Suppose that
\[
 J(W)=J(V)=I,
 \qquad V-W\in\pi(\mathfrak n I).
\]
Then $W$ and $V$ are right equivalent.  The resulting automorphism preserves $I$.
\end{theorem}
\begin{proof}
Fix $N\ge1$ and work first over $\mathbb C$. With $T_N,G_N$ as in Corollary~\ref{moser:transporters}, let $E_N$ be the image of $\pi(\mathfrak n I)$ in $(T_N)_{\mathrm{cyc}}$. The Lie algebra of $G_N$ consists of the augmented derivations of $T_N$. For $U\in\pi(\mathfrak n^2)$ the tangent space at $U_N$ to its orbit is given by the formula of Hua--Zhou \cite[Lemmas~2.14--2.15 and~4.3]{HZtrace} for the quiver with one vertex and $s$ loops,
\[
 \{D(U_N):D\in\operatorname{Der}_{\mathrm{aug}}(T_N)\}
   =\pi\bigl(\mathfrak n J(U)\bigr)_N.
 \tag{*}\label{moser:tangent}
\]

Consider the pencil $U_t=(1-t)W+tV$. By \eqref{moser:tangent} the tangent spaces to the two endpoint orbits agree with $E_N$. To compare the intermediate orbits, put
\[
 L_N(t):\operatorname{Der}_{\mathrm{aug}}(T_N)
           \longrightarrow (T_N)_{\mathrm{cyc}},
 \qquad D\longmapsto D((U_t)_N).
\]
The entries of $L_N(t)$ are affine linear in $t$. Its image is contained in $E_N$ since $J(U_t)\subseteq I$, and equals $E_N$ at $0$ and $1$. If $E_N=0$, the hypothesis on $V-W$ implies $V_N=W_N$. Otherwise the locus $\Omega_N$ on which $L_N(t)$ has rank $\dim E_N$ is the complement of a finite set in $\mathbb C$ and contains both endpoints.

The velocity $\Delta_N=(V-W)_N$ lies in $E_N$, so the local triviality argument of \cite[proof of Theorem~3.5, \S3.5]{HZ} applies on $\Omega_N$. At $t_0\in\Omega_N$ choose a nonzero minor of $L_N(t_0)$ of size $\dim E_N$. Inverting it near $t_0$ gives a holomorphic family of augmented derivations $D_t$ satisfying $D_t((U_t)_N)=\Delta_N$. The factor $\mathfrak n$ in the tangent space formula allows us to take $D_t(x_i)$ in the image of $\mathfrak n$. Solve $\dot g_t=-g_tD_t$, $g_{t_0}=1$, locally in $G_N$ by left translation of $-D_t$. Then
\[
 \frac{d}{dt}g_t((U_t)_N)
       =g_t\bigl(\Delta_N-D_t((U_t)_N)\bigr)=0 .
\]
The orbit of $(U_t)_N$ is therefore locally constant on the connected set $\Omega_N$, so $W_N$ and $V_N$ are right equivalent.

For an arbitrary algebraically closed field $k$ of characteristic zero, the argument at order $N$ involves only the two jets. Choose a finitely generated subfield $k_0$ containing their coefficients. The equality of the images of $L_N(0)$ and $L_N(1)$ and the membership of $\Delta_N$ in their common image are rank conditions over $k_0$. They persist under an embedding $k_0\hookrightarrow\mathbb C$. Since $L_N(t)=(1-t)L_N(0)+tL_N(1)$, the complex argument applies to these matrices. Hence the finite-type $k_0$-scheme defined in $G_N$ by $g(W_N)=V_N$ has a complex point. Its base change to $k$ is nonempty and thus has a $k$-point.

This gives a right equivalence at each order. By Corollary~\ref{moser:transporters} there is a formal automorphism $g$ with $g(W)=V$. Applying the cyclic chain rule to $g$ and $g^{-1}$ gives $g(J(W))=J(g(W))=J(V)$, whence $g(I)=I$.
\end{proof}

\subsection{A homogeneous ideal of relations}

For Jacobi-finite potentials of order at least three, Hua--Zhou \cite[Theorem~1.2]{HSaito} characterize right equivalence to a weighted homogeneous potential by the vanishing of the cyclic class in the Jacobi algebra. Here we assume homogeneity of the Jacobian ideal. The cyclic Euler identity then puts each potential in $\pi(\mathfrak n I)$ even if the quotient by $I$ is infinite-dimensional.

\Needspace{5\baselineskip}
\begin{corollary}[Homogeneous Jacobian ideals]
\label{moser:homogeneousideal}
Give the variables positive integral weights.  Suppose that $J(W)=J(V)=I$ and that the closed ideal $I$ is homogeneous for these weights.  Then $W$ and $V$ are right equivalent. Neither potential is required to be homogeneous.
\end{corollary}
\begin{proof}
Let $w_i$ be the weight of $x_i$ and write $V=\sum_{d>0}V_d$ by weight. Since $I$ is homogeneous and $\partial_i V\in I$, each component $\partial_iV_d$ lies in $I$. The series
\[
 b_i=\sum_{d>0}\frac{w_i}{d}\,\partial_iV_d
\]
converges in the arrow-adic topology. Indeed the summands have weights $d-w_i$ and the positive weights induce this topology. Thus $b_i\in I$ by closedness. Applying the cyclic Euler identity to each $V_d$ and summing yields
\[
 V=\pi\left(\sum_i x_i b_i\right)\in\pi(\mathfrak n I).
\]
The same computation gives $W\in\pi(\mathfrak n I)$. Hence their difference satisfies the hypothesis of Theorem~\ref{moser:equalideal}.
\end{proof}

\Needspace{10\baselineskip}
\begin{corollary}[Recognition by an ordinary algebra]
\label{moser:recognition}
Let $W\in\pi(\mathfrak n^3)$ have a Jacobian ideal homogeneous for some positive integral weights, and let $V\in\pi(\mathfrak n^3)$.  An isomorphism of ordinary unital $k$-algebras
\[
 \operatorname{Jac}(V)\cong\operatorname{Jac}(W)
\]
implies that $V$ and $W$ are right equivalent.  In particular this holds if $W$ is positively weighted homogeneous.  This is an existence statement. We do not prescribe the induced isomorphism of Jacobi algebras.
\end{corollary}
\begin{proof}
Write $q_V,q_W$ for the quotient maps and fix an isomorphism $\varphi:\operatorname{Jac}(V)\to\operatorname{Jac}(W)$. In each quotient the image of $\mathfrak n$ is the Jacobson radical. Indeed $1-a$ is invertible by the geometric series for every $a$ in this ideal, and the quotient by the ideal is $k$. Thus $\varphi$ is continuous for the quotient topologies.

Choose $f_i\in\mathfrak n$ lifting $\varphi(q_V(x_i))$ along $q_W$. The substitution $g(x_i)=f_i$ satisfies $q_Wg=\varphi q_V$. Both Jacobian ideals lie in $\mathfrak n^2$, so the linear part of $g$ is the isomorphism on cotangent spaces induced by $\varphi$. Consequently $g$ is invertible. By the cyclic chain rule and the equality of kernels $\ker(q_Wg)=\ker q_V$, we have
\[
 J(g(V))=g(J(V))=J(W).
\]
By Corollary~\ref{moser:homogeneousideal} there is an automorphism $h$ carrying $g(V)$ to $W$. It preserves $J(W)$ by the chain rule. Writing $\bar h$ for the induced automorphism of $\operatorname{Jac}(W)$, we see that the right equivalence $hg$ induces $\bar h\varphi$. The construction gives no reason for $\bar h$ to be the identity.
\end{proof}

To compare minimal presentations we shall use one adapted to the grading. Suppose $A=\prod_{d\ge0}A_d$, with $A_0=k$ and finite-dimensional weight spaces, and that the weight and radical-adic topologies agree. Choose homogeneous elements $a_1,\ldots,a_s$ lifting a basis of $\operatorname{rad}A/(\operatorname{rad}A)^2$. Give $x_i$ the weight of $a_i$. Then $\rho:T\to A$, $x_i\mapsto a_i$, is graded and continuous. Products of $j$ of the $a_i$ span the $j$th radical power modulo the next, so lifting one degree at a time gives a preimage in $T$ of each element of $A$. The ideal $\ker\rho$ is closed, homogeneous and contained in $\mathfrak n^2$.

\subsection{The Ginzburg algebra of a local Jacobi algebra}

\Needspace{5\baselineskip}
\begin{theorem}[Algebraic recognition of positively graded enhancements]
\label{geom:recognition}
Let $A$ be a complete local Jacobi algebra admitting a positive grading with degree-zero part $k$, finite-dimensional weight pieces, and a homogeneous minimal continuous presentation. The positive-degree topology is required to agree with its radical-adic topology. Among minimal completed Ginzburg algebras, $H^0\cong A$ determines the quasi-isomorphism class as an ordinary dg algebra. Consequently all NCCR derived quotients in \S\ref{sec:intrinsic-geometry} with this ordinary algebra are quasi-isomorphic.

For all such $Q$ and all isomorphisms $\alpha:H^0Q\to A$, form the submodules $\alpha_*\mathcal K(Q)\subseteq HH^3(A,\omega_A)$ using the coefficient map of Proposition~\ref{geom:odd}. Let $\mathfrak P_{\rm geom}(A)$ be the set of these submodules, with $\operatorname{Aut}(A)$ acting by the same rule. Then
\[
 \left|\mathfrak P_{\rm geom}(A)/\operatorname{Aut}(A)\right|=1
\]
whenever the set is nonempty.
\end{theorem}
\begin{proof}
Let $W_i$ be minimal potentials in completed path algebras $T_i$ and choose isomorphisms $\operatorname{Jac}(W_i)\cong A$, giving quotient maps $q_i:T_i\to A$. Since $A$ is local, each quiver has one vertex. Minimality implies that its loops map to a basis of $\operatorname{rad}A/(\operatorname{rad}A)^2$. Lift their images along the fixed homogeneous presentation $\rho:T\to A$. As in the proof of Corollary~\ref{moser:recognition}, these lifts define continuous algebra isomorphisms $f_i:T_i\to T$ with $\rho f_i=q_i$. Thus
\[
 J(f_i(W_i))=f_i(J(W_i))=\ker\rho\qquad(i=1,2).
\]
By Corollary~\ref{moser:homogeneousideal} some automorphism $g$ of $T$ carries $f_1(W_1)$ to $f_2(W_2)$. The right equivalence $f_2^{-1}g f_1$ from $W_1$ to $W_2$ extends to an isomorphism of completed Ginzburg algebras \cite[Lemma~2.9]{KYang}.

For $Q_i$ as in the statement, Proposition~\ref{geom:ginzburg} therefore gives a zigzag inducing some $\varphi:H^0Q_1\to H^0Q_2$. Truncate as in Theorem~\ref{geom:higher} and apply Lemma~\ref{geom:cyclic-orbit} to get $\varphi_*\mathcal K(Q_1)=\mathcal K(Q_2)$. For any $\alpha_i:H^0Q_i\xrightarrow{\sim}A$ the automorphism $\alpha_2\varphi\alpha_1^{-1}$ thus carries $(\alpha_1)_*\mathcal K(Q_1)$ to $(\alpha_2)_*\mathcal K(Q_2)$.
\end{proof}

\subsection{The single-curve case}\label{sec:single-curve-integration}
When the reduced closed fibre is a single $\mathbb P^1$, Brown--Wemyss \cite[Corollary~9.4(2)(b)]{BWclass} give the following list of ordinary contraction algebras in the divisor-to-curve case (see also \cite{BWnormal}). The presentation by $x^2$ has two variables, whereas its minimal presentation has one.

\Needspace{5\baselineskip}
\begin{corollary}[The single-curve divisor forms]
\label{moser:divisorforms}
For each of
\[
 x^2y+y^{2r+1}\quad(r\ge1),\qquad x^2y,\qquad x^3/3+xy^3,
\]
the ordinary complete Jacobi algebra determines the right-equivalence class of every minimal potential having that Jacobi algebra. For $k[[y]]=\operatorname{Jac}(x^2)$ the unique minimal potential model is the one-loop zero potential.  Consequently the ordinary algebra determines the completed Ginzburg model in all four cases.
\end{corollary}
\begin{proof}
The three displayed potentials have order at least three and are homogeneous for weights $(r,1)$, $(1,1)$ and $(3,2)$, respectively. Hence Corollary~\ref{moser:recognition} applies. The cotangent space of $k[[y]]$ has dimension one, so a minimal presentation of this algebra has one loop. A nonzero derivative would give an Artinian quotient of $k[[y]]$. The derivative therefore vanishes, forcing the potential to be constant in characteristic zero and hence zero by minimality. In each case right equivalence induces an isomorphism of the completed Ginzburg dg algebras \cite[Lemma~2.9]{KYang}.
\end{proof}

\begin{remark}[Quadratic presentations]
Suppose a potential $V$ in two variables has Jacobi algebra $k[[z]]$. Write $\rho:T\twoheadrightarrow k[[z]]$ for the quotient map, with $\rho(x)=a(z)$ and $\rho(y)=b(z)$. Surjectivity on cotangent spaces lets us assume, after interchanging $x,y$ if necessary, that $b$ has nonzero linear term. The substitution $g(x)=x+a(y)$, $g(y)=b(y)$ is therefore invertible. If $\rho_0(x)=0$ and $\rho_0(y)=z$, then $\rho=\rho_0g$. Hence $J(g(V))=g(\ker\rho)=(x)=J(x^2)$. Corollary~\ref{moser:homogeneousideal} gives a right equivalence to $x^2$ on two loops. The minimal presentation of the same Jacobi algebra in Example~\ref{ex:node} uses only $y$.
\end{remark}

\Needspace{5\baselineskip}
\begin{corollary}[Smooth single-curve reconstruction]\label{geom:onecurve}
Let $f_i:X_i\to\operatorname{Spec}R_i$ be projective crepant birational morphisms from regular threefolds to complete local complex cDV hypersurfaces. Suppose the fibres have dimension at most one and the reduced closed fibre is an irreducible $\mathbb P^1$. Then
\[
 A_{\rm con}(f_1)\cong A_{\rm con}(f_2)\quad\Longrightarrow\quad
 R_1\cong R_2.
\]
\end{corollary}
\begin{proof}
Work over $k=\mathbb C$. To apply Van den Bergh's construction we first show that $\mathbf Rf_{i*}\mathcal O_{X_i}\simeq \mathcal O_{\operatorname{Spec}R_i}$. In degree zero this follows from normality and proper birationality. For higher degrees use relative vanishing over the complete local base \cite[Theorem~A(i), case~(a), and Definition~2.5(iv)]{Murayama}. The Gorenstein base has a dualizing complex and the source is regular. Take $\Delta=M=0$. The zero divisor is relatively nef and big since the generic fibre is a point. We obtain $R^jf_{i*}\omega_{X_i}=0$ for $j>0$. Crepancy gives $\omega_{X_i}\cong f_i^*\omega_{R_i}\cong\mathcal O_{X_i}$, as required.

The bound on the fibre dimension now lets us apply \cite[Theorems~A and~B]{VdB}. The basic tilting generator pushes forward to $R_i\oplus M_i$ with one nonfree indecomposable summand for the single component of the reduced closed fibre. Over the normal complete local base with coefficient field $\mathbb C$, crepancy and regularity of $X_i$ imply that $R_i\oplus M_i$ and $\Lambda_i=\operatorname{End}_{R_i}(R_i\oplus M_i)$ are Cohen--Macaulay and that $\Lambda_i$ has finite global dimension \cite[Proposition~3.2.10 and Corollary~3.2.11]{VdB}. Since $R_i$ is a normal $3$-sCY domain and $R_i\oplus M_i$ is reflexive, $\Lambda_i$ is an NCCR by \cite[Lemma~2.23]{IW}. Put $A_i=A_{\rm con}(f_i)=\underline{\operatorname{End}}_{R_i}(M_i)$.

We can tell from $A_i$ whether the singularity is isolated. Indeed, $(A_i)_{\mathfrak p}=0$ precisely when the identity of $(M_i)_{\mathfrak p}$ factors through a free module, equivalently when $(M_i)_{\mathfrak p}$ is free. This holds at regular primes by the maximal Cohen--Macaulay property. At a singular prime it would make $(\Lambda_i)_{\mathfrak p}$ a matrix algebra over a singular local ring, contradicting finite global dimension. Thus $\operatorname{Supp}_{R_i} A_i=\operatorname{Sing}R_i$.

As $A_i$ is finite over $R_i$, the common algebra $A\cong A_1\cong A_2$ is finite-dimensional exactly in the isolated case. Then Corollary~\ref{geom:isolated} gives $R_1\cong R_2$. Otherwise Brown--Wemyss \cite[Theorem~9.2 and Corollary~9.4(2)(b)]{BWclass} place $A$ on the list in Corollary~\ref{moser:divisorforms}. In their notation set $r=m-1$ in $y^{2m-1}$. For the last potential, choose $\lambda\in\mathbb C^\times$ with $\lambda^9=3$. Then $x\mapsto\lambda^{-3}x$, $y\mapsto\lambda y$ sends $x^3+xy^3$ to $x^3/3+xy^3$. By Theorem~\ref{geom:recognition} the two derived quotients are quasi-isomorphic. Since the bases have the same dimension, Proposition~\ref{cat:quotient} gives $R_1\cong R_2$.
\end{proof}

This argument uses the existence of an isomorphism $A_1\cong A_2$. For a \emph{specified} isomorphism $\varphi:A_1\to A_2$, a zigzag $Q_1\simeq Q_2$ inducing $\varphi$ exists precisely when $\varphi_*\mathcal K(Q_1)=\mathcal K(Q_2)$ in $HH^3(A_2,\omega_{A_2})$, by Theorem~\ref{geom:higher}.

\section{A family of crepant resolutions of type \texorpdfstring{$D_5$}{D5}}\label{d5:section}

For a single curve the ordinary contraction algebra determines the base by Corollary~\ref{geom:onecurve}. With five curves over the closed point we shall vary the base while keeping the graded algebra $H^\bullet(Q)$ fixed up to isomorphism. An arc in the Cartan space of type $D_5$ determines both a surface equation and a quiver relation. We look for a variation of the arc that can be undone in the quiver algebra by changing the central parameter $t$ and the arrows. On the hypersurface side we must exclude changes of \emph{all} four coordinates.

\subsection{The arcs in the Cartan space}

Write $O=\mathbb C[[t]]$. For a point $z$ of the Cartan space put
\[
 P(z)=\prod_{i=1}^5 z_i,\qquad
 F_z(Y)=\prod_{i=1}^5(Y-z_i^2),\qquad
 G_z(Y)=\frac{F_z(Y)-F_z(0)}Y .
\]
The surface equation is $\mathscr H_z=X^2+YZ^2+2P(z)Z+G_z(Y)$ (\S\ref{d5:geometry}). To have a single exceptional curve over the generic point of the singular line we need exactly one root hyperplane to contain the arc. We take $z_1+z_2=0$ and write $x=t^2a(t)$, with $a_2=-a_1$ and
\[
 a(0)=\alpha=(1,-1,2,3,4).
\]
Since $x_i$ has order two, $\mathscr H_x-(X^2+YZ^2+Y^4)$ has ordinary order at least seven. The four distinct nonzero squares among the $\alpha_i$ will give a Vandermonde determinant in the contact calculation.

Consider an infinitesimal translation of all five roots $z_i^2$ of $F_z$ by the same amount. We need a vector $q(z)$ for which $2z_iq_i(z)$ is independent of $i$. Taking the common value $2P(z)$ gives $q_i(z)=\prod_{j\ne i}z_j$. This vector is tangent to our hyperplane. By \eqref{d5:lattice} the variation of the equation along $q(x)$ lies in the extended contact ideal. Since $q_i(x)$ has order eight, we can divide the vector by $t$. The resulting variation represents a class annihilated by $t$ in the contact algebra. We want this class to be nonzero even though a change of the central parameter will cancel the corresponding variation in the cocentre (\S\ref{d5:parameter}). For $c\in\mathbb C$ put
\begin{equation}\label{d5:family}
 \begin{aligned}
 \xi(c)&=x+c\,q(x)/t,\\
 H_c&=X^2+YZ^2+2P(\xi(c))Z+G_{\xi(c)}(Y),\\
 R_c&=\mathbb C[[t,Y,Z,X]]/(H_c).
 \end{aligned}
\end{equation}

The choice $a(t)=\alpha$ would give $(q(x))'=8q(x)/t$. This defeats the purpose of dividing by $t$, since $(q(x))'$ also gives a variation in the extended contact ideal. More precisely, the test in \S\ref{d5:contactclasses} will be to separate $q(x)/t$ from the $O$-span of $x,x^3,q(x)$ and their $t$-derivatives modulo $t^9$. Powers of vectors are taken componentwise.

The vectors $x,x',x^3$ lie in the span of $a,a',a^3$. We want $(x^3)',q(x),(q(x))'$ to lie in the same span modulo $t^9$, leaving a fourth direction for $q(x)/t$. Put $\eta=P(a)$. Since $q_i(x)=t^8\eta/a_i$, we have
\[
 (q_i(x))'-\frac{\eta'}{\eta}q_i(x)
   =t^7\eta\left(\frac8{a_i}-\frac{t a_i'}{a_i^2}\right).
\]
Setting the expression in parentheses equal to $a_i'$ gives $(a_i^2+t)a_i'=8a_i$. The same equation expresses $a_i^2a_i'$ in terms of $a_i$ and $a_i'$, as required for $(x^3)'$. Only the cubic jet of the solution is needed. We take
\[
 a_i(t)=\alpha_i+\frac{8t}{\alpha_i}
                 -\frac{36t^2}{\alpha_i^3}
                 +\frac{1000t^3}{3\alpha_i^5}.
\]
Indeed, for $s=t/\alpha_i^2$ the solution is $\alpha_i f(s)$, where $(f^2+s)f'=8f$ and $f(0)=1$. Comparing coefficients through $s^2$ gives $8,-36,1000/3$. The first discrepancy between $1/a_i$ and $a_i'/8$ is $t/\alpha_i^3$. This accounts for the fourth direction $a^{-3}$ in the calculation following \eqref{d5:ODEjet}.

Give $(t,Y,Z,X)$ weights $(1,4,6,8)$, so the initial form $H_*$ of $H_0$ has weight $16$. Replacing an $x_i$ of order two by $q_i(x)/t$ of order seven raises weight by five. The first variation $\delta=\partial_cH_c|_{c=0}$ thus starts in weight $21$. Write $\delta_j$ for its component of weight $j$. We will remove $\delta_{21}$ by the coordinate change constructed in \S\ref{d5:allchanges}. The fourth direction gives a nonzero obstruction in weight $22$.

\Needspace{5\baselineskip}
\begin{theorem}\label{d5:counterexample}
Each $R_c$ in \eqref{d5:family} is a complete local cDV ring of dimension three with general surface section of type \(D_5\). There is a projective crepant resolution \(f_c:X_c\to\operatorname{Spec}R_c\) with \(X_c\) regular and all fibres of dimension at most one. The reduced closed fibre is the full \(D_5\) configuration. The reduced singular locus of $\operatorname{Spec}R_c$ is a smooth curve with generic transverse singularity of type \(A_1\).

Let \(A_c\) be the basic ordinary contraction algebra of \(f_c\), and let \(Q_c\) be its derived quotient. Then
\begin{equation}\label{d5:constant}
 A_c\cong A_{c'},\qquad
 H^*(Q_c)\cong H^*(Q_{c'})
 \quad\text{for all }c,c'\in\mathbb C.
\end{equation}
The graded isomorphisms preserve all products, including odd--odd products, and may be chosen to match the hypersurface periods. For the bases we have
\begin{equation}\label{d5:distinct}
 R_c\cong R_{c'}\quad\Longrightarrow\quad c=c'.
\end{equation}
In fact, if \(c\ne c'\), the equations are contact inequivalent modulo \((t,Y,Z,X)^{23}\).
\end{theorem}

Pulling the simultaneous resolution back along $\xi(c)$ gives the moment relations used to construct the isomorphisms $A_c\to A_0$ (\S\S\ref{d5:geometry}--\ref{d5:parameter}). We extend the resulting maps $A_c\to A_{c'}$ to the odd bimodules and normalize the extensions to preserve odd--odd products (\S\ref{d5:graded}). To use the obstruction in weight $22$, we shall first show that the singular section and the lowest terms of the equations force every contact equivalence to preserve the weight filtration.

\subsection{The geometric realization and its ordinary algebra}\label{d5:geometry}

The simultaneous resolution of the Du Val family over the Cartan space is projective. Its source is smooth over the Cartan space, and its restriction to each surface fibre is the minimal resolution. A positive root is represented by an effective exceptional cycle precisely over its root hyperplane. In the standard signed coordinates $b$ of $D_5$, the equation of the family is obtained by writing $b$ for $\xi(c)$ in \eqref{d5:family} \cite[Theorem~1 and the \(D_n\) calculation following (11)]{KM}. Katz--Morrison first blow up the ideal displayed on page~22. The remaining singular chart is an \(A_4\) family, whose simultaneous resolution is the closure of a graph in a product of projective lines, as on page~20 of the same paper.

For the basic tilting algebra on the simultaneous resolution we use the deformed preprojective presentation of Crawley--Boevey--Holland \cite{CBH} in the form of Karmazyn \cite[\S4.3, Proposition~4.15]{Karmazyn}. The affine preprojective algebra is free over the Cartan coordinate ring, with moment parameters the values of the simple roots. Quotienting by the ideal of the extending vertex gives the deformed preprojective presentation on the finite diagram.

To use the same Cartan coordinates in the surface equation and the moment relation, consider the Weyl quotient $\pi:\mathfrak h\to\mathfrak h/W$. The two graded identifications of the semiuniversal base with $\mathfrak h/W$ differ by a graded automorphism $\rho$ of the quotient. In both presentations the singular fibres lie exactly over the image of the root hyperplanes, so $\rho$ preserves the reflection discriminant. All roots of $D_5$ have the same length and all reflections have order two. By Kriegl--Losik--Michor \cite[Theorem~5.4]{KLM} in the Weyl group form of Schwarz \cite[Proposition~4.1(2),(3)]{Schwarz}, we may choose $L\in N_{\operatorname{GL}(\mathfrak h)}(W)$ with $\pi L=\rho\pi$. Indeed, $\rho$ commutes with the dilations $s$ induced from $\mathfrak h$, so $s^{-1}\rho s$ tends to $\rho$ as $s\to0$. Taking the derivative of a lift at the origin therefore gives the required linear map.

Since $L$ normalizes $W$, it preserves the invariant quadratic form up to a scalar by irreducibility. After rescaling, $L$ permutes the roots, the normals of square length two to the reflecting hyperplanes. The nontrivial diagram automorphism interchanges the short arms and is realized by a single sign change. Thus $L$ is a scalar times a signed permutation.

Choose the marking using this signed permutation. It fixes $G_b$ and can only change the sign of $P(b)$. If the sign changes, replace $Z$ by $-Z$. For the scalar we use the homogeneity of the surface equation,
\[
 \mathscr H_{sb}(s^4X,s^2Y,s^3Z)=s^8\mathscr H_b(X,Y,Z)
 \qquad(s\in\mathbb C^\times).
\]
With these choices the same vector $b$ occurs in $\mathscr H_b$ and in the moment parameter $E(b)$ of \eqref{d5:E}.

Since \(x_2=-x_1\) and \(q_2(x)=-q_1(x)\), the arc \(\xi(c)\) lies on the highest-root hyperplane \(z_1+z_2=0\). Its coefficient of $t^2$ is \(\alpha\), so no other root vanishes identically on the arc. Pull back the simultaneous resolution along $\xi(c):\operatorname{Spec}O\to\mathfrak h$ and denote the resulting morphism by $\mathcal X_c\to\mathcal Y_c$. At the origin $y_0$ of the affine target, \eqref{d5:family} identifies $\widehat{\mathcal O}_{\mathcal Y_c,y_0}$ with $R_c$. Base change along the completion morphism gives
\[
 f_c:X_c=\mathcal X_c\times_{\mathcal Y_c}\operatorname{Spec}R_c
       \longrightarrow\operatorname{Spec}R_c .
\]
The scheme $\mathcal X_c$ is smooth over $O$, hence regular. Since $\mathcal Y_c$ is excellent, the completion morphism $\operatorname{Spec}R_c\to\mathcal Y_c$ and hence its base change $X_c\to\mathcal X_c$ are regular. Thus $X_c$ is regular. The relative surface two-form gives crepancy. Projectivity and the bound on fibre dimension persist under base change. The reduced closed fibre is the exceptional configuration of the minimal resolution of the central $D_5$ surface.

Eliminating \(t\) in a linear section with nonzero \(t\)-coefficient gives \(H_{\rm surf}=X^2+YZ^2+Y^4\) plus terms of ordinary order at least seven, since each $\xi_i(c)$ has order two. The gradient ideal $J(H_{\rm surf})=(X,YZ,Z^2+4Y^3)$ contains $Y^4$ and $Z^3$. Writing $\mathfrak a=(X,Y,Z)$, we have $\mathfrak a^5\subseteq\mathfrak a^2J(H_{\rm surf})$ (use $4Y^5=Y^2(Z^2+4Y^3)-YZ\cdot YZ$). Since $\operatorname{ord}(H_{\rm surf})=2$, the criterion of Boubakri--Greuel--Markwig \cite[Theorem~2.1(a)]{BGM} with $k=3$ shows that $H_{\rm surf}$ is right $6$-determined. Thus the general section has type $D_5$.

The singular section is
\begin{equation}\label{d5:singsection}
 X=0,\qquad Y=\xi_1(c)^2,\qquad
 Z=-P(\xi(c))/\xi_1(c)^2.
\end{equation}
Put $b=\xi(c)$ over $\mathbb C((t))$. Where $Y$ is invertible, completing the square gives
\[
 H_c=X^2+Y\left(Z+\frac{P(b)}Y\right)^2+\frac{F_b(Y)}Y .
\]
Indeed $F_b(0)=-P(b)^2$. At $Y=0$ the partial derivative in $Z$ is $2P(b)\ne0$. Elsewhere a singular point must have $X=0$, $Z=-P(b)/Y$ and $Y$ a multiple root of $F_b$. The only such root is the double root $b_1^2=b_2^2\ne0$. Hence the generic fibre has a unique singular point, of type $A_1$, at \eqref{d5:singsection}.

The special fibre of the relative Jacobian scheme has finite length and is supported at the origin. By completeness the scheme is finite over $O$. Its support is the section \eqref{d5:singsection}, which contains the origin and the unique generic singular point. Differentiating $H_c=0$ along this section gives $\partial_tH_c=0$ there since the surface partials vanish. Thus the reduced singular locus of the threefold is the same section. It has codimension two, so the hypersurface is normal by Serre's criterion.

We next check that the tilting bundle $\mathcal U$ on the simultaneous resolution pulls back to a tilting bundle on $X_c$. Let $B$ be the Cartan coordinate ring. The \v{C}ech complex $C^\bullet$ of $\mathcal End(\mathcal U)$ on a finite affine cover is a bounded complex of flat $B$-modules by smoothness. Its only cohomology is the $B$-flat tilting algebra $\Lambda_B$ of \cite[Proposition~4.15]{Karmazyn} in degree zero. The complex $C^\bullet\otimes_B O$ computes the derived endomorphisms of the pullback to $\mathcal X_c$. It also computes the derived tensor product of $\Lambda_B$ with $O$, so its cohomology is $\Lambda_B\otimes_B O$ in degree zero and zero elsewhere.

Let $p$ be the projection from $\mathcal X_c$ to the simultaneous resolution. If $\operatorname{RHom}(p^*\mathcal U,E)=0$, adjunction gives $\operatorname{RHom}(\mathcal U,p_*E)=0$, hence $p_*E=0$ since $\mathcal U$ generates. As $p$ is affine, this implies $E=0$. Completion of the affine target is flat and $X_c\to\mathcal X_c$ is again affine, so both arguments apply to the pullback $\mathcal T$ on $X_c$. Its vertex summands restrict on the central surface to the distinct indecomposable summands of the McKay generator. They remain pairwise nonisomorphic and indecomposable since every nonzero bundle summand has positive rank on that surface.

To compare endomorphisms before and after pushforward, note that $\mathcal End(\mathcal T)$ is self-dual by trace and has no higher direct images by tilting. Since \(f_c^!R_c=\mathcal O_{X_c}\), duality gives
\[
 \mathbf R\operatorname{Hom}_{R_c}
 (f_{c*}\mathcal End(\mathcal T),R_c)
 \simeq f_{c*}\mathcal End(\mathcal T)
\]
concentrated in degree zero. Thus $f_{c*}\mathcal End(\mathcal T)$ is MCM over $R_c$. So are the pushforwards of the vertex summands, which occur as direct summands since the free vertex corresponds to $\mathcal O_{X_c}$. Pushing forward endomorphisms gives
\[
 \Gamma(X_c,\mathcal End(\mathcal T))\longrightarrow
 \operatorname{End}_{R_c}(f_{c*}\mathcal T).
\]
This map is an isomorphism off the singular section, where $f_c$ is an isomorphism. Both modules are reflexive over the normal ring $R_c$, so the isomorphism extends across the section of codimension two.

Passing to stable endomorphisms deletes the free vertex. The remaining $D_5$ graph has vertices \(1,2,3,+,-\) and edges \(\{1,2\},\{2,3\},\{3,+\},\{3,-\}\), with \(+,-\) the short leaves. On the doubled graph take forward arrows \(u_1:1\to2\), \(u_2:2\to3\), \(p_\pm:3\to\pm\) and reverse arrows \(v_1,v_2,q_\pm\), respectively. Write $a^*$ for the reverse of a forward arrow $a$. We multiply paths in traversal order. For a vector \(b\) in signed coordinates, write its simple-root evaluations as
\begin{equation}\label{d5:E}
 E(b)=(b_1-b_2)e_1+(b_2-b_3)e_2+(b_3-b_4)e_3
                     +(b_4-b_5)e_++(b_4+b_5)e_-.
\end{equation}
For $b\in O^5$ write \(A_b\) for the quotient of the completed path algebra over the central ring \(O\) by the moment relation
\begin{equation}\label{d5:moment}
 \sum_{\text{forward }a}[a,a^*]=E(b).
\end{equation}
Evaluating the Cartan parameters on the arc gives $A_c\cong A_{\xi(c)}$, so we may write elements of $A_c$ as series of paths.

\subsection{A central parameter change}\label{d5:parameter}

A change of arrows alone can only change the left side of \eqref{d5:moment} by a sum of commutators. Thus if a continuous homomorphism $A_c\to A=A_x$ fixes the vertices and sends $t$ to $T$, we must have
\[
 [E(\xi(c)(T))]=0\qquad\text{in } A/\overline{[A,A]}.
\]
Here $[\,\cdot\,]$ denotes the class in the cocentre. At the end vertex $1$ there is only one arrow to check in each direction. An element $z\in e_1Ae_1$ is central precisely when $zu_1=v_1z=0$. Since $u_1v_1=2x_1e_1$, these equations imply $t^2z=0$. We seek such a $z$ with $z^2=0$, so that a correction $T=t+h z$ changes the moment parameter only through the derivative of its coefficient at vertex $1$.

Follow the chain from $1$ to the fork and back. Write $p=u_1u_2$, $q_*=v_2v_1$ and $\alpha_0=x_1=-x_2$. Put
\[
 w_1=x_1e_1,\qquad w_2=v_1u_1+x_2e_2,\qquad w=w_3=v_2u_2+x_3e_3 .
\]
The moment relations give $w_i u_i=u_iw_{i+1}$, $v_i w_i=w_{i+1}v_i$ and $u_iv_i=w_i-x_{i+1}e_i$ for $i=1,2$. Since $pw=\alpha_0p$ and $pq_*=2\alpha_0(\alpha_0-x_3)e_1$, inserting powers of $w$ between $p$ and $q_*$ gives only $O$-multiples of $e_1$. This suggests a detour along one short arm. Put
\[
 r_\pm=(x_4\mp x_5)/2,\qquad \delta_0=x_4x_5.
\]
Since $q_\pm p_\pm=-2r_\pm e_\pm$, the shifted loops $U=p_+q_++r_+e_3$ and $V=p_-q_-+r_-e_3$ have scalar squares. The relations at the fork give
\begin{equation}\label{d5:anticomm}
 U^2=r_+^2e_3,\quad V^2=r_-^2e_3,\quad U+V=w,\quad
 Uw+wU=w^2-\delta_0e_3.
\end{equation}
To see what to subtract from $pUq_*$, use $q_*u_1=(w+\alpha_0)v_2$ and $pv_2=(\alpha_0-x_3)u_1$. Then
\[
 pUq_*u_1=p(Uw+wU)v_2
          =(\alpha_0^2-\delta_0)(\alpha_0-x_3)u_1.
\]
We therefore set
\begin{equation}\label{d5:z}
 z=pUq_*-(\alpha_0^2-\delta_0)(\alpha_0-x_3)e_1 .
\end{equation}

\Needspace{5\baselineskip}
\begin{lemma}\label{d5:central}
The element \(z\) is central, \(t^2z=z^2=0\), and in the cocentre \(A/\overline{[A,A]}\) it satisfies
\begin{equation}\label{d5:tracez}
 [z]=\tfrac12[E(q(x)/\alpha_0)].
\end{equation}
\end{lemma}

\begin{proof}
We have $zu_1=0$ by construction. Reversing paths gives $v_1z=0$, so $z$ is central and $t^2z=0$. Since $p$ starts with $u_1$ and the coefficient of $e_1$ in \eqref{d5:z} is divisible by $t^2$, we also have $z^2=0$.

Cyclically permuting factors gives $[pUq_*]=[Uq_*p]$, with $Uq_*p\in e_3Ae_3$. In this corner we can use both $w=v_2u_2+x_3e_3$ and $w=U+V$. Let $B_i=[E(\mathbf e_i)]$ for the signed-coordinate basis vectors $\mathbf e_i$. For $j=2,3$ expand $w_j^r$ in powers of $v_{j-1}u_{j-1}$. Each positive power has the same class as the corresponding power of $u_{j-1}v_{j-1}=w_{j-1}-x_je_{j-1}$. Hence $[w_j^r]-x_j^r[e_j]=[w_{j-1}^r]-x_j^r[e_{j-1}]$. Taking zeroth powers in the respective corners and starting with $w_1=x_1e_1$, we obtain by induction, for $r\ge0$,
\begin{equation}\label{d5:backtracktrace}
 [w_j^r]=\sum_{i\le j}x_i^rB_i .
\end{equation}
The relations at the two short leaves give
\[
 [U]=-r_+(B_4-B_5),\qquad [V]=-r_-(B_4+B_5).
\]
Comparing the two expressions for $[w]$ gives $[E(x)]=0$. Expanding $(U+V)^3$, cyclically permuting the factors and using \eqref{d5:anticomm}, we find
\[
 [w^3]=(r_+^2+3r_-^2)[U]+(3r_+^2+r_-^2)[V]
       =-x_4^3B_4-x_5^3B_5 .
 \]
Together with \eqref{d5:backtracktrace} this proves \([E((x_i^3)_i)]=0\).

Now $q_*p=(w+\alpha_0)(w-x_3)$ in $e_3Ae_3$, so $[Uq_*p]=[Uw^2]+(\alpha_0-x_3)[Uw]-\alpha_0x_3[U]$. Passing to the cocentre in \eqref{d5:anticomm} before and after right multiplication by $w$ gives
\[
 [Uw]=\tfrac12[w^2-\delta_0e_3],\qquad
 [Uw^2]=\tfrac12[w^3-\delta_0w].
 \]
Use \eqref{d5:backtracktrace} for $[w^2]$ and the expressions in $B_4,B_5$ for $[w^3]$ and $[w]$. Subtracting the multiple of $[e_1]$ in \eqref{d5:z} gives $[z]=\sum_i d_i B_i$ with coefficient vector
\[
 -\tfrac12(x_i^3)_i
 +\tfrac12(\alpha_0x_3+\delta_0)(x_i)_i
 +\tfrac12\bigl(-\alpha_0x_3\delta_0/x_i\bigr)_i .
 \]
The first two vectors map to zero under $v\mapsto [E(v)]$ by the preceding identities. The last is \(\tfrac12q(x)/\alpha_0\) since \(P(x)=-\alpha_0^2x_3\delta_0\). Every quotient here lies in \(O\).
\end{proof}

Multiplying \eqref{d5:tracez} by $2\alpha_0/t$ gives $[E(q(x)/t)]=(2\alpha_0/t)[z]=x_1'[z]$, since $x_1'\equiv 2\alpha_0/t\pmod{t^2}$. On the other hand, substituting $t+h z$ for $t$ in $E(\xi(c))$ adds exactly $2h x_1'z$ for $h\in\mathbb C$. Indeed $z^2=0$, only the coefficient at vertex $1$ acts on $z$, and $(q_1(x)/t)'z=0$. Thus $h=-c/2$ cancels the variation in the cocentre. We must still realize the resulting commutators by changing the arrows.

\Needspace{5\baselineskip}
\begin{lemma}\label{d5:momentlift}
Let \(\lambda=t^2\beta+O(t^3)\) and \(\mu=t^2\beta+O(t^3)\) in \(t^2O^5\), where \(E(\beta)\ne0\). Give the arrows weight one and \(t\) weight two. Suppose \(T\in Z(A_\lambda)\) and \(T-t\) has weight greater than two. If
\begin{equation}\label{d5:liftcondition}
 [E(\mu(T))]=0\quad\text{in }A_\lambda/\overline{[A_\lambda,A_\lambda]},
\end{equation}
then there is a continuous $\mathbb C$-algebra isomorphism \(A_\mu\to A_\lambda\) fixing the vertex idempotents and sending \(t\) to \(T\).
\end{lemma}

\begin{proof}
First give the arrows and \(t\) auxiliary weight two. Now $aa^*,a^*a$ and $t^2E(\beta)$ have weight four, and $T-t$ still has weight greater than two.

Project commutators of paths to the diagonal blocks in $A_\lambda$. For the surviving cycles apply $[uv,w]=[u,vw]+[v,wu]$ repeatedly until the first entry is a single arrow. Terms with first entry $t$ vanish by centrality. Thus \eqref{d5:liftcondition} gives $E(\mu(T))=\sum_a[a,p_a]$, with $a$ running over arrows in both directions and $p_a\in e_jA_\lambda e_i$ for $a:i\to j$. The map $(p_a)\mapsto\sum_a[a,p_a]$ from the product of these blocks has closed image by linear compactness, so the calculation applies to formal sums.

In auxiliary weight four, combining the two orientations of each edge gives a linear combination of $[a,a^*]$ over forward arrows. Subtracting $t^2E(\beta)$ leaves a linear combination of the five initial moment relations. The opposite coefficients of $aa^*$ and $a^*a$ force equal coefficients on the two endpoint relations. By connectedness the coefficient is constant, and comparison of the terms in $t^2$ gives one since $E(\beta)\ne0$. Subtracting the moment relation in $A_\lambda$ therefore leaves
\[
 E(\mu(T))-E(\lambda)=\sum_a[a,r_a],
\]
where every \(r_a\) has auxiliary weight greater than two. Write $\Delta$ for the left hand side and put $M=\sum_{a\ {\rm forward}}[a,a^*]$. For each forward arrow replace $a$ by $a-r_{a^*}$ and $a^*$ by $a^*+r_a$. The new moment sum is
\[
 M+\Delta-\sum_{a\ {\rm forward}}[r_{a^*},r_a].
\]
To correct the remaining quadratic commutators, express them in the new arrows and $T$. Take a free completed path algebra with an extra loop \(T_i\) of auxiliary weight two at each vertex. Lift the corrected arrows with their original linear terms. By hypothesis we can lift $e_iT$ so that its difference from $T_i$ has weight greater than two for both filtrations. The substitution is an automorphism of the free completed path algebra and its inverse preserves the auxiliary filtration. In $A_\lambda$ the sum of the new loops is central. The same commutator identity therefore gives the next correction in the new arrows.

If the first correction has auxiliary weight \(p>2\) and the current one has weight \(q\ge p\), the quadratic terms have weight at least \(p+q\). Removing one arrow from each cycle leaves the next correction in weight at least \(p+q-2>q\). The corrections converge to a homomorphism $A_\mu\to A_\lambda$.

The limiting substitution again lifts to an automorphism of the free completed path algebra. The defining ideal \(J\) of the target is generated as a closed ideal by the five moment relations \(R_i\) and the eight relations \(S_a=T_i a-aT_j\) for $a:i\to j$. The images of the source relations lie in \(J\). To descend the inverse substitution we must show that these images generate \(J\).

Let $P_+$ be the ideal of paths of positive length. Modulo $\overline{P_+J+JP_+}$ the images are scalar combinations of the $R_i$ and $S_a$. For the moment relation at $i$ the endpoints allow only $R_i$, with coefficient one by comparison in auxiliary weight four.

For the relations $S_a$ return to the weights of the statement, one for arrows and two for loops. The substitution preserves the initial terms of the arrows and, by the hypothesis on $T-t$, of the loops. For a fixed ordered pair $i,j$ joined by $a$, the only products of lower relations in weight three are $R_i a$ and $aR_j$. Their initial terms contain three arrows. Comparing the monomials $T_i a$ and $aT_j$ therefore forces the coefficient of $S_a$ to be one. No other arrow has the same ordered endpoints.

Thus the images span $J/\overline{P_+J+JP_+}$. Substituting the resulting expressions for the relations in the error terms increases the minimum path length of the error at each step. By completeness the images generate $J$ as a closed ideal, so the inverse substitution descends.
\end{proof}

For $\lambda=x$, $\mu=\xi(c)$ and $T=t-cz/2$ the preceding cocentre calculation gives \eqref{d5:liftcondition}, since $[E(x)]=0$ by \eqref{d5:moment}. Both arcs have leading coefficient $\alpha$ with $E(\alpha)\ne0$, and $z$ has weight greater than two by \eqref{d5:z}. We obtain a vertex-preserving isomorphism $\phi_c:A_c\to A_0$ with $\phi_c(t)=t-cz/2$, proving the first assertion of \eqref{d5:constant}.

\Needspace{9\baselineskip}

\subsection{The odd bimodule and all products}\label{d5:graded}

Write $R_c\oplus M_c$ for the pushforward of the basic tilting generator. By \eqref{eq:booth} there is a graded algebra isomorphism
\[
 H^\bullet(Q_c)\cong H^{\leq0}(L_{M_c}).
\]
In the matrix factorization model of \S\ref{cat:section}, the hypersurface period $u$ is a central unit of degree two in $H^\bullet(L_{M_c})$. Setting $u=1$ gives the folded algebra
\[
 H^\bullet(L_{M_c})/(u-1)\cong A_c\oplus B_c,\qquad
 B_c=\operatorname{Ext}^1_{R_c}(M_c,M_c).
\]
Multiplication by $u$ identifies degrees two apart, so each homogeneous component projects isomorphically onto the component of the same parity. To multiply two classes of degrees $n,m\le0$ in $H^\bullet(Q_c)$, multiply their images in the folded algebra and take the unique preimage in degree $n+m$.

We first compare the odd parts as bimodules over the even parts. Proposition~\ref{geom:odd} gives isomorphisms of $A_c$-bimodules
\begin{equation}\label{d5:odddual}
 B_c\cong
 \operatorname{Hom}_{\mathbb C}
       (A_c[t^{-1}]/\operatorname{im}A_c,\mathbb C)
 \cong \operatorname{Hom}_O(A_c,O).
\end{equation}

Put $\phi=\phi_{c'}^{-1}\phi_c:A_c\to A_{c'}$. Since $(t-cz/2)^3=t^3$, each $\phi_c$ fixes $t^3$ and extends to an isomorphism after inverting $t$. Thus $\phi$ induces an isomorphism $\bar\phi$ from $A_c[t^{-1}]/\operatorname{im}A_c$ to $A_{c'}[t^{-1}]/\operatorname{im}A_{c'}$. Via \eqref{d5:odddual}, precomposition with $\bar\phi^{-1}$ defines a vector space isomorphism $\psi:B_c\to B_{c'}$ satisfying
\[
 \psi(aba')=\phi(a)\psi(b)\phi(a')
 \qquad(a,a'\in A_c,\ b\in B_c).
\]
Hence $\phi\oplus\psi$ preserves every product with an even factor. To compare products of two odd elements, we shall find a bimodule generator of $B_c$ which is invertible in a corner of the folded algebra.

Let \(\Pi\) be the ordinary preprojective algebra of the finite $D_5$ diagram. Modulo $t$ a matrix factorization of $M_c$ represents the basic sum of all nonfree indecomposable MCM modules on the $D_5$ surface. Its even stable endomorphism algebra is $\Pi$. Since the shift permutes the summands, we may identify the sum with its shift summand by summand. This gives an odd unit $h$ which permutes the vertex idempotents by conjugation. The odd part on the surface is thus $\Pi h$. A lift of $h$ on the whole diagram would be more than we need. We seek a corner in which an odd unit lifts and generates the odd part as a bimodule over the full algebra. Vertex $2$ is fixed by the shift, as it is the unique bivalent vertex of $D_5$. Deleting it leaves $A_1\sqcup A_3$. We shall use this decomposition to measure the ideal it generates. Put $e=e_2$, so $he=eh$.

Multiplication by $t$ on the endomorphism complex of the matrix factorization over the threefold is injective, with cokernel the endomorphism complex after reduction modulo $t$. Writing $A_c[t]=\ker(t:A_c\to A_c)$, we obtain from the long exact cohomology sequence
\begin{equation}\label{d5:oddexact}
 0\longrightarrow B_c/tB_c\longrightarrow\Pi h
          \longrightarrow A_c[t]\longrightarrow0.
\end{equation}
The even reduction map \(A_c/tA_c\to\Pi\) is an isomorphism by the preprojective presentation.

In \eqref{d5:oddexact} the obstruction to lifting $ehe$ to $eB_ce$ lies in $eA_c[t]e$. To show that this block vanishes, we compare the generic ranks of $eA_c$ and $A_ce$ with their special fibre dimensions.

The size of the generic matrix algebra comes from the unique positive root annihilated by the moment parameter, the highest root \(\theta=(1,2,2,1,1)\) in the simple-root basis. Over an algebraic closure of $\mathbb C((t))$ the criterion for simple modules \cite[Theorem~1.2]{CBmoment} gives a unique simple module $S$, of dimension vector $\theta$. The formula
\[
 \dim\operatorname{Ext}^1(S,S)
  =2\dim\operatorname{End}(S)-(\theta,\theta)=0
 \]
\cite[Proposition~2.6]{CBK} excludes nontrivial self-extensions of $S$. The path length filtration has associated graded algebra a quotient of $\Pi$, so the algebra is finite-dimensional. Induction on length shows that every module of finite length is a sum of copies of $S$. As $\dim S=7$, the algebra is $\operatorname{Mat}_7$. Thus $e$ has rank two on $S$ and $A_c,B_c$ both have $O$-rank $49$.

We thus need two numbers from the special fibre. To lift $ehe$ it will suffice that $\dim e\Pi=2\cdot7$. For the lift to generate, we want $\dim\Pi e\Pi=49$. Both follow from the Hilbert series of Malkin--Ostrik--Vybornov \cite[\S1.5, Theorem~\textup{(2.3.b)} and the remark following its proof]{MOV}. With $L$ the adjacency matrix of $D_5$ and $P$ the permutation matrix interchanging the two short leaves, the formula reads
\[
 D(z)=\left(\sum_{m\ge0}\dim(e_i\Pi_m e_j)z^m\right)_{ij}
       =(I+Pz^8)(I-Lz+Iz^2)^{-1}.
\]
Here the Coxeter number is eight, and $\Pi_m$ is the space of paths of length $m$ modulo the homogeneous moment relations. We use the commutator convention of \cite[(1.5.a)]{MOV}. Since $\Pi$ is finite-dimensional, completion leaves it unchanged. Setting $z=1$ and solving $(2I-L)D(1)=I+P$ gives, in the order $1,2,3,+,-$,
\begin{equation}\label{d5:dimensionmatrix}
 (\dim e_i\Pi e_j)_{i,j}=
 \begin{pmatrix}
 2&2&2&1&1\\
 2&4&4&2&2\\
 2&4&6&3&3\\
 1&2&3&2&2\\
 1&2&3&2&2
 \end{pmatrix}.
\end{equation}
The second row and column each sum to $14$, and all the entries sum to $60$. The quotient $\Pi/\Pi e\Pi$ is the preprojective algebra of the graph $A_1\sqcup A_3$ obtained by deleting vertex $2$. By the dimension formula $rh(h+1)/6$ for rank $r$ and Coxeter number $h$ \cite[\S2.4]{MOV}, this quotient has dimension $1+10=11$. Thus $\dim\Pi e\Pi=49$.

Since $e$ has rank two in $\operatorname{Mat}_7$, both $eA_c$ and $A_ce$ have generic rank $14$, equal to their special fibre dimensions. Both are therefore free over $O$. In particular $eA_c[t]e=0$, so \eqref{d5:oddexact} allows us to lift $ehe$ to $\omega_c\in eB_ce$. Its square reduces to $(ehe)^2$, which is invertible in $e\Pi e$. It is therefore invertible in $eA_ce$ by $t$-adic completeness.

The image of $A_c\omega_cA_c$ in $\Pi h$ is $\Pi(ehe)\Pi=(\Pi e\Pi)h$. Its dimension is $49$, which equals $\dim B_c/tB_c$ by \eqref{d5:odddual}. Thus $\omega_c$ generates $B_c$ as a bimodule by \eqref{d5:oddexact} and Nakayama's lemma. Since it is invertible in the corner, we obtain
\begin{equation}\label{d5:oddgenerate}
 B_c=A_c\omega_cA_c,\qquad
 eB_ce=(eA_ce)\omega_c=\omega_c(eA_ce).
\end{equation}

By \eqref{d5:oddgenerate} it suffices to match $\omega_c a\omega_c$ for $a\in eA_ce$. The bimodule structure determines how to move $a$ past $\omega_c$. The only product still to be matched is $\omega_c^2$. Since $\phi(e)=e$, the bimodule identity makes $w=\psi(\omega_c)$ a free left generator of $eB_{c'}e$ over $eA_{c'}e$. Thus $w=v\omega_{c'}$ for a unit $v\in eA_{c'}e$, so $w$ is an odd unit in the corner. Apply $\psi$ to $\omega_c a=(\operatorname{Ad}_{\omega_c}a)\omega_c$ and multiply on the right by $w^{-1}$ to obtain
\[
 \operatorname{Ad}_{w}(\phi(a))=\phi(\operatorname{Ad}_{\omega_c}a).
\]
Applying this identity twice shows that $w^2$ and $\phi(\omega_c^2)$ induce the same inner automorphism of $eA_{c'}e$. Consequently
\[
 w^2\phi(\omega_c^2)^{-1}\in Z(eA_{c'}e)^\times.
 \]
The centre of $eA_{c'}e$ is $O$. Indeed, this finite free $O$-algebra embeds in its central simple generic fibre. Each central element thus lies in the fraction field of $O$ and is integral over $O$, which is integrally closed.

Each unit of $\mathbb C[[t]]$ has a square root, so choose $s\in O^\times$ with $s^2=w^2\phi(\omega_c^2)^{-1}$. The copy of $O$ in the target acts centrally on both parity components. Replacing $\psi$ by $s^{-1}\psi$ therefore preserves the bimodule identity and leaves conjugation by the image of $\omega_c$ unchanged. Writing $w$ for this new image, we have $w^2=\phi(\omega_c^2)$ and hence
\[
 w\phi(a)w=\phi(\omega_c a\omega_c)
                  \quad(a\in eA_ce).
 \]
By \eqref{d5:oddgenerate}, every odd--odd product is a sum of terms $a_1\omega_c(ea_2e)\omega_c a_3$. Together with the bimodule identity this proves that $\phi\oplus\psi$ preserves such products, including components supported at the closed point.

For each $n\in\mathbb Z$, let $\pi_n$ and $\pi'_n$ be the projections from degree $n$ of $H^\bullet(L_{M_c})$ and $H^\bullet(L_{M_{c'}})$, respectively, to the corresponding parity components, obtained by setting the chosen periods equal to one. Since both projections are vector space isomorphisms, put
\[
 \Phi_n=(\pi'_n)^{-1}(\phi\oplus\psi)_{n\bmod 2}\,\pi_n .
\]
For $x,y$ of degrees $n,m$, preservation of the folded product gives $\Phi_{n+m}(xy)=\Phi_n(x)\Phi_m(y)$. The resulting graded isomorphism identifies the two periods since both project to the unit. Restricting to nonpositive degrees proves the graded assertion in \eqref{d5:constant}.

\subsection{Two classes in the contact algebra}\label{d5:contactclasses}

Can a formal change of coordinates followed by multiplication by a unit take $H_c$ to $H_{c'}$? To allow for a possible rescaling of $t$ we return to the weights
\[
 \operatorname{wt}(t,Y,Z,X)=(1,4,6,8),
 \]
and write \(W_{\ge j}\subset\mathbb C[[t,Y,Z,X]]\) for the ideal of series of weight at least \(j\). Put \(H=H_0\), the equation at $c=0$. Its homogeneous parts \(H_*,H_1^*\) of weights \(16,17\), respectively, are
\begin{equation}\label{d5:initial}
 \begin{split}
 H_*={}&X^2+YZ^2+Y^4-31Y^3t^4+303Y^2t^8\\
       &-1093Yt^{12}-48Zt^{10}+1396t^{16},\\
 H_1^*={}&-80Y^3t^5+1984Y^2t^9-14544Yt^{13}
                   -\frac{2792}3Zt^{11}+34976t^{17}.
\end{split}
\end{equation}
For a series $G$ write $\mathcal T(G)=(G,G_t,G_X,G_Y,G_Z)$ for the extended contact ideal. It contains $(G)+(t,Y,Z,X)J(G)$, the ideal of infinitesimal variations under contact transformations fixing the origin (cf.\ \cite[Proposition~2.7]{BGM} on finite jets). In \S\ref{d5:allchanges} we shall show that if a contact equivalence sends $t$ to $\lambda t$ up to higher weight, then $(\lambda-1)[H_1^*]=0$ in the quotient by $\mathcal T(H_*)$. The second assertion of the following lemma will force $\lambda=1$. The first will then distinguish the parameters using the variation $\delta=\partial_cH_c|_{c=0}$.

\Needspace{5\baselineskip}
\begin{lemma}\label{d5:obstructions}
We have
\begin{equation}\label{d5:nonmember}
 \delta\notin\mathcal T(H)+W_{\ge23},\qquad
 H_1^*\notin\mathcal T(H_*).
\end{equation}
\end{lemma}

\begin{proof}
We first pass to the quotient by the three partial derivatives of $H$ in the surface variables. Since $H_X=2X$, the resulting relative Jacobian algebra is
\[
 \mathcal J=O[[Y,Z]]/(YZ+P,Z^2+G'),\qquad P=P(x),\quad G=G_x,
 \]
where the prime denotes differentiation in \(Y\). The image of $\mathcal T(H)$ in $\mathcal J$ is $(H,H_t)\mathcal J$. The monomials \(1,Y,Y^2,Y^3,Z\) form a basis modulo $t$, so by completeness they generate $\mathcal J$ over $O$. The two defining relations together with $t$ form a system of parameters in the regular ring $\mathbb C[[t,Y,Z]]$. Hence $t$ is a non-zero-divisor in $\mathcal J$, and the five monomials form an $O$-basis. Reduction to this basis using $YZ=-P$, $Z^2=-G'$ and $YG'=PZ$ never decreases weight.

Both changes of $t$ and changes of $c$ move the arc in the Cartan space. Comparing the two tangent vectors before substitution will reduce the calculation to four coordinates over $O$. For this purpose put
\[
  \begin{gathered}
  F=F_x,\qquad F_i=F/(Y-x_i^2),\qquad
  R_i=\frac{F_i(Y)-F_i(0)}Y,\\
  D_i=(P/x_i)Z-x_iR_i,\qquad D(u)=\sum_i u_iD_i .
  \end{gathered}
 \]
Differentiating $\mathscr H_b$ with respect to $b_i$ and then setting $b=x(t)$ gives $2D_i$ in $\mathcal J$. Hence $H_t=2D(x')$ and $\delta=2D(q(x)/t)$, with $x'=dx/dt$. In $\mathcal J$ the elements $D_i$ satisfy
\begin{equation}\label{d5:Dactions}
 \begin{array}{rcl}
 (Y-x_i^2)D_i&=&-x_iH,\\
 ZD_i&=&\displaystyle\sum_{j\ne i}\frac{P}{x_ix_j}D_j .
 \end{array}
\end{equation}
For the first identity substitute \(H=G+PZ\) in \(\mathcal J\), \(G=(Y-x_i^2)R_i+F_i(0)\) and \(F_i(0)=P^2/x_i^2\). For the second, $\sum_jF_j=F'$ and the same expression for $G$ give
\[
 \sum_{j\ne i}R_j=G'-x_i^2\frac{R_i-R_i(0)}Y,\qquad
 R_i(0)=-F_i(0)\sum_{j\ne i}x_j^{-2}.
\]
Substitute these identities in $ZD_i=-(P/x_i)G'-x_i ZR_i$, using $ZR_i=R_i(0)Z-P(R_i-R_i(0))/Y$. Each division by $Y$ is exact in $O[Y]$, and all coefficients lie in $O$ after cancellation.

We need the products of $H$ and $H_t$ with $1,Y,Y^2,Y^3,Z$. By \eqref{d5:Dactions}, multiplication by $Y$ on the image of $D$ amounts modulo $H\mathcal J$ to multiplying the $i$th input by $x_i^2$. Multiplication by $Z$ will account for the gradient $q=q(x)$ of $P$. With $x^m=(x_i^m)_i$, let $\mathcal L\subset O^5$ be the $O$-span of
\[
 (x_i)_i,\ (x_i^3)_i,\ (x_i^5)_i,\ (x_i^7)_i,\ q(x),
\]
and let \(\mathcal L'\) be the \(O\)-span of their five $t$-derivatives. We claim that
\begin{equation}\label{d5:lattice}
 H\mathcal J=D(\mathcal L),\qquad
 (H,H_t)\mathcal J=D(\mathcal L+\mathcal L').
\end{equation}
Indeed, $\mathscr H_b$ has degree eight for weights $1,4,2,3$ on $b_i,X,Y,Z$, respectively, so Euler's identity gives $D(x)=4H$ in $\mathcal J$. Summing the second formula of \eqref{d5:Dactions} with coefficients $x_i$ gives $ZH=D(q)$. By the first formula,
\[
 YD(x^{2j+1})=D(x^{2j+3})-\Bigl(\sum_i x_i^{2j+2}\Bigr)H .
\]
Thus the change from $H,YH,Y^2H,Y^3H$ to $D(x),D(x^3),D(x^5),D(x^7)$ is triangular with diagonal entries $4$. Together with $ZH$ these span $H\mathcal J$. Modulo $H\mathcal J$, \eqref{d5:Dactions} gives $Y^jH_t=2D((x^{2j+1})')/(2j+1)$ for $0\le j\le3$ and $ZH_t=2D(q')$, with primes on vectors denoting $t$-derivatives. This accounts for the products of $H_t$ with all five basis monomials and proves \eqref{d5:lattice}.

To translate the weight cutoff in $\mathcal J$ into an order in $t$ for the vectors in \eqref{d5:lattice}, restrict $D$ to $\mathfrak f[[t]]$, where $\mathfrak f=\{u\in\mathbb C^5:u_1+u_2=0\}$. All the listed vectors lie there since $x_2=-x_1$. In the matrix of $D$ the row for each basis monomial of weight $j$ is divisible by $t^{14-j}$. Indeed, $x_i=t^2a_i$ and $D_i$ is homogeneous of weight $14$ when the $x_i$ have weight two. Divide each row by this power of $t$ to obtain $\widetilde D$. Its reduction modulo $t$ is $D_\alpha$, obtained by setting the Cartan coordinates equal to $\alpha$.

If $u\in\mathfrak f$ satisfies $D_\alpha(u)=0$, the $Z$-row gives \(\sum u_i/\alpha_i=0\). The polynomial rows give $\sum_i u_i\alpha_iR_{\alpha,i}(Y)=0$. Multiply by $Y$ and use the $Z$-row to cancel the constant terms $F_{\alpha,i}(0)=P(\alpha)^2/\alpha_i^2$. This gives \(\sum u_i\alpha_iF_{\alpha,i}(Y)=0\). Dividing by \(F_\alpha(Y)\) and comparing partial fractions yields $u_3=u_4=u_5=0$ and $u_1=u_2$. Since $u_1+u_2=0$, we have $u=0$. Thus $\widetilde D$ has a unit maximal minor and hence an $O$-linear left inverse. For $u\in\mathfrak f[[t]]$ we deduce
\begin{equation}\label{d5:cutoff}
 D(u)\in(H,H_t)\mathcal J+\operatorname{im}W_{\ge23}
 \quad\Longrightarrow\quad
 u\in\mathcal L+\mathcal L'+t^9\mathfrak f[[t]].
\end{equation}
Indeed, by \eqref{d5:lattice} we may choose $v\in\mathcal L+\mathcal L'$ with $D(u-v)\in\operatorname{im}W_{\ge23}$. The coefficient of a basis monomial of weight $j$ is then divisible by $t^{23-j}$ since reduction to the basis never decreases weight. After division by $t^{14-j}$ each entry of $\widetilde D(u-v)$ is divisible by $t^{23-14}=t^9$. Applying the left inverse proves the implication.

Since $\delta=2D(q/t)$, it suffices by \eqref{d5:cutoff} to separate $q/t$ from $\mathcal L+\mathcal L'$ modulo $t^9$. This is where the choice of the arc enters. Its cubic jet gives
\begin{equation}\label{d5:ODEjet}
 (a_i^2+t)a_i'=8a_i+O(t^3),\qquad
 a_i^{-1}-\tfrac18a_i'=t a_i^{-3}+O(t^2).
\end{equation}
We claim that
\begin{equation}\label{d5:threecolumns}
 \mathcal L+\mathcal L'
 \subseteq Oa+Oa'+Oa^3+t^9\mathfrak f[[t]] .
\end{equation}
Indeed $x^5,x^7$ and their derivatives vanish modulo $t^9$. The vectors $x,x',x^3$ already lie in the indicated span, and
\[
 (x^3)'=6t^5a^3+3t^6a^2a'
       \equiv 6t^5a^3+3t^6(8a-ta')\pmod{t^9}.
\]
Recall that $q=t^8\eta a^{-1}$ with $\eta=P(a)$. Differentiating before truncating and using \eqref{d5:ODEjet} gives
\[
 q\equiv \tfrac18t^8\eta a',\qquad
 q'-\frac{\eta'}{\eta}q=t^7\eta(8a^{-1}-a'a^{-2})
     \equiv t^7\eta a'\pmod{t^9}.
\]
This proves \eqref{d5:threecolumns}. For $q/t$ the next term in \eqref{d5:ODEjet} gives
\[
 \frac qt-\frac{t^7\eta}{8}a'\equiv t^8\eta a^{-3}\pmod{t^9}.
\]
The vectors $a,a',a^3,a^{-3}$ form an $O$-basis of $\mathfrak f[[t]]$. Indeed at $t=0$ they become $\alpha,8\alpha^{-1},\alpha^3,\alpha^{-3}$. In rows $1,3,4,5$, multiplication of row $i$ by $\alpha_i^3$ gives a Vandermonde matrix on $1,4,9,16$ up to column permutation and scaling. Since $\eta$ is a unit, the fourth coordinate $t^8\eta$ survives modulo $t^9$. This proves the first assertion of \eqref{d5:nonmember}. The extra power of $t$ here accounts for the passage from weight $21$ to weight $22$, since $D_i$ starts in weight $14$.

For the second assertion specialize to the homogeneous arc $t^2\alpha$, with equation $H_*$ and map $D_*$. The cubic terms of $x$ give $H_1^*=2D_*(8t^3\alpha^{-1})$. Modulo $t^4$ the corresponding $\mathcal L+\mathcal L'$ lies in $O\alpha$, whereas $8t^3\alpha^{-1}$ does not. The same unit minor after row rescaling makes $D_*$ injective on $\mathfrak f[[t]]$. Hence \eqref{d5:lattice} gives $H_1^*\notin\mathcal T(H_*)$.
\end{proof}

\subsection{Unrestricted formal contact transformations}\label{d5:allchanges}

Suppose that $H_c$ and $H_{c'}$ are contact equivalent to order $22$. Thus
\begin{equation}\label{d5:contact}
 u\varphi(H_c)\equiv H_{c'}\pmod{\mathfrak m^{23}},
 \qquad \mathfrak m=(t,Y,Z,X),
\end{equation}
where $u$ is a unit and $\varphi$ an invertible formal substitution. We first show that $\varphi$ preserves the weight filtration, allowing all four variables to change.

Comparing terms of ordinary degree two shows that the linear part of $\varphi(X)$ is a nonzero multiple of $X$. Modulo $X$, the cubic term $YZ^2$ has two factors of distinct multiplicities. Thus the linear parts of $\varphi(Y)$ and $\varphi(Z)$ modulo $X$ are nonzero multiples of $Y$ and $Z$, respectively. Invertibility now forces the coefficient of $t$ in $\varphi(t)$ to be nonzero.

To rule out pure powers of $t$ below weight four in $\varphi(Y)$, evaluate the substitution on the singular section $s_{c'}$ of $H_{c'}$ in \eqref{d5:singsection}. Put
\[
 (\bar t,\bar Y,\bar Z,\bar X)=
 (\varphi(t),\varphi(Y),\varphi(Z),\varphi(X))\circ s_{c'} .
\]
Then $\operatorname{ord}\bar t=1$ and $H_c(\bar t,\bar Y,\bar Z,\bar X)\in(t^{23})$. Differentiate \eqref{d5:contact} in each variable before evaluating on $s_{c'}$. The partial derivatives of $H_{c'}$ vanish there, the derivative of the error lies in $(t^{22})$, and the term from differentiating the unit lies in $(t^{23})$. Since the Jacobian matrix of $\varphi$ on the section is invertible over $O$, the chain rule puts every partial derivative of $H_c$ at the barred series in $(t^{22})$.

Suppose $\operatorname{ord}\bar Y=r<4$. Since $P(\xi(c))$ has order ten at $\bar t$, the $Z$-derivative forces $\operatorname{ord}\bar Z=10-r>6$. In the $Y$-derivative, $4\bar Y^3$ has order $3r$, strictly below the orders $4+2r,8+r,12$ of the other terms of $G'_{\xi(c)}$ and below the order of $\bar Z^2$. This contradicts vanishing modulo $t^{22}$. On $s_{c'}$ the variables $Y,Z$ have orders four and six and $X=0$. Hence any term of $\varphi(Y)$ of least weight below four would survive on the section. We conclude that $\varphi(Y)$ has initial form $AY+Bt^4$ with $A\ne0$.

Let $z_0\le6$ and $p_0\le8$ be the least weights of $\varphi(Z)$ and $\varphi(X)$, with initial forms $Z_0$ and $P_0$, respectively. If either inequality is strict, the terms of weight $\min(2p_0,4+2z_0)<16$ in $\varphi(H_c)$ must cancel by \eqref{d5:contact}. Only $\varphi(X)^2$ and $\varphi(Y)\varphi(Z)^2$ can contribute. Indeed, the transformed $G_{\xi(c)}(Y)$ has weight at least $16$, and $2\varphi(P(\xi(c))Z)$ has weight $10+z_0$, strictly greater than $4+2z_0$ if $z_0<6$. Cancellation therefore requires $2p_0=4+2z_0$ and
\[
 P_0^2+(AY+Bt^4)Z_0^2=0 .
\]
Since $A\ne0$, $AY+Bt^4$ is prime in $\mathbb C[t,Y,Z,X]$. Its multiplicity in $P_0^2$ is even and its multiplicity in $(AY+Bt^4)Z_0^2$ is odd. This contradiction proves $z_0=6$ and $p_0=8$.

Thus $\varphi$ preserves the weight filtration. The associated graded substitution is triangular with nonzero diagonal entries, so the inverse also preserves the filtration. On the associated graded ring $\varphi$ acts by
\[
 t\mapsto\lambda t,\quad Y\mapsto AY+Bt^4,\quad
 Z\mapsto CZ+R(t,Y),\quad X\mapsto DX+T(t,Y,Z).
 \]
Here $R$ and $T$ are homogeneous of weights six and eight. In weight sixteen, \eqref{d5:contact} identifies the transform of $H_*$ multiplied by $u_0=u(0)$ with $H_*$ itself. By \eqref{d5:initial} the terms linear in \(X\) force \(T=0\). The coefficient of \(Z^2\) then gives \(B=0\), and comparing coefficients of \(Z\) forces \(R=0\), since \(YR\) cannot be a nonzero multiple of \(t^{10}\). Comparing the coefficients of $X^2,YZ^2,Y^4,Y^3t^4,Zt^{10}$ in \eqref{d5:initial} now gives
\[
 u_0D^2=u_0AC^2=u_0A^4=u_0A^3\lambda^4=u_0C\lambda^{10}=1.
\]
In particular
\[
 A=\lambda^4,\qquad C=\lambda^6,\qquad
 D=\pm\lambda^8,\qquad u_0=\lambda^{-16}.
\]
In weight $17$ the higher terms of the substitution contribute multiples of the first partials of $H_*$, and the unit contributes a multiple of $H_*$ through its linear term. The leading operator sends $H_1^*$ to $\lambda H_1^*$. Thus $(\lambda-1)[H_1^*]=0$ modulo $\mathcal T(H_*)$, so Lemma~\ref{d5:obstructions} forces $\lambda=1$. Composing with the symmetry $X\mapsto-X$ if necessary, we obtain a contact operator $g_0(f)=u\varphi(f)$ inducing the identity on the associated graded ring.

We now work modulo $W_{\ge23}$, which contains $\mathfrak m^{23}$. In this quotient $g_0$ fixes every homogeneous element of weight $22$. To compare the equations in that weight we first remove their variation in weight $21$. Each factor $q_i(x)/t$ replacing $x_i$ raises weight by five, so
\[
 H_c\equiv H+c\delta,\qquad
 \delta\in W_{\ge21},\qquad
 \text{terms quadratic in \(c\) lie in }W_{\ge26}.
 \]
We seek a vector field $V$ of weight five with $V(H_*)=\delta_{21}$. Its $t$-component comes from the homogeneous arc $x_*=t^2\alpha$. In its relative Jacobian algebra the identity $D_*(q(x_*))=ZH_*$ and the weighted Euler identity give
\[
 t\delta_{21}=2ZH_*,\qquad t(H_*)_t=16H_* .
\]
Since $t$ is a non-zero-divisor there, $\delta_{21}$ agrees with $(Z/8)(H_*)_t$ modulo the surface partials.

To find the other components, differentiate \eqref{d5:family} in $c$ and take the term of weight $21$,
\[
 \delta_{21}
   =240Y^3t^9-5952Y^2t^{13}+43632Yt^{17}
       +2792Zt^{15}-104928t^{21}.
\]
In $\delta_{21}-(Z/8)(H_*)_t$ the quadratic term in $Z$ is $60t^9Z^2$. Subtract $60t^9(H_*)_Y$ to remove it. The remainder is divisible by $(H_*)_Z=2YZ-48t^{10}$. Using the quotient as the last coefficient gives
\begin{equation}\label{d5:V}
 V=\frac Z8\partial_t+60t^9\partial_Y+
 \left(\frac{31}4Y^2t^3-\frac{303}2Yt^7+
                       \frac{3279}4t^{11}\right)\partial_Z .
\end{equation}
Since $V$ raises weight by five, only the linear term of the exponential can change $H_c$ modulo $W_{\ge23}$. Thus
\[
 \widehat H_c:=\exp(-cV)H_c\equiv H+cK,\qquad
 K=\delta_{22}-V(H_1^*).
\]
We have $\delta-VH\equiv K$ modulo $W_{\ge23}$ and $VH\in\mathcal T(H)$. The first assertion of \eqref{d5:nonmember} therefore gives $K\notin\mathcal T(H)+W_{\ge23}$.

Set $T_c=\exp(-cV)$ and $g=T_{c'}g_0T_c^{-1}$. Then $g(\widehat H_c)=\widehat H_{c'}$ modulo $W_{\ge23}$. Each factor of $g$ induces the identity on the associated graded ring, so $g-1$ strictly raises weight. In our quotient this gives $gK=K$, and comparison of $g(H+cK)$ with $H+c'K$ yields $(g-1)H=(c'-c)K$. In particular $(g-1)^2H=0$. Since $g-1$ is nilpotent on the quotient, the logarithm is a finite sum and
\[
 (\log g)H=(g-1)H=(c'-c)K
 \quad\bmod W_{\ge23}.
 \]
To see why $(\log g)H$ lies in the image of $\mathcal T(H)$, consider $g^s=\sum_{j\ge0}\binom{s}{j}(g-1)^j$, polynomial in $s$ by nilpotence. For each nonnegative integer $s$, the iterate $g^s$ is a substitution followed by multiplication by a unit. Thus
\[
 g^s(f_1f_2)g^s(1)=g^s(f_1)g^s(f_2)
 \]
holds for all nonnegative integers and hence for all $s\in\mathbb C$. Differentiating at zero gives the Leibniz rule for $\log g$ minus multiplication by $(\log g)(1)$. This derivation sends $H$ to a linear combination of its partial derivatives in the quotient. Adding the multiple $(\log g)(1)H$ gives $(c'-c)K\in\mathcal T(H)+W_{\ge23}$. The class of $K$ is nonzero, so $c=c'$.

Finally, lift the images of the four variables under an isomorphism $R_c\to R_{c'}$ to the target power series ring. Since both equations lie in $\mathfrak m^2$, the linear part of the substitution is the induced isomorphism on cotangent spaces. The substitution is therefore a formal automorphism carrying $(H_c)$ onto $(H_{c'})$. The two generators then differ by a unit, giving \eqref{d5:contact} and proving \eqref{d5:distinct} of Theorem~\ref{d5:counterexample}.

\Needspace{12\baselineskip}

\subsection{The orbits of the first Postnikov class}

\Needspace{5\baselineskip}
\begin{corollary}\label{d5:first-postnikov}
Fix an algebra $A$ and choose isomorphisms $\alpha_c:A_c\to A$. The submodules $\mathcal K_c=(\alpha_c)_*\mathcal K(Q_c)\subseteq HH^3(A,\omega_A)$ belong to pairwise distinct $\operatorname{Aut}(A)$-orbits. In particular the graded algebra $H^*Q_c$ does not determine the orbit of $\mathcal K_c$.
\end{corollary}
\begin{proof}
Replacing $\alpha_c$ by $\alpha'_c$ acts on $\mathcal K_c$ by $\alpha'_c\alpha_c^{-1}\in\operatorname{Aut}(A)$, so its orbit is independent of the choice. The tilting and duality argument in the proof of Corollary~\ref{geom:onecurve} gives NCCRs for these resolutions. Suppose $\beta_*\mathcal K_c=\mathcal K_{c'}$ for some $\beta\in\operatorname{Aut}(A)$. Then the isomorphism $\alpha_{c'}^{-1}\beta\alpha_c:A_c\to A_{c'}$ carries $\mathcal K(Q_c)$ to $\mathcal K(Q_{c'})$ by transport of coefficients. Theorem~\ref{geom:higher} gives $R_c\cong R_{c'}$, so \eqref{d5:distinct} forces $c=c'$. The last assertion follows from \eqref{d5:constant}.
\end{proof}

\Needspace{18\baselineskip}
\section*{Acknowledgements}

I made extensive use of large language models, including ChatGPT, throughout this work. They suggested proof strategies and intermediate arguments and helped me check and reorganize calculations. I used Codex to revise the arguments and the exposition, and Pharos to check earlier drafts of the proofs. I take full responsibility for the contents of this manuscript and for making it public.


\begin{thebibliography}{BRTV18}
\linespread{0.97}\selectfont \raggedright

\bibitem[BKS04]{BKS} D.~Benson, H.~Krause and S.~Schwede, \emph{Realizability of modules over Tate cohomology}, Trans. Amer. Math. Soc. \textbf{356} (2004), 3621--3668. \href{https://doi.org/10.1090/S0002-9947-03-03373-7}{doi:10.1090/S0002-9947-03-03373-7}.

\bibitem[BRTV18]{BRTV} A.~Blanc, M.~Robalo, B.~To\"en and G.~Vezzosi, \emph{Motivic realizations of singularity categories and vanishing cycles}, J. \'Ec. polytech. Math. \textbf{5} (2018), 651--747. \href{https://doi.org/10.5802/jep.81}{doi:10.5802/jep.81}.

\bibitem[Boo21]{Booth} M.~Booth, \emph{Singularity categories via the derived quotient}, Adv.\ Math.\ \textbf{381} (2021), 107631. \href{https://arxiv.org/abs/2003.05439v3}{arXiv:2003.05439v3}.

\bibitem[BGM12]{BGM} Y.~Boubakri, G.-M.~Greuel and T.~Markwig, \emph{Invariants of hypersurface singularities in positive characteristic}, Rev. Mat. Complut. \textbf{25} (2012), 61--85. \href{https://arxiv.org/abs/1005.4503v3}{arXiv:1005.4503v3}.

\bibitem[BCL18]{BCL} C.~Braun, J.~Chuang and A.~Lazarev, \emph{Derived localisation of algebras and modules}, Adv. Math. \textbf{328} (2018), 555--622. \href{https://arxiv.org/abs/1505.01146v3}{arXiv:1505.01146v3}.

\bibitem[BW25]{BWnormal} G.~Brown and M.~Wemyss, \emph{Local normal forms of noncommutative functions}, Forum Math. Pi \textbf{13} (2025), e8. \href{https://doi.org/10.1017/fmp.2025.2}{doi:10.1017/fmp.2025.2}. \href{https://arxiv.org/abs/2111.05900v4}{arXiv:2111.05900v4}.

\bibitem[BW26]{BWclass} G.~Brown and M.~Wemyss, \emph{The classification of smooth 3-fold flops}, preprint (2026), \href{https://arxiv.org/abs/2610.31073v1}{arXiv:2610.31073v1}.

\bibitem[COS24]{COS} A.~Canonaco, M.~Ornaghi and P.~Stellari, \emph{Localizations of the categories of $A_\infty$ categories and internal Homs over a ring}, preprint (2024), \href{https://arxiv.org/abs/2404.06610v3}{arXiv:2404.06610v3}.

\bibitem[CF07]{CF} A. S. Cattaneo and G. Felder, \emph{Relative formality theorem and quantisation of coisotropic submanifolds}, Adv. Math. \textbf{208} (2007), no.~2, 521--548. \href{https://arxiv.org/abs/math/0501540v3}{arXiv:math/0501540v3}.

\bibitem[Cra04]{Crainic} M.~Crainic, \emph{On the perturbation lemma, and deformations}, preprint (2004), \href{https://arxiv.org/abs/math/0403266v1}{arXiv:math/0403266v1}.

\bibitem[CB01]{CBmoment} W.~Crawley-Boevey, \emph{Geometry of the moment map for representations of quivers}, Compositio Math.\ \textbf{126} (2001), 257--293. \href{https://doi.org/10.1023/A:1017558904030}{doi:10.1023/A:1017558904030}. \href{https://www.math.uni-bielefeld.de/~wcrawley/moment4.pdf}{Author manuscript}.

\bibitem[CBH98]{CBH} W.~Crawley-Boevey and M.~P.~Holland, \emph{Noncommutative deformations of Kleinian singularities}, Duke Math. J. \textbf{92} (1998), 605--635. \href{https://doi.org/10.1215/S0012-7094-98-09218-3}{doi:10.1215/S0012-7094-98-09218-3}.

\bibitem[CBK22]{CBK} W.~Crawley-Boevey and Y.~Kimura, \emph{On deformed preprojective algebras}, J.\ Pure Appl.\ Algebra \textbf{226} (2022), 107130. \href{https://arxiv.org/abs/2108.00795v3}{arXiv:2108.00795v3}.

\bibitem[DR15]{DR} V. A. Dolgushev and C. L. Rogers, \emph{A version of the Goldman--Millson theorem for filtered $L_\infty$-algebras}, J. Algebra \textbf{430} (2015), 260--302. \href{https://arxiv.org/abs/1407.6735v2}{arXiv:1407.6735v2}.

\bibitem[DS07]{DS} D.~Dugger and B.~Shipley, \emph{Topological equivalences for differential graded algebras}, Adv. Math. \textbf{212} (2007), no.~1, 37--61. \href{https://arxiv.org/abs/math/0604259v2}{arXiv:math/0604259v2}.

\bibitem[Dyc11]{Dyc} T.~Dyckerhoff, \emph{Compact generators in categories of matrix factorizations}, Duke Math. J. \textbf{159} (2011), 223--274. \href{https://arxiv.org/abs/0904.4713v5}{arXiv:0904.4713v5}.

\bibitem[Efi12]{Efi} A. I. Efimov, \emph{Homological mirror symmetry for curves of higher genus}, Adv. Math. \textbf{230} (2012), 493--530. \href{https://arxiv.org/abs/0907.3903v4}{arXiv:0907.3903v4}.

\bibitem[Eis80]{Eisenbud} D.~Eisenbud, \emph{Homological algebra on a complete intersection, with an application to group representations}, Trans. Amer. Math. Soc. \textbf{260} (1980), 35--64. \href{https://doi.org/10.1090/S0002-9947-1980-0570778-7}{doi:10.1090/S0002-9947-1980-0570778-7}.

\bibitem[ES22]{ES} R.~Epure and M.~Schulze, \emph{Hypersurface singularities with monomial Jacobian ideal}, Bull. Lond. Math. Soc. \textbf{54} (2022), 1067--1081. \href{https://arxiv.org/abs/2101.04069v3}{arXiv:2101.04069v3}.

\bibitem[GH85]{GH} T.~Gaffney and H.~Hauser, \emph{Characterizing singularities of varieties and of mappings}, Invent. Math. \textbf{81} (1985), 427--447. \href{https://doi.org/10.1007/BF01388580}{doi:10.1007/BF01388580}.

\bibitem[Ger66]{Ger} M.~Gerstenhaber, \emph{On the deformation of rings and algebras: II}, Ann. of Math. (2) \textbf{84} (1966), 1--19. \href{https://doi.org/10.2307/1970528}{doi:10.2307/1970528}.

\bibitem[HK24]{HKauthor} Z.~Hua and B.~Keller, \emph{Cluster categories and rational curves}, Geom. Topol. \textbf{28} (2024), 2569--2634. \href{https://doi.org/10.2140/gt.2024.28.2569}{doi:10.2140/gt.2024.28.2569}. We cite the published numbering. Theorems~3.12 and~5.9 (pp.~2589, 2614) correspond to Theorems~3.16 and~5.9 in the \href{https://webusers.imj-prg.fr/~bernhard.keller/publ/HuaKellerClusterCategoriesAndRationalCurves.pdf}{51-page author manuscript} (pp.~20, 40).

\bibitem[HZ21]{HSaito} Z.~Hua and G.-S.~Zhou, \emph{Quasi-homogeneity of potentials}, J. Noncommut. Geom. \textbf{15} (2021), 399--422. \href{https://doi.org/10.4171/JNCG/415}{doi:10.4171/JNCG/415}. Theorem~1.2 in \href{https://arxiv.org/abs/1808.03754v1}{arXiv:1808.03754v1}.

\bibitem[HZ23]{HZ} Z.~Hua and G.-S.~Zhou, \emph{Noncommutative Mather--Yau theorem and its applications to Calabi--Yau algebras}, Math. Ann. \textbf{386} (2023), 1605--1639. \href{https://doi.org/10.1007/s00208-022-02435-3}{doi:10.1007/s00208-022-02435-3}. \href{https://arxiv.org/abs/1803.06128v5}{arXiv:1803.06128v5}.

\bibitem[HZ26]{HZtrace} Z.~Hua and G.-S.~Zhou, \emph{Finite determinacy and rigidity of quiver potentials}, preprint (2026), \href{https://arxiv.org/abs/2610.35466v1}{arXiv:2610.35466v1}.

\bibitem[IW14]{IW} O.~Iyama and M.~Wemyss, \emph{Maximal modifications and Auslander--Reiten duality for non-isolated singularities}, Invent.\ Math.\ \textbf{197} (2014), 521--586. \href{https://arxiv.org/abs/1007.1296v4}{arXiv:1007.1296v4}.

\bibitem[JKM24]{JKM} G.~Jasso, B.~Keller and F.~Muro, \emph{The Donovan--Wemyss Conjecture via the Derived Auslander--Iyama Correspondence}, in \emph{Triangulated Categories in Representation Theory and Beyond}, Springer (2024), 105--140. \href{https://arxiv.org/abs/2301.11593v3}{arXiv:2301.11593v3}. \href{https://doi.org/10.1007/978-3-031-57789-5_4}{doi:10.1007/978-3-031-57789-5\_4}.

\bibitem[Kal21]{Kalck} M. Kalck, \emph{Classifying dg-categories of matrix factorizations}, preprint (2021). \href{https://arxiv.org/abs/2108.03292v1}{arXiv:2108.03292v1}.

\bibitem[KY18]{KYII} M.~Kalck and D.~Yang, \emph{Relative singularity categories II: DG models}, preprint (2018). \href{https://arxiv.org/abs/1803.08192v1}{arXiv:1803.08192v1}.

\bibitem[Kar19]{Karmazyn} J.~Karmazyn, \emph{The length classification of threefold flops via noncommutative algebras}, Adv.\ Math.\ \textbf{343} (2019), 393--447. \href{https://doi.org/10.1016/j.aim.2018.11.023}{doi:10.1016/j.aim.2018.11.023}. \href{https://arxiv.org/abs/1709.02720v1}{arXiv:1709.02720v1}.

\bibitem[KLW24]{KLW} J.~Karmazyn, E.~Lepri and M.~Wemyss, \emph{Trivial extension DG-algebras, unitally positive $A_\infty$-algebras, and applications}, preprint (2024), \href{https://arxiv.org/abs/2411.17359v2}{arXiv:2411.17359v2}.

\bibitem[KM92]{KM} S.~Katz and D.~R.~Morrison, \emph{Gorenstein threefold singularities with small resolutions via invariant theory for Weyl groups}, J.\ Algebraic Geom.\ \textbf{1} (1992), 449--530. \href{https://arxiv.org/abs/alg-geom/9202002v1}{arXiv:alg-geom/9202002v1}.

\bibitem[Kel01]{KellerA} B.~Keller, \emph{Introduction to $A$-infinity algebras and modules}, Homology Homotopy Appl. \textbf{3} (2001), no.~1, 1--35. \href{https://arxiv.org/abs/math/9910179v2}{arXiv:math/9910179v2}.

\bibitem[Kel03]{KellerDI} B.~Keller, \emph{Derived invariance of higher structures on the Hochschild complex}, \href{https://webusers.imj-prg.fr/~bernhard.keller/publ/dih.pdf}{author manuscript} (2003), \S4.6, p.~11.

\bibitem[KY11]{KYang} B.~Keller and D.~Yang, \emph{Derived equivalences from mutations of quivers with potential}, Adv. Math. \textbf{226} (2011), 2118--2168. Lemma~2.9 appears on p.~7 of \href{https://arxiv.org/abs/0906.0761v3}{arXiv:0906.0761v3} and on p.~6 of the \href{https://webusers.imj-prg.fr/~bernhard.keller/publ/KellerYangDerEqQuivMut.pdf}{41-page author manuscript}.

\bibitem[Kn\"o87]{Kno} H.~Kn\"orrer, \emph{Cohen--Macaulay modules on hypersurface singularities I}, Invent. Math. \textbf{88} (1987), no.~1, 153--164. \href{https://doi.org/10.1007/BF01405095}{doi:10.1007/BF01405095}.

\bibitem[KLM03]{KLM} A.~Kriegl, M.~Losik and P.~W.~Michor, \emph{Tensor fields and connections on holomorphic orbit spaces of finite groups}, J. Lie Theory \textbf{13} (2003), 519--534. \href{https://www.mat.univie.ac.at/~michor/rep-tens.pdf}{Author's copy}.

\bibitem[LH03]{LH} K.~Lef\`evre-Hasegawa, \emph{Sur les $A_\infty$-cat\'egories}, Ph.D. thesis (2003), \href{https://arxiv.org/abs/math/0310337v1}{arXiv:math/0310337v1}.

\bibitem[Low08]{Lowen} W.~Lowen, \emph{Hochschild cohomology, the characteristic morphism and derived deformations}, Compos. Math. \textbf{144} (2008), 1557--1580. \href{https://arxiv.org/abs/0707.2602v1}{arXiv:0707.2602v1}.

\bibitem[MOV06]{MOV} A.~Malkin, V.~Ostrik and M.~Vybornov, \emph{Quiver varieties and Lusztig's algebra}, Adv. Math. \textbf{203} (2006), 514--536. \href{https://arxiv.org/abs/math/0403222v2}{arXiv:math/0403222v2}.

\bibitem[MY82]{MY} J.~N.~Mather and S.~S.-T.~Yau, \emph{Classification of isolated hypersurface singularities by their moduli algebras}, Invent. Math. \textbf{69} (1982), 243--251. \href{https://doi.org/10.1007/BF01399504}{doi:10.1007/BF01399504}.

\bibitem[Mur25]{Murayama} T.~Murayama, \emph{Relative vanishing theorems for $\mathbb Q$-schemes}, Algebr. Geom. \textbf{12} (2025), 84--144. \href{https://doi.org/10.14231/AG-2025-003}{doi:10.14231/AG-2025-003}.

\bibitem[PV12]{PV} A.~Polishchuk and A.~Vaintrob, \emph{Chern characters and Hirzebruch--Riemann--Roch formula for matrix factorizations}, Duke Math. J. \textbf{161} (2012), 1863--1926. \href{https://arxiv.org/abs/1002.2116v3}{arXiv:1002.2116v3}.

\bibitem[Sch14]{Schwarz} G.~W.~Schwarz, \emph{Lifting automorphisms of quotients of adjoint representations}, J. Lie Theory \textbf{24} (2014), 625--639. \href{https://arxiv.org/abs/1301.6300v3}{arXiv:1301.6300v3}.

\bibitem[Smi22]{Smith} J. Smith, \emph{Superfiltered $A_\infty$-deformations of the exterior algebra, and local mirror symmetry}, J. Lond. Math. Soc. \textbf{105} (2022), 2203--2248. \href{https://arxiv.org/abs/1910.01096v3}{arXiv:1910.01096v3}.

\bibitem[Sta26]{Stacks} The Stacks Project Authors, \emph{The Stacks Project}, \href{https://stacks.math.columbia.edu/tag/0AAK}{Tag~0AAK} (local duality, accessed December 2026).

\bibitem[Tab09]{Tab} G.~Tabuada, \emph{Postnikov towers, $k$-invariants and obstruction theory for DG categories}, J. Algebra \textbf{321} (2009), 3850--3877. \href{https://arxiv.org/abs/0805.4483v1}{arXiv:0805.4483v1}.

\bibitem[Tak10]{Tak} R. Takahashi, \emph{Classifying thick subcategories of the stable category of Cohen--Macaulay modules}, Adv. Math. \textbf{225} (2010), 2076--2116. \href{https://arxiv.org/abs/0908.0107v3}{arXiv:0908.0107v3}.

\bibitem[To\"e09]{ToenFin} B.~To\"en, \emph{Finitude homotopique des dg-alg\`ebres propres et lisses}, Proc. Lond. Math. Soc. (3) \textbf{98} (2009), 217--240. \href{https://arxiv.org/abs/math/0609762v3}{arXiv:math/0609762v3}.

\bibitem[Tu21]{Tu} J.~Tu, \emph{Categorical Saito theory, I: A comparison result}, Adv. Math. \textbf{383} (2021), 107683. \href{https://arxiv.org/abs/1902.04596v1}{arXiv:1902.04596v1}.

\bibitem[VdB04]{VdB} M.~Van den Bergh, \emph{Three-dimensional flops and non-commutative rings}, Duke Math. J. \textbf{122} (2004), 423--455. \href{https://arxiv.org/abs/math/0207170v1}{arXiv:math/0207170v1}.

\bibitem[VdB15]{VdBCY} M.~Van den Bergh, \emph{Calabi--Yau algebras and superpotentials}, Selecta Math. (N.S.) \textbf{21} (2015), no.~2, 555--603. \href{https://arxiv.org/abs/1008.0599v3}{arXiv:1008.0599v3}.

\end{thebibliography}
\end{document}